\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,booktabs,microtype}
\usepackage{longtable,array,enumitem,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{needspace}
\hypersetup{pdftitle={A fourth-root law for tidal recovery from clocks},pdfauthor={Dale James Raymond}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\op}{\mathrm{op}}

\allowdisplaybreaks[1]
\begin{document}
\title{A fourth-root law for tidal recovery from clocks\\
\large Four sharp cases and a fixed class without a limit}
\author{Dale James Raymond}
\date{26 December 2026}
\maketitle
\begin{center}
\small\href{https://doi.org/10.5281/zenodo.25651887}{doi:10.5281/zenodo.25651887}
\end{center}
\begin{abstract}
For four fixed classes of exact vacuum spacetimes observed by clocks
initially at rest, the sharp minimax spectral error in the central
electric tide is $(C+o(1))D_{\rm tide}^{3/4}\delta^{1/4}$, under the
stated derivative controls and admission hypotheses. These coefficients
are those of linearised optimal recovery; exact gravity, including a
collision of smooth plane pulses, has the same leading coefficients.
Here $\delta$ bounds each adversarial reception timestamp error and
$D_{\rm tide}$ bounds the proper-time derivative of the tide in a
parallel frame. The four cases obey $C^4=(6/5)\sigma\tau$: one
propagation sense with a fixed polarisation basis, one sense with
arbitrary polarisation, either sense or arbitrary plane direction,
and nonlinear collisions on one fixed axis. A sharp mathematical
recovery theorem is proved first. A finite pilot and catalogue then
transfer its compatible-set bound to the physical experiment. Smooth
exact alternatives attain the four lower limits, even against
adaptation, private randomisation and countably many records. Equality
in the limiting clouds is described, and one fixed subclass has two
different exact limiting coefficients. The scalar constant and simplex
geometry are classical. The number of records needed to approach the
coefficient and the sharp general-vacuum constant remain open.
\end{abstract}

\section*{The law and its scope}
\addcontentsline{toc}{section}{The law and its scope}
The leading coefficient $C$ and the two dimensionless factors
$\sigma,\tau$ take the values in the table. For the normalised limiting
compatible target cloud, every positive scale $\vartheta$ gives
\begin{equation}\label{eq:one-law}
 \boxed{C^4=\frac65\sigma\tau},\qquad
 \operatorname{radius}\le\frac3{10}\sigma\tau\vartheta^{-3}
                                    +\frac34\vartheta.
\end{equation}
The minimum occurs at $\vartheta=C$. The two terms then contribute
$C/4$ and $3C/4$. The precise fixed-prior conclusion is
Theorem~\ref{thm:physical-law}.

\begin{center}
\begin{tabular}{@{}p{.47\linewidth}ccc@{}}
\toprule
Class & $\sigma$ & $\tau$ & $C$, rounded\\
\midrule
One sense, fixed polarisation basis & $1$ & $1$ & $1.0466351394$\\
One sense, arbitrary polarisation (A) & $1$ & $2/\sqrt3$ & $1.0849573183$\\
Either sense on a line, or any plane direction (B) & $2$ & $1$ & $1.2446659546$\\
Nonlinear collisions on one fixed axis (C) & $2$ & $2/\sqrt3$ & $1.2902389624$\\
\bottomrule
\end{tabular}
\end{center}

The factors describe jointly attainable extremal mechanisms. A
standing-pattern difference costs $\sigma=2$. A regular triangle in
the measured polarisation plane costs $\tau=2/\sqrt3$ when its vertices
can attain that observation budget together. B contains A and therefore
contains triangles, but its largest radius comes from an opposite-sense
binary family. C admits a collision triangle attaining both costs.
These are not independent membership tests. Within the declared
single-plane-wave class, unknown direction adds no leading cost once
the sense on a line is unknown. The result retains the fixed congruence,
bounded tube, derivative controls, loss and lower-family admission.

\paragraph{Credit.}
The scalar ancestor is Kolmogorov's whole-line derivative inequality
\cite{Kolmogorov1939}. Bounded-operator approximation and sharp
differentiation formulas belong to Stechkin, Arestov, Domar and Buslaev
\cite{Stechkin1967,Arestov1967,Domar1968,Buslaev1981}.
Domar gives the general representation and attainment for derivative
orders $0<m_{\rm ord}<n_{\rm ord}$; Stechkin's earlier general equality
was a conjecture, with explicit lower-order cases. The numbers $6/5$
and $3/4$ are the classical fourth-order scalar tradeoff. The $6/5$
in the final law is $(24/5)$ with the effective scalar noise quartered.

Jung's enclosing-ball theorem supplies the simplex factor
\cite{Jung1901}. Arestov's general noisy-input bound
$\nu_{\rm A}(\delta_{\rm A})\le
(J_{d_{\rm alg}}/2)\Omega_{\rm A}(2\delta_{\rm A})$ for Euclidean
output, where $\nu_{\rm A}$ is his optimal recovery error,
$\Omega_{\rm A}$ the target modulus of continuity and
$J_{d_{\rm alg}}=\sqrt{2d_{\rm alg}/(d_{\rm alg}+1)}$ for dimension
$d_{\rm alg}$, places the Jung factor outside that modulus, whereas
applying it only to the measured term here before scale optimisation
gives $J_{d_{\rm alg}}^{1/4}$ in the coefficient
\cite[Russian original, Theorem 3, equation (27), p.~238]{Arestov1977}.
Moran--Nesterova study reconstruction from approximate distances;
Filmus--Moran--Nesterova give the limiting linear-query error
$J_{d_{\rm alg}}\delta$ and quantitative convergence results
\cite{MoranNesterova2025,FilmusMoranNesterova2026}.
The physical fixed-prior transcript argument is supplied here.

Clock-compass work gives configurations and formulas for determining
gravitational fields from clocks, including exact plane waves
\cite{PuetzfeldObukhovLaemmerzahl2018,HoganPuetzfeld2020}.
Neumann, Puetzfeld and Rubilar analyse measurement uncertainty and
statistical curvature inference for an extended clock compass
\cite{NeumannPuetzfeldRubilar2020}.
A recent preprint of Lin Tao studies a finite local inverse from
single-clock first-return times with unknown initial relay velocities
and gives a timestamp-error stability estimate \cite{Tao2026}.
The present problem asks for sharp worst-case recovery from bounded
errors in specified reception timestamps, with matching upper and lower
bounds over the declared class of safe protocols.
Colliding-wave geometry and focusing have a
substantial prior literature
\cite{Szekeres1970,KhanPenrose1971,Szekeres1972,Griffiths1976,Griffiths1991}.
Section~\ref{sec:collision-complete} proves the estimates for the smooth
small pulses used in this experiment.

The contributions claimed here are the exact timestamp reduction and
its normalisations, placement of the simplex factor on the measured
term, attainment by the stated exact vacuum families, and the fixed
class with two exact limiting coefficients.

\tableofcontents
\clearpage

\section*{Reader's guide}
\addcontentsline{toc}{section}{Reader's guide}
The paper has three independent entry points: the mathematical recovery
problem, the timestamp upper reduction, and the exact lower families.
The dependency register in Appendix~\ref{app:dependencies} records
every numbered statement and its proof location. A reference to a later
statement marks an announced conclusion, not an assumption used to
prove that later statement.

\begin{description}[style=nextline,leftmargin=0pt,labelwidth=0pt,labelsep=0pt]
\item[Mathematical recovery: Sections~\ref{law:sec:pure} and
\ref{law:sec:rows}.]
The scalar rule, compatible-increment theorem and complete null-row
problem can be read without general relativity. They require real
analysis, finite-dimensional convexity and elementary Sobolev theory.
The exact coefficients are calculated in the proofs. The frozen examples
retain every finite null row; they are not yet physical metrics.
\item[Physical experiment and upper bounds: Sections~\ref{sec:experiment}--\ref{sec:upper-laws}.]
Start with the numbered definitions and fixed controls. The twelve
lemmas of Section~\ref{sec:transfer} take finite noisy timestamps to a
bounded compatible limit. Section~\ref{sec:upper-laws} treats the four
classes separately. The prerequisites are local geodesic shooting,
ordinary differential equations, compactness and the Ricci formula.
The any-direction proof explicitly separates coalescing and distinct
directions. The upper bounds do not assume a lower-family admission.
\item[Exact lower families: Sections~\ref{law:sec:physical-one-sense},
\ref{sec:collision-complete} and \ref{sec:binary-lower}.]
The plane section uses matrix ordinary differential equations. The
collision section can be read as a separate local existence and
remainder proof for its displayed metric, using symmetric hyperbolic
equations and constraint propagation. The common-transcript argument
then applies the all-query bounds to arbitrary safe protocols. The
physical theorem combines these constructions with the upper laws.
\item[Equality and limits: Sections~\ref{ed:eq:section}--\ref{sec:general}.]
Equality concerns supporting limiting clouds, not uniqueness of exact
spacetimes. The fixed class without a limit uses the preceding lower
families and a compact separation argument. The interpretation section
states the record-complexity question and gives one SI example. The
general-vacuum section states the open matching problem; it is not
part of the four sharp laws.
\item[Computational checks.]
The final section describes the accompanying exact-algebra scripts and
distinguishes their checks from the analytic proofs.
\end{description}
\clearpage

\section*{Notation}
\addcontentsline{toc}{section}{Notation}
Named quantities have one role. Indices and bound variables are local
to the displayed sum, derivative or integral. Identity matrices are
$I_j$; $\operatorname{Sym}(3)$ denotes real symmetric $3$ by $3$
matrices. Spectral norm is denoted by $\|\cdot\|_{\rm op}$ and
Euclidean norm by $|\cdot|$. For a bounded set
$\mathcal A\subset\operatorname{Sym}(3)$, write
\[
 \operatorname{rad}_{\rm op}(\mathcal A)
  =\inf_{Z\in\operatorname{Sym}(3)}\sup_{M\in\mathcal A}
       \|M-Z\|_{\rm op}.
\]
In matrix estimates, $\|\partial^j A\|$ is the maximum uniform
spectral norm over all coordinate partials of total order $j$;
the $C^j$ norm is the maximum over orders zero through $j$.
A grid norm is the maximum spectral norm at the stated grid points.
\begingroup\small
\begin{longtable}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule Symbol & Meaning\\\midrule\endhead
$C_0,C_A,C_B,C_C$ & Four dimensionless sharp coefficients.\\
$\sigma,\tau,J_{d_{\rm alg}}$ & Increment factor, attained simplex factor,
and dimension-$d_{\rm alg}$ Jung ratio to half-diameter.\\
$D_{\rm rec},\vartheta$ & Abstract individual derivative allowance and
free scalar recovery scale.\\
$\Psi_i,\Phi_i,\mathsf e_i$ & Absolute primitives, bounded relative
primitives and individual central histories in optimal recovery.\\
$\mathsf n_i,\mathsf b_i$ & Measured and bias parts of the cardinal rule.\\
$\rho_{\rm card},\omega_j,\xi_j,\mathscr K$ & Cardinal ratio, weights,
nodes and Peano kernel; $q_{\rm E}$ is the Euler spline.\\
$\mathsf H_\perp(w),\mathsf H(w),\pi$ & Transverse $2$ by $2$
polarisation, its $3$ by $3$ embedding, and contractive projection.\\
$\mathfrak q=(\theta,X,\nu,L),\mathscr L_{\mathfrak q}$ & A frozen
finite null row and its linear observation operator.\\
$k_{ij},\mathsf A_i$ & Scaled pair-difference fields and one-phase profiles.\\
$\mathcal T,\mathcal T_{\rm obs},\mathcal T_{\rm pil},\mathcal T_{\rm der}$ &
Coordinate tube and nested observation, pilot and derivative cylinders.\\
$g,\gamma_g,\mathsf M_g,F_g,\mathcal E_g$ & Spacetime metric, spatial
metric, central spatial matrix, parallel frame and proper electric tide.\\
$\mathfrak P,\boldsymbol\Theta$ & Fixed physical prior and its full
list of fixed controls and domains.\\
$M_1,M_2,M_3,D_{\rm tide}$ & Coordinate derivative caps and the
individual proper-time derivative cap for the tide.\\
$\mathfrak a,T_g(\mathfrak a),\mathscr H_j,\mathfrak C_\delta$ &
Physical query, clean reception, released history and compatible set.\\
$\mathcal R_{\rm all},\mathcal R_{\rm pred}$ & Risks over all safe
protocols and finite predetermined protocols.\\
$\delta,h,S$ & Timestamp tolerance, $(\delta/D_{\rm tide})^{1/4}$,
and target scale $D_{\rm tide}h$.\\
$\psi,\varepsilon,\lambda,M_\psi,A_\psi$ & Fixed smooth lower profile,
pulse width, amplitude slack, support radius and supremum norm.\\
$\mathsf J,\mathcal V$ & One-wave Jacobi matrix and its curvature profile.\\
$\mathsf G_\perp,\mathsf S_\theta,\pi_{\rm ray}$ & Rosen transverse
metric block, endpoint matrix, and conserved transverse covector.\\
$I_{\rm phase},I_{\rm phase}^+,s_0$ & Fixed phase interval, its enlargement,
and the primitive base point before the pulse.\\
$a_\parallel,\beta,\varphi$ & Collision longitudinal scale, logarithmic
area field and polarisation field.\\
$U,V;\ V_U,W_U,Z_U^\pm$ & Placeholder scalar collision fields and
their derivative variables, defined in the collision first-order system.\\
$\mathcal T_{\rm ext}$ & Fixed auxiliary enlargement of the entire physical tube.\\
$T_{\rm dev},T_{\rm ray},\ell_{\rm ray},\mu$ & Initial development
time magnitude, ray duration, ray chord length and axial direction cosine.\\
$\mathfrak c_{\bullet}$ & Auxiliary estimate constants with stated
fixed arguments; never a sharp coefficient.\\
$\mathfrak P_{\rm osc},d_{{\rm sep},j}$ & The fixed class without a
limit and its finite-family uniform metric separation on the pilot cylinder.\\
\bottomrule
\end{longtable}
\endgroup
\clearpage

% Preamble-free contribution. Required: amsmath, amssymb, amsthm.
% Environments: theorem, lemma, proposition, corollary, remark.
% All labels have the prefix law:.

\section{A sharp theorem for compatible derivative clouds}
\label{law:sec:pure}

The scalar differentiation cost and the geometry of a compatible cloud
can be separated before making any reference to spacetime. For a
bounded subset \(A\) of a Euclidean space, write
\[
 \operatorname{rad}(A)=\inf_z\sup_{x\in A}|x-z|,
 \qquad
 \operatorname{diam}(A)=\sup_{x,y\in A}|x-y|.
\]
Put
\[
 J_{d_{\rm alg}}=\sqrt{\frac{2{d_{\rm alg}}}{{d_{\rm alg}}+1}},\qquad {d_{\rm alg}}\geq1 .
\]
Thus \(J_1=1\), \(J_2=2/\sqrt3\), and \(J_{d_{\rm alg}}\) is the ratio of
enclosing radius to \emph{half} the diameter for a regular simplex.
It is not the radius-to-diameter Jung constant, which is \(J_{d_{\rm alg}}/2\).

\begin{theorem}[Sharp compatible-increment law]
\label{law:thm:increment}
Let \({\Psi}_1,\ldots,{\Psi}_{N_{\rm cand}}\in W^{4,\infty}_{\mathrm{loc}}
(\mathbb R;\mathbb R^{d_{\rm alg}})\). Suppose
\[
 |{\Psi}_i^{(4)}(t)|\leq {D_{\rm rec}}\quad\hbox{for almost every \(t\)},\qquad {D_{\rm rec}}>0,
\]
and, for every \(i,j\) and every \(a,b\in\mathbb R\),
\begin{equation}
 \big|({\Psi}_i-{\Psi}_j)(b)-({\Psi}_i-{\Psi}_j)(a)\big|\leq \sigma ,
 \qquad \sigma>0 .
 \label{law:eq:increment-cap}
\end{equation}
Then, for every \({\vartheta}>0\),
\begin{equation}
 \operatorname{rad}\{{\Psi}_i'''(0):1\leq i\leq {N_{\rm cand}}\}
 \leq \frac{3}{10}\sigma J_{d_{\rm alg}}\,{\vartheta}^{-3}+\frac34 {D_{\rm rec}}{\vartheta}.
 \label{law:eq:radius-rule}
\end{equation}
Consequently
\begin{equation}
 \operatorname{rad}\{{\Psi}_i'''(0)\}
 \leq \left(\frac65\sigma J_{d_{\rm alg}}\right)^{1/4}{D_{\rm rec}}^{3/4}.
 \label{law:eq:sharp-radius}
\end{equation}
The constant is attained in the Sobolev class by a periodic Euler
spline in regular-simplex directions. Smooth compactly supported
clouds approach it.

The same conclusion holds in the following relative-history form.
Let \({\mathsf e}_i:\mathbb R\to\mathbb R^{d_{\rm alg}}\) be individually \({D_{\rm rec}}\)-Lipschitz,
and let bounded \({\Phi}_i\in W^{4,\infty}_{\mathrm{loc}}\), with \({\Phi}_1=0\),
satisfy
\[
 {\Phi}_i'''={\mathsf e}_i-{\mathsf e}_1,\qquad
 |({\Phi}_i-{\Phi}_j)(b)-({\Phi}_i-{\Phi}_j)(a)|\leq\sigma .
\]
The targets in \eqref{law:eq:radius-rule} and
\eqref{law:eq:sharp-radius} can then be replaced by \({\mathsf e}_i(0)\).
\end{theorem}

The individual derivative condition matters. Replacing it by the
pairwise bound \(|{\Psi}_i^{(4)}-{\Psi}_j^{(4)}|\leq2{D_{\rm rec}}\), and applying Jung's
inequality after optimising pairwise target differences, need not
give \eqref{law:eq:radius-rule}. The triangle factor belongs only to
the measured term. The proof below retains a separate bias of radius
\(3{D_{\rm rec}}{\vartheta}/4\) for each candidate.

\subsection{The scalar rule, with its constants}

The following formula is a special case of classical optimal
recovery of a derivative from bounded function values. Its derivation
is included so that the numerical normalisation is explicit.

Set
\[
 {\rho_{\rm card}}=-11+2\sqrt{30},\qquad
 {\omega_{\rm in}}=\frac{3(3-{\rho_{\rm card}})}{21+{\rho_{\rm card}}},\qquad
 {\omega_{\rm tail}}=\frac{3(1-{\rho_{\rm card}})^2}{21+{\rho_{\rm card}}},\qquad \xi_j=2j+1.
\]
Here \(-1<{\rho_{\rm card}}<0\), and \({\omega_{\rm in}},{\omega_{\rm tail}}>0\). Define
\[
 {\omega}_0=-{\omega_{\rm in}},\quad {\omega}_j={\omega_{\rm tail}}{\rho_{\rm card}}^{j-1}\ (j\geq1),\quad
 {\omega}_{-j-1}=-{\omega}_j\ (j\geq0).
\]
Define an odd, exponentially decaying, piecewise cubic function \({\mathscr K}\)
by
\[
 {\mathscr K}(t)=
 -\frac{t^3}{21+{\rho_{\rm card}}}+\frac{17+{\rho_{\rm card}}}{2(21+{\rho_{\rm card}})}t-\frac12
 =:{\mathscr K_{\rm in}}(t)\quad (0<t<1),
\]
and
\[
 {\mathscr K}(t)=\frac{1-{\rho_{\rm card}}}{2(21+{\rho_{\rm card}})}
 \left(x^3-\frac{3(1+{\rho_{\rm card}})}{1-{\rho_{\rm card}}}x^2+2x\right)
 =:{\mathscr K_{\rm rep}}(x),\quad x=t-2,\quad 1<t<3.
\]
For \(t>1\), continue by \({\mathscr K}(t+2)={\rho_{\rm card}}{\mathscr K}(t)\), and for \(t<0\) use
\({\mathscr K}(-t)=-{\mathscr K}(t)\).

\begin{lemma}[Exact odd differentiation rule]
\label{law:lem:scalar}
Every bounded scalar \(f\in W^{4,\infty}_{\mathrm{loc}}(\mathbb R)\)
whose fourth derivative is bounded satisfies
\begin{equation}
 f'''(0)=\sum_{j\in\mathbb Z}{\omega}_jf(\xi_j)
             +\int_{\mathbb R}{\mathscr K}(t)f^{(4)}(t)\,dt,
 \qquad
 \sum_j|{\omega}_j|=\frac65,\qquad \int_{\mathbb R}|{\mathscr K}|=\frac34.
 \label{law:eq:stencil}
\end{equation}
The formula holds component by component for finite-dimensional
vector-valued functions with the same norm bounds.
\end{lemma}

\begin{proof}
The identity \({\rho_{\rm card}}^2+22{\rho_{\rm card}}+1=0\) gives matching derivatives through order
two at every odd knot. The jump in \({\mathscr K}'''\) at \(\xi_j\) is \(-{\omega}_j\).
At zero the value jump is \(-1\), and the ordinary jumps in the next
three derivatives vanish. Thus, in distributions,
\[
 {\mathscr K}^{(4)}=-\delta_0'''-\sum_j {\omega}_j\delta_{\xi_j}.
\]
Four integrations by parts give \eqref{law:eq:stencil}. Boundary
terms vanish: the kernel and its derivatives decay exponentially,
while bounded \(f\) and bounded \(f^{(4)}\) imply bounded intermediate
derivatives. For the latter assertion, apply Taylor's formula at
four fixed distinct offsets from an arbitrary point and invert the
resulting Vandermonde system. Mollification gives the Sobolev case.

The coefficient variation is the geometric sum
\[
 2\left({\omega_{\rm in}}+\frac{{\omega_{\rm tail}}}{1+{\rho_{\rm card}}}\right)=\frac65.
\]
On \((0,1)\), \({\mathscr K_{\rm in}}<0\): its derivative is positive there and
\({\mathscr K_{\rm in}}(1)=3/2-3\sqrt{30}/10<0\).
On \((-1,1)\), \({\mathscr K_{\rm rep}}(x)\) has the sign of \(x\). Indeed its remaining
quadratic factor is \(x^2-\beta_{\rm card} x+2\), where
\[
 2<\beta_{\rm card}=\frac{3(1+{\rho_{\rm card}})}{1-{\rho_{\rm card}}}<3,
\]
so that factor is positive on the interval. Therefore
\[
 \int_{\mathbb R}|{\mathscr K}|
 =2\left[-\int_0^1 {\mathscr K_{\rm in}}+
 \frac{-\int_{-1}^0{\mathscr K_{\rm rep}}+\int_0^1{\mathscr K_{\rm rep}}}{1+{\rho_{\rm card}}}\right]
 =\frac34.
\]
All displayed equalities belong to \(\mathbb Q(\sqrt{30})\).
For vector-valued functions, testing every unit linear functional
shows that the operator bounds remain \(6/5\) and \(3/4\).
\end{proof}

The cardinal formula has finite approximations with exactly the
same limiting constants. Its moments are
\[
 \sum_j{\omega}_j\xi_j^{k_{\rm mom}}=0\quad(k_{\rm mom}=0,1,2),\qquad
 \sum_j{\omega}_j\xi_j^3=6.
\]
Antisymmetry gives the even moments. The first and third follow by
differentiating a geometric series. Truncate the cardinal sum, restore
the discarded total mass at zero, and repair moments one to three
with \(\delta_1-\delta_0,\delta_2-\delta_0,\delta_3-\delta_0\).
The repair matrix is
\[
 \begin{pmatrix}1&2&3\\1&4&9\\1&8&27\end{pmatrix},
 \qquad \det=12.
\]
The repair coefficients tend to zero exponentially. The repaired
coefficient variation tends to \(6/5\).
For a signed measure \(\mathfrak m_{\rm card}\) annihilating cubic polynomials, Taylor's
formula at zero bounds its fourth-order Peano kernel by
\[
 \|{\mathscr K}_{\mathfrak m_{\rm card}}\|_1\leq\frac1{24}\int |t|^4\,d|\mathfrak m_{\rm card}|(t).
\]
Apply this to the repaired finite measure minus the cardinal measure.
The fourth absolute moment of the discarded geometric tail tends to
zero, so the finite Peano norms tend to \(3/4\). Exact moments make
each finite identity valid for arbitrary cubic trends as well.

\subsection{Radius, sharpness and finite information}

\begin{lemma}[Euclidean enclosing radius]
\label{law:lem:jung}
A bounded subset of \(\mathbb R^{d_{\rm alg}}\) of diameter \(\Delta_{\rm diam}\) has radius
at most \(J_{d_{\rm alg}}\Delta_{\rm diam}/2\). A smallest enclosing ball of a compact set is
supported by at most \({d_{\rm alg}}+1\) points.
\end{lemma}

\begin{proof}
Translate a smallest ball to have centre zero and radius \({\varrho}\).
Its contact vectors have zero in their convex hull; otherwise a
strict separating direction would allow a small displacement of
the centre that decreases the radius. Carath\'eodory's theorem
supplies at most \({d_{\rm alg}}+1\) contact points \(x_i\) and weights
\(\alpha_{{\rm J},i}\geq0\), with \(\sum_i\alpha_{{\rm J},i}=1\) and
\(\sum_i\alpha_{{\rm J},i}x_i=0\).
For completeness, a finite convex representation with more than
\(d_{\rm alg}+1\) positive weights has linearly dependent augmented
vectors \((x_i,1)\). Subtract the largest permitted positive multiple
of a nonzero dependence from the weights. Their sum and represented
point remain fixed, none becomes negative, and at least one vanishes.
Iteration gives the asserted number of contacts. With these weights,
\[
 {\varrho}^2=\sum_{i<j}\alpha_{{\rm J},i}\alpha_{{\rm J},j}|x_i-x_j|^2
 \leq \frac{\Delta_{\rm diam}^2}{2}\left(1-\sum_i\alpha_{{\rm J},i}^2\right)
 \leq\frac{{d_{\rm alg}}}{2({d_{\rm alg}}+1)}\Delta_{\rm diam}^2 .
\]
These contact points also support the radius. Taking a compact
closure handles a bounded set. Regular-simplex unit vectors have
pairwise distance \(2/J_{d_{\rm alg}}\), giving equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{law:thm:increment}]
First use the relative-history formulation. By the derivative cap,
\({\Phi}_i^{(4)}={\mathsf e}_i'-{\mathsf e}_1'\) is bounded. At scale \({\vartheta}\), define
\[
 {\mathsf n}_i={\vartheta}^{-3}\sum_j {\omega}_j{\Phi}_i({\vartheta}\xi_j),\qquad
 {\mathsf b}_i={\vartheta}\int_{\mathbb R}{\mathscr K}(s){\mathsf e}_i'({\vartheta}s)\,ds .
\]
The scalar identity gives the exact decomposition
\begin{equation}
 {\mathsf e}_i(0)={\mathsf e}_1(0)-{\mathsf b}_1+{\mathsf n}_i+{\mathsf b}_i.
 \label{law:eq:noise-bias}
\end{equation}
Pair the opposite knots in \({\mathsf n}_i-{\mathsf n}_j\). Since
\(\sum_{j\geq0}|{\omega}_j|=3/5\), the increment condition yields
\[
 |{\mathsf n}_i-{\mathsf n}_j|\leq\frac35\sigma {\vartheta}^{-3}.
\]
Lemma~\ref{law:lem:jung} gives a centre \(O\) with
\[
 |{\mathsf n}_i-O|\leq\frac3{10}\sigma J_{d_{\rm alg}} {\vartheta}^{-3}.
\]
The individual cap, rather than a cap on differences, gives
\[
 |{\mathsf b}_i|\leq\frac34 {D_{\rm rec}}{\vartheta}.
\]
Use \({\mathsf e}_1(0)-{\mathsf b}_1+O\) as a centre in
\eqref{law:eq:noise-bias}. This proves
\eqref{law:eq:radius-rule}.
The derivative of the right side vanishes at
\[
 {\vartheta}_*^4=\frac{6\sigma J_{d_{\rm alg}}}{5{D_{\rm rec}}}.
\]
At that scale the measured term is \({D_{\rm rec}}{\vartheta}_*/4\), the bias is
\(3{D_{\rm rec}}{\vartheta}_*/4\), and their sum is \({D_{\rm rec}}{\vartheta}_*\), proving
\eqref{law:eq:sharp-radius}.

For the original formulation, subtract the constants \({\Psi}_i(0)\)
and set \({\Phi}_i={\Psi}_i-{\Psi}_1\), \({\mathsf e}_i={\Psi}_i'''\). The increment condition
with one endpoint zero makes every \({\Phi}_i\) bounded, so the preceding
argument applies. Common unbounded polynomial trends cause no
difficulty.

For sharpness it is enough to take \({D_{\rm rec}}=1\), since scaling supplies
the other cases. Define the odd, period-four Euler spline by
\[
 {q_{\rm E}}(t)=\frac{t^3}{6}-\frac{t^4}{24}-\frac t3
 \quad(0\leq t\leq2),\qquad {q_{\rm E}}(t+2)=-{q_{\rm E}}(t).
\]
It is \(C^3\), \(\|{q_{\rm E}}\|_\infty=5/24\),
\(\|{q_{\rm E}}^{(4)}\|_\infty=1\), and \({q_{\rm E}}'''(0)=1\).
Let \({w}_0,\ldots,{w}_{d_{\rm alg}}\) be regular-simplex unit vectors centred at
zero, and put
\[
 C^4=\frac65\sigma J_{d_{\rm alg}},\qquad
 {\Psi}_i(t)=C^4{q_{\rm E}}(t/C){w}_i .
\]
The fourth derivatives have norm at most one, and
\[
 \sup_{a,b}|({\Psi}_i-{\Psi}_j)(b)-({\Psi}_i-{\Psi}_j)(a)|
 =C^4\,\frac5{12}\,\frac2{J_{d_{\rm alg}}}=\sigma
 \quad(i\ne j).
\]
Their third derivatives at zero are \(C{w}_i\), with enclosing radius
\(C\). Equality also holds term by term in the split: the measured
simplex has radius \(C/4\), and each individual bias is
\((3C/4){w}_i\), aligned with its measured contact.

To obtain smooth compactly supported near-extremisers, mollify the
periodic spline with a nonnegative compactly supported unit-mass
kernel, multiply by a cutoff \(\chi(t/L)\) equal to one near zero,
and divide by \(1+O(L^{-1})\). The bounded intermediate derivatives
make the cutoff error in the fourth derivative \(O(L^{-1})\).
Choose the mollifier scale first and then \(L\) large. This produces
\({q_{\rm E}}_\ell\in C_c^\infty\) with
\[
 \|{q_{\rm E}}_\ell^{(4)}\|_\infty\leq1,\quad
 {q_{\rm E}}_\ell'''(0)\longrightarrow1,\quad
 A_\ell:=\|{q_{\rm E}}_\ell\|_\infty\longrightarrow5/24.
\]
The same construction with
\({\vartheta}_\ell^4=\sigma J_{d_{\rm alg}}/(4A_\ell)\) and
\({\Psi}_{i,\ell}(t)={\vartheta}_\ell^4{q_{\rm E}}_\ell(t/{\vartheta}_\ell){w}_i\)
satisfies the increment cap and approaches radius \(C\).
\end{proof}

\begin{corollary}[A complete scalar-query experiment]
\label{law:cor:query}
Consider the prior \(\|{\Psi}^{(4)}\|_\infty\leq1\) on
\(W_{\mathrm{loc}}^{4,\infty}(\mathbb R;\mathbb R^{d_{\rm alg}})\), the target
\({\Psi}'''(0)\), and scalar records
\[
 Y_{a,b,\nu}=\frac2{\sigma}\,
 \nu\cdot({\Psi}(b)-{\Psi}(a))+\epsilon_{\rm sc},\qquad
 a,b\in\mathbb R,\quad|\nu|=1,\quad |\epsilon_{\rm sc}|\leq1 .
\]
The infimum of worst-case expected Euclidean loss over finite
predetermined protocols is
\[
 C=\left(\frac65\sigma J_{d_{\rm alg}}\right)^{1/4}.
\]
Allowing adaptive choices, private randomisation, or countably many
records does not change it. For every positive excess there is a
finite predetermined protocol achieving that excess. The statement
does not specify how many records suffice.
\end{corollary}

\begin{proof}
Two or more candidates admit a common answer to every scalar query
exactly when the range of every such query is at most two.
Taking all unit \(\nu\) makes this the increment condition in
Theorem~\ref{law:thm:increment}. That theorem therefore bounds every
complete-data compatible cloud.

For completeness, finite data suffice for any prescribed excess.
Normalise each candidate by ${\Psi}_i(0)=0$, which changes no record or target.
Begin with differences from zero at three distinct nonzero times,
in the coordinate directions. Enumerate a dense countable set of
the remaining queries. Suppose every finite initial list has a
compatible target cloud of radius exceeding \(C+\eta\).
Choose at most \({d_{\rm alg}}+1\) supporting targets. After passing to a
subsequence, the number of candidates is fixed.
Subtract the cubic Taylor polynomial at zero of the first
candidate from every candidate. This changes all targets by a
common translation and leaves all pairwise compatibility conditions
unchanged. The anchor queries bound the differences of the values
at the three anchor times and at zero. Taylor's formula and a
Vandermonde inversion therefore bound all derivatives through
order three at zero. The fourth derivative bounds now give
uniform local bounds and equicontinuity through order three.
Diagonal compactness produces limit functions in local \(C^3\)
with fourth derivative bound one. The limits are compatible for
the dense query set and hence for every query. Their target radius
is at least \(C+\eta\), contradicting the theorem.

For the selected finite query list, return a circumcentre of its
feasible target set. Constants can be fixed by \({\Psi}(0)=0\). The
anchor bounds make every feasible target set compact; the same
bounds hold locally uniformly as the finite data vary over a
bounded set. The closed graph of the feasible-function relation
therefore makes the target support functions Borel, and the unique
Euclidean circumcentre is a measurable decoder. Equivalently, a
countable rational grid of centres gives measurable decoders with
an arbitrarily small additional error.

For the lower bound take the simplex cloud in the theorem.
At every query release the midpoint of the largest and smallest
clean readings. This answer is within one of every candidate's
reading, so all candidates survive every finite history.
The common answer depends only on the current query; it does not
inspect unrevealed private random bits. Coupling those bits
identically gives the same finite-history and countable-transcript
law in every candidate. Hence every output has one common law.
For any centre \(z\),
\(\max_i|z-C{w}_i|\geq C\); Jensen's inequality gives the same lower
bound for worst expected loss of a random output. If the first
moment is infinite the lower bound is immediate. Smooth compact
approximations give the same infimum if smoothness is required.
\end{proof}

\section{Complete null rows and the four mechanisms}
\label{law:sec:rows}

This section concerns a frozen observation problem, before the
nonlinear spacetime reduction.
\begin{definition}[Complete null rows and frozen compatibility]\label{ed:def:row}
For a bounded symmetric matrix field $k(t,X)$ on $\mathbb R\times\mathbb R^3$,
a row is $\mathfrak q=(\theta,X,\nu,L)$ with $\theta\in\mathbb R$,
$X\in\mathbb R^3$, $|\nu|=1$ and $0<L<\infty$. Its value is
\begin{equation}\label{law:eq:null-row}
 \mathscr L_{\mathfrak q}k=\frac12\int_0^L
       \nu^Tk(\theta+s,X+s\nu)\nu\,ds.
\end{equation}
A finite frozen cloud is compatible if
$|\mathscr L_{\mathfrak q}(k_i-k_j)|\le2$ for every pair and row.
Its targets are $-\partial_t^2k_i(0,0)/2$ when those derivatives exist.
Relative pair fields $k_{ij}=k_{i1}-k_{j1}$ may be used, with the target
list then specified up to a common translation. An even field satisfies
$k(-t,-X)=k(t,X)$.
\end{definition}
The additional individual Lipschitz history condition used below is
stated in each proposition. A bound on pairwise differences alone does
not replace it.

\begin{definition}[Polarisation plane and projection]
\label{ed:def:polarisation}
In orthonormal coordinates with propagation axis $e_3$, for
$w=(w^{(1)},w^{(2)})\in\mathbb R^2$ put
\[
 \mathsf H_\perp(w)=
 \begin{pmatrix}w^{(1)}&w^{(2)}\\w^{(2)}&-w^{(1)}\end{pmatrix},
 \qquad \mathsf H(w)=\begin{pmatrix}\mathsf H_\perp(w)&0\\0&0\end{pmatrix},
 \qquad
 \pi(M)=((M_{11}-M_{22})/2,M_{12}).
\]
Here $M$ is any real symmetric $3$ by $3$ matrix; $\pi$ is a map to
the Euclidean polarisation plane, and $\mathsf H$ is its isometric
right inverse on that plane. For another axis use orthonormal
coordinates taking it to $e_3$. A fixed polarisation basis means
the one-dimensional subspace generated by one such $\mathsf H(w)$.
\end{definition}

\begin{lemma}[Ambient symmetric centres]
\label{ed:lem:ambient-radius}
The map $\pi$ in Definition~\ref{ed:def:polarisation} is contractive
from spectral to Euclidean norm and
$\|\mathsf H(w)\|_{\rm op}=|w|$.
A finite cloud in a translate of this plane has the same enclosing
radius whether its centre ranges over the plane or over all symmetric
$3$ by $3$ matrices. On a fixed line this radius is half the diameter.
\end{lemma}
\begin{proof}
The Euclidean norm of $\pi(M)$ is half the eigenvalue spread of the
transverse compression of $M$, and is at most $\|M\|_{\rm op}$.
The two transverse eigenvalues of $\mathsf H(w)$ are $|w|,-|w|$,
and $\pi\mathsf H(w)=w$. Projecting any candidate centre does not
increase its distance to any point of the plane. Lifting a Euclidean
centre preserves every such distance. Translation reduces a translated
plane to this one. The midpoint of the two extreme coordinates gives
the last assertion.
\end{proof}

\begin{lemma}[One phase and the exact increment price]
\label{law:lem:onephase}
Let \(k(t,X)={\mathsf A}(t-p\cdot X)\), where \(|p|=1\), \({\mathsf A}\) is bounded and
locally \(C^{2,1}\), and \(|\mathscr L_{\mathfrak q}k|\leq2\) for every row.
Then \({\mathsf A}(s)p=0\). For every transverse unit vector \({\upsilon}\) and
every \(a<b\),
\begin{equation}
 \left|\int_a^b {\upsilon}^T{\mathsf A}(s){\upsilon}\,ds\right|\leq2.
 \label{law:eq:grazing-increment}
\end{equation}
If \(\pi\) is compression to the transverse trace-free plane, the
primitive
\[
 {\Phi}(t)=-\frac12\int_0^t\pi {\mathsf A}(s)\,ds
\]
satisfies \(|{\Phi}(b)-{\Phi}(a)|\leq1\).
If, in addition, \(-{\mathsf A}''/2\) is \({D_{\rm rec}}\)-Lipschitz in spectral norm,
then, for every \({\vartheta}>0\),
\begin{equation}
 \left\|-\frac12{\mathsf A}''(0)\right\|_{\mathrm{op}}
 \leq\frac35{\vartheta}^{-3}+\frac34{D_{\rm rec}}{\vartheta}.
 \label{law:eq:onephase-individual}
\end{equation}
\end{lemma}

\begin{proof}
The row with \({\nu}=p\) has constant phase. Letting its length grow
forces \(p^T{\mathsf A}(s)p=0\). For a transverse unit vector \({\upsilon}\), take
\({\nu}_\pm={\mu}p\pm\sqrt{1-{\mu}^2}{\upsilon}\), \(0<{\mu}<1\), and length
\((b-a)/(1-{\mu})\), starting at phase \(a\). Then
\[
 \mathscr L_\pm=
 \frac{1+{\mu}}{2}\int_a^b {\upsilon}^T{\mathsf A}{\upsilon}\,ds
 \ \pm\ \frac{{\mu}\sqrt{1-{\mu}^2}}{1-{\mu}}
               \int_a^b p^T{\mathsf A}{\upsilon}\,ds.
\]
The difference remains bounded as \({\mu}\uparrow1\), so every integral
of \(p^T{\mathsf A}{\upsilon}\) vanishes. Thus \({\mathsf A}p=0\). Taking the mean and then
\({\mu}\uparrow1\) proves \eqref{law:eq:grazing-increment}.
The spectral norm of the integrated transverse block is at most
two. Trace removal is a contraction from that norm to the Euclidean
norm of the trace-free block, giving the primitive increment cap.

For the last assertion, the scalar primitive of \(-{\upsilon}^T{\mathsf A}{\upsilon}/2\) has
oscillation at most one. Subtracting its midrange gives a bounded
function of norm at most \(1/2\), without changing its third
derivative. Apply the scaled rule
\eqref{law:eq:stencil}, with coefficient variation \(6/5\) and bias
norm \(3/4\), and then take the supremum over transverse \({\upsilon}\).
\end{proof}

The limit in this lemma uses nearly aligned links whose lengths
increase so their phase interval remains fixed. A link exactly
parallel to \(p\) has zero response. These are different statements.
The enlarged scaled lengths are used after taking the physical
small-noise limit; they do not assert an unbounded physical
observation domain.

\begin{proposition}[One propagation sense]
\label{law:prop:one-sense}
Suppose the bounded pair fields of a compatible frozen cloud have
one common unit phase direction \(p\), and their target differences
lie in the transverse trace-free plane. Suppose the central relative
histories arise from individually \(1\)-Lipschitz histories, as in
Theorem~\ref{law:thm:increment}.
Then
\[
 \operatorname{rad}\leq
 \frac{3J_2}{10}{\vartheta}^{-3}+\frac34{\vartheta}
 \quad\hbox{for every }{\vartheta}>0.
\]
If the target differences and histories lie on one fixed
polarisation line, \(J_2\) can be replaced by \(J_1=1\).
\end{proposition}

\begin{proof}
Replacing each field by its even part under
\((t,X)\mapsto(-t,-X)\) preserves every row bound and its target.
It also preserves the common phase. Inversion maps a row to the
row starting at the negative final event with the same direction,
after reversing the integration variable.
Let \({k}_{i1}^+\) denote these even pair fields. Put
\[
 {\Phi}_i(t)=-\frac12\int_0^t\pi {k}_{i1}^+(s,0)\,ds .
\]
Lemma~\ref{law:lem:onephase} supplies bounded \({\Phi}_i\) and the
increment cap \(\sigma=1\). The relative-history identity is
\({\Phi}_i'''={\mathsf e}_i-{\mathsf e}_1\).
Apply Theorem~\ref{law:thm:increment} in the transverse plane or
on the fixed line.
\end{proof}

\begin{lemma}[Separation of distinct phases]
\label{law:lem:phase-separation}
Suppose \(p\ne {\widetilde p}\) are unit vectors, \({\mathsf A},{\widetilde{\mathsf A}}\) are bounded matrix
profiles, \({\mathsf C}\) is constant, and every row of
\[
 {k}(t,X)={\mathsf A}(t-p\cdot X)-{\widetilde{\mathsf A}}(t-{\widetilde p}\cdot X)+{\mathsf C}
\]
has absolute value at most two. There exist constant matrices
\({\mathsf A}_*,{\widetilde{\mathsf A}}_*\) such that \({\mathsf A}-{\mathsf A}_*\) and \({\widetilde{\mathsf A}}-{\widetilde{\mathsf A}}_*\), considered as
separate one-phase fields, obey the same row bound.
\end{lemma}

\begin{proof}
The map from a starting event to its two phases is onto
\(\mathbb R^2\), including when \({\widetilde p}=-p\).
Choose a common sequence \({\mathcal A_{\rm av}}\to\infty\) along which the symmetric
averages of both bounded profiles converge to \({\mathsf A}_*,{\widetilde{\mathsf A}}_*\).
A bounded fixed translation changes such an average by \(O({\mathcal A_{\rm av}}^{-1})\).
Average a row over both starting phases. For each fixed direction
and length its limit is
\[
 \frac L2 {\nu}^T({\mathsf A}_*-{\widetilde{\mathsf A}}_*+{\mathsf C}){\nu} .
\]
Since the bound holds for arbitrarily large finite \(L\), this
constant matrix is zero. Average instead over only the second phase.
Its translated profile averages tend to \({\widetilde{\mathsf A}}_*\) at every point of
the fixed row, leaving the row of \({\mathsf A}-{\mathsf A}_*\). Dominated convergence
retains the bound two. Interchange the phases for \({\widetilde{\mathsf A}}-{\widetilde{\mathsf A}}_*\).
\end{proof}

\begin{proposition}[The plane class with unknown propagation direction]
\label{law:prop:B}
Consider a complete compatible frozen cloud for which the physical
posterior reduction has the following two alternatives.
If all limiting propagation directions coincide, its bounded pair
fields are one-phase fields with individual central-history cap one.
Otherwise its target list is, up to a common translation,
\[
 V_i=-\frac12{\mathsf A}_i''(0),
\]
where the bounded individual profiles \({\mathsf A}_i\) have individual
Lipschitz cap one for \(-{\mathsf A}_i''/2\), and their pair fields are
\({\mathsf A}_i(t-p_i\cdot X)-{\mathsf A}_j(t-p_j\cdot X)+\mathsf C_{ij}\).
Then, for every \({\vartheta}>0\),
\begin{equation}
 \operatorname{rad}\{V_i\}
 \leq\frac35{\vartheta}^{-3}+\frac34{\vartheta}.
 \label{law:eq:B-rule}
\end{equation}
Its optimum is \(C_B=(12/5)^{1/4}\).
\end{proposition}

\begin{proof}
In the common-direction case,
Proposition~\ref{law:prop:one-sense} gives the smaller measured
coefficient \(3J_2/10<3/5\).
Otherwise every candidate has a partner with a distinct direction.
Lemma~\ref{law:lem:phase-separation} and
\eqref{law:eq:onephase-individual}, with \({D_{\rm rec}}=1\), give
\[
 \|V_i\|_{\mathrm{op}}\leq\frac35{\vartheta}^{-3}+\frac34{\vartheta}
\]
for every \(i\). Zero is one common centre for these representatives.
This proves \eqref{law:eq:B-rule}; minimisation gives the stated
constant.
\end{proof}

The alternatives in Proposition~\ref{law:prop:B} are hypotheses
about the physical compatible-set limit. Proposition~\ref{ed:prop:upperB}
proves both alternatives, including coalescing directions, from the
fixed-prior experiment. No angular convergence rate is assumed.

\begin{definition}[Linearised synchronous vacuum system]
\label{ed:def:linear-vacuum}
A $C^2$ symmetric field $k$ satisfies the linearised synchronous vacuum
system if, for $a,b\in\{1,2,3\}$ and repeated spatial index $c$ summed,
\[
\begin{split}
 k_{ab,tt}&=\Delta_X k_{ab}+\partial_a\partial_b\operatorname{tr}k
       -\partial_a\partial_c k_{cb}-\partial_b\partial_c k_{ca},\\
 (\operatorname{tr}k)_{tt}&=0,\qquad
 \partial_t(\partial_b k_{ab}-\partial_a\operatorname{tr}k)=0.
\end{split}
\]
Here $\Delta_X=\sum_{a=1}^3\partial_a^2$ is the spatial Laplacian.
Lemma~\ref{ed:lem:linearised-vacuum} derives this system from the exact
vacuum equations for the physical limits.
\end{definition}

\begin{proposition}[Both senses on one symmetry axis]
\label{law:prop:C}
Suppose the bounded even pair fields depend only on \(t,z\), obey
the linearised vacuum equations, and have complete row bound two.
Suppose their central target histories have individually
\(1\)-Lipschitz representatives. Then
\[
 \operatorname{rad}\leq\frac{6}{5\sqrt3}{\vartheta}^{-3}+\frac34{\vartheta}
 \quad({\vartheta}>0),
 \qquad
 \inf_{\vartheta}\left(\frac{6}{5\sqrt3}{\vartheta}^{-3}+\frac34{\vartheta}\right)
 =\left(\frac{24}{5\sqrt3}\right)^{1/4}.
\]
\end{proposition}

\begin{proof}
Rotate the symmetry axis to \(e_3\). With transverse indices
\(a,b\in\{1,2\}\) and \(T=k_{11}+k_{22}\), the linearised equations
give
\[
 k_{ab,tt}=k_{ab,zz},\quad k_{a3,tt}=0,\quad
 k_{33,tt}=T_{zz},\quad T_{tt}+k_{33,tt}=0.
\]
Taking the transverse trace gives \(T_{tt}=T_{zz}\), and therefore
\(T_{tt}=k_{33,tt}=0\). The target differences are in the
trace-free transverse plane.
Horizontal rays through \(z=0\), tested in every transverse unit
direction, give
\[
 \left\|\int_a^b k_{\perp\perp}(s,0)\,ds\right\|_{\mathrm{op}}
 \leq4.
\]
Thus the projected primitive
\(-\frac12\int_0^t\pi k(s,0)\,ds\) has increment cap two.
Theorem~\ref{law:thm:increment} applies with
\(\sigma=2\) and \(J_2=2/\sqrt3\).
\end{proof}

\subsection{Explicit complete frozen equality clouds}

The following clouds attain the upper values with every null row
retained. They are exact frozen examples, not by themselves exact
nonlinear vacuum spacetimes.
Let \({q_{\rm E}}\) be the Euler spline used above and put
\[
 \Phi_C(s)=C^4{q_{\rm E}}(s/C),\qquad
 \operatorname{osc}\Phi_C=\frac5{12}C^4,\qquad
 \Phi_C'''(0)=C.
\]
For a fixed axis \(e_3\), let \(\mathsf H(w)\) denote its transverse
trace-free polarisation matrix.

\paragraph{A fixed polarisation axis.}
Take \(w_1=(1,0),w_2=(-1,0)\) on a line and
\[
 k_i(t,X)=-2\Phi_C'(t-X_3)\mathsf H(w_i),
 \qquad C^4=6/5.
\]
The targets are the opposite matrices \(C\mathsf H(w_i)\).

\paragraph{One sense, arbitrary polarisation.}
Choose an equilateral triple of planar unit vectors.
Use the same one-phase fields, now with
\[
 C^4=4\sqrt3/5.
\]
The target triangle has radius \(C\).

For either one-sense construction, write
\(\nu=(\nu_\perp,\mu)\), with \(\nu_\perp\in\mathbb R^2\), and, when
\(|\mu|<1\), put \(\upsilon=(\nu_\perp,0)/\sqrt{1-\mu^2}\in\mathbb R^3\).
The exact row difference is
\[
 \mathscr L_{\mathfrak q}(k_i-k_j)
 =-(1+{\mu})\,{\upsilon}^T(\mathsf H(w_i)-\mathsf H(w_j)){\upsilon}\,
       \{\Phi_C(s_{\mathrm{out}})-\Phi_C(s_{\mathrm{in}})\}.
\]
Here $s_{\mathrm{in}}$ and $s_{\mathrm{out}}$ are the starting and
ending values of $t-X_3$ along the row. Its absolute value is at most
\(2\|\mathsf H(w_i)-\mathsf H(w_j)\|_{\mathrm{op}}\operatorname{osc}\Phi_C=2\).
For \(|{\mu}|=1\) the contraction is identically zero.
The row bound is approached by nearly aligned rays with fixed
phase endpoints at opposite extrema of \(\Phi_C\), in an eigenaxis
of the polarisation difference.

\paragraph{Either sense on a line, and arbitrary direction.}
Let \({\mathsf H}\) have transverse eigenvalues \(1,-1\), and put
\[
 k_+(t,X)=-2\Phi_C'(t-X_3){\mathsf H},\qquad
 k_-(t,X)= 2\Phi_C'(t+X_3){\mathsf H},\qquad C^4=12/5.
\]
Their targets are \(C{\mathsf H},-C{\mathsf H}\).
Write $\Delta_\pm\Phi_C$ for the difference of $\Phi_C$ between
the ending and starting phases $t\pm X_3$ along a row.
The formulas at $|\mu|=1$ mean their continuous, zero-contraction
limits. For every row,
\[
 \mathscr L_{\mathfrak q}(k_+-k_-)
 =-{\upsilon}^T{\mathsf H}{\upsilon}\big\{(1+{\mu})\Delta_-\Phi_C+
                         (1-{\mu})\Delta_+\Phi_C\big\}.
\]
Its absolute value is at most
\(2\operatorname{osc}\Phi_C=2\). A horizontal link through
\(z=0\) from phase \(-C\) to \(C\), in an eigenaxis of \({\mathsf H}\),
attains the bound. The cloud lies already in the two-sense
single-axis plane class, hence also in the arbitrary-direction
plane class.

\paragraph{Collisions on one axis.}
Use the three equilateral \(w_i\) and
\[
 k_i(t,X)=-\{\Phi_C'(t-X_3)+\Phi_C'(t+X_3)\}\mathsf H(w_i),
 \qquad C^4=8\sqrt3/5.
\]
The targets are \(C\mathsf H(w_i)\). Their exact row difference is
\[
 -\frac12{\upsilon}^T(\mathsf H(w_i)-\mathsf H(w_j)){\upsilon}
 \big\{(1+{\mu})\Delta_-\Phi_C+(1-{\mu})\Delta_+\Phi_C\big\}.
\]
It is bounded by
\(\sqrt3\,\operatorname{osc}\Phi_C=2\).
A horizontal central link with the same extremal endpoints
attains that bound. The exact nonlinear construction is a
separate part of the physical reduction.

\begin{remark}[What the factorisation does and does not say]
\label{law:rem:factors}
For the four declared full priors, the sharp values have the common
form
\[
 C^4=\frac65\,\sigma\,\tau.
\]
The factors describe mechanisms that attain the sharp radius
\emph{together in one compatible limiting cloud}.
They are not independent membership tests.
In particular the unknown-direction plane class contains both an
opposite-sense binary cloud and a same-sense polarisation triangle.
It does not thereby combine the two gains. Distinct-phase
separation gives one common centre at the binary bound, while
the common-direction branch has the strictly smaller coefficient
\((4\sqrt3/5)^{1/4}\).
The collision cloud does combine the standing-wave difference
with the equilateral measured cloud.

Thus unknown propagation direction adds no further leading cost
\emph{within the declared class of single plane waves}, once the
sense on a line is already unknown. This does not assert the same
statement for general vacuum, arbitrary observation domains or
arbitrary subclasses of the controlled prior.
\end{remark}

\[
\begin{array}{l|c|c|c|c}
 \text{class}&\sigma&\tau&C^4&C\\ \hline
 \text{one direction, one polarisation axis}
   &1&1&6/5&1.046635139392\ldots\\
 \text{one direction, arbitrary polarisation}
   &1&2/\sqrt3&4\sqrt3/5&1.084957318309\ldots\\
 \text{either sense on a line, or any plane direction}
   &2&1&12/5&1.244665954576\ldots\\
 \text{collisions on one axis}
   &2&2/\sqrt3&8\sqrt3/5&1.290238962407\ldots
\end{array}
\]

In the first row,
\[
 C^4=\frac14\,\frac{24}{5}=\frac65.
\]
This is the scalar Kolmogorov constant with the normalised
function-value uncertainty quartered. The quarter is not a new
scalar inequality; it is supplied by the complete timestamp
observation reduction. The exact physical equality statements
require both the posterior upper reduction and the admitted
nonlinear lower constructions.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\begin{scope}
 \node[anchor=west,font=\bfseries] at (0,3.25) {(a) Travelling-wave response};
 \foreach \x in {0.5,1.3,2.1,2.9,3.7,4.5}
   \draw[gray!45] (\x,.35)--(\x,2.65);
 \draw[->,thick] (.3,2.85)--(4.9,2.85) node[right] {$p$};
 \draw[->,very thick,blue!65!black] (.35,.75)--(4.5,1.3);
 \node[below,text=blue!65!black] at (2.5,.6) {nearly alongside: $1+\mu\to2$};
 \draw[->,very thick,orange!80!black] (1.1,.75)--(1.1,2.3);
 \node[anchor=west,text=orange!80!black] at (1.35,2.05)
    {across: $1+\mu=1$};
 \node[anchor=west] at (0,-.05) {$\mu=p\cdot\nu$; fixed phase endpoints};
\end{scope}
\begin{scope}[xshift=7.2cm]
 \node[anchor=west,font=\bfseries] at (-.65,3.25) {(b) Measured polarisation geometry};
 \draw[very thick,blue!65!black] (-.45,1.35)--(1.15,1.35);
 \fill[blue!65!black] (-.45,1.35) circle(2pt);
 \fill[blue!65!black] (1.15,1.35) circle(2pt);
 \fill (.35,1.35) circle(1.2pt);
 \node[below,align=center,text width=2.2cm] at (.35,.65) {pair\\radius $1$};
 
 \begin{scope}[shift={(3.0,1.45)},scale=.8]
  \draw[gray!55] (0,0) circle(1.15470054);
  \draw[very thick,orange!80!black]
    (90:1.15470054)--(210:1.15470054)--(330:1.15470054)--cycle;
  \foreach \a in {90,210,330}
    \fill[orange!80!black] (\a:1.15470054) circle(2.5pt);
  \fill (0,0) circle(1.5pt);
  \draw[dashed] (0,0)--(90:1.15470054);
 \end{scope}
 \node[below,align=center,text width=2.4cm] at (3.0,.65)
    {triangle\\radius $2/\sqrt3$};
 \node at (1.7,-.65) {Both clouds have diameter $2$.};
\end{scope}
\end{tikzpicture}
\caption{The two factors. Panel (a) illustrates the coefficient
$1+\mu$ in the one-phase row integral at fixed phase endpoints.
The nearly aligned limit has twice the transverse coefficient;
the exactly parallel contraction is zero
(Lemma~\ref{law:lem:onephase}). Panel (b) compares clouds of equal
diameter in the Euclidean polarisation plane. The triangle increases
the enclosing radius by $2/\sqrt3$. The physical coefficients contain
the fourth root of the jointly attained factors.}
\label{fig:two-factors}
\end{figure}

\section{One physical experiment}\label{sec:experiment}
The experiment is fixed before its error tolerance tends to zero.
The definitions distinguish geometric controls, the information released,
and the additional membership assumptions needed for an equality.
Units have light speed one and signature $(-,+,+,+)$.

\begin{definition}[Tube and coordinates]\label{ed:def:tube}
Fix $t_{\rm init}<0<t_{\rm end}$, $\eta_{\rm pre}>0$ and
$\rho_{\rm out}>0$. The coordinate tube and target event are
\[
 \mathcal T=(t_{\rm init}-\eta_{\rm pre},t_{\rm end})
       \times B_{\rho_{\rm out}}(0)\subset\mathbb R^4,
 \qquad o=(0,0).
\]
Here $B_\rho(0)$ is a Euclidean spatial ball. The coordinates are
$x^0=t$ and $x=(x^1,x^2,x^3)$. Spatial indices range from $1$ to $3$;
spacetime indices range from $0$ to $3$. A synchronous metric is
$g=-dt^2+\gamma_{g,ij}(t,x)dx^i dx^j$, with $\gamma_g$ positive
definite. Every curve $x=\mathrm{constant}$ is a unit-speed timelike
geodesic. A coordinate multi-index is
$\alpha=(\alpha_0,\alpha_1,\alpha_2,\alpha_3)$, with
$|\alpha|=\sum_{j=0}^3\alpha_j$.

Fix compact product cylinders
\[
 \mathcal T_{\rm der}\subset\operatorname{int}\mathcal T_{\rm pil}
 \subset\operatorname{int}\mathcal T_{\rm obs}\subset\mathcal T,
\]
containing a neighbourhood of the central segment
$\{(t,0):t_{\rm init}\le t\le t_+\}$ for a fixed $t_+>0$.
Fix $\rho_{\rm margin}>0$ smaller than every distance between the
successive relevant boundaries. The observation time extent is at
most $T_{\max}$. All these domains and numbers are independent of
the timestamp tolerance.
\end{definition}

\begin{definition}[Calibration prefix]\label{ed:def:calibration}
Fix an open interval $I_{\rm pre}$ with
$t_{\rm init}\in I_{\rm pre}\subset(t_{\rm init}-\eta_{\rm pre},0)$.
Every candidate metric satisfies
\[
 \gamma_g(t,x)=I_3\qquad
 ((t,x)\in I_{\rm pre}\times B_{\rho_{\rm out}}(0)).
\]
The spatial labels, axes and clock origins are calibrated on this same
prefix. A clock with label $x$ records proper time $t$. The phrase
initially at rest refers to this synchronous congruence, not to
constant later physical separations. $I_j$ denotes the $j$ by $j$
identity matrix.
\end{definition}

\begin{definition}[Target, frame and loss]\label{ed:def:target}
For a smooth synchronous metric with the calibrated flat prefix, put
$\mathsf M_g(t)=\gamma_g(t,0)$ and define the parallel spatial frame
$F_g(t)$ by
\begin{equation}\label{up:frame}
 F_g'=-\tfrac12\mathsf M_g^{-1}\mathsf M_g'F_g,
 \qquad F_g(t_{\rm init})=I_3.
\end{equation}
Its columns are spatial vectors. Differentiation shows
$F_g^T\mathsf M_gF_g=I_3$. The electric tide in that frame is
\begin{equation}\label{up:target}
 \mathcal E_g(t)=F_g(t)^T
 \left[-\tfrac12\mathsf M_g''(t)
 +\tfrac14\mathsf M_g'(t)\mathsf M_g(t)^{-1}\mathsf M_g'(t)\right]F_g(t).
\end{equation}
This fixes the curvature convention: relative acceleration is
$-\mathcal E_g\xi$ for separation $\xi$ in the parallel frame.
The target is $\mathcal E_g(0)$. An estimate can be any real symmetric
$3$ by $3$ matrix, and its loss is
$\|\widehat{\mathcal E}-\mathcal E_g(0)\|_{\rm op}$.
The spectral norm $\|\cdot\|_{\rm op}$ is the largest absolute
eigenvalue. In vacuum $\operatorname{tr}\mathcal E_g=0$, but estimates
are not restricted to trace-free matrices.
\end{definition}

\begin{definition}[Fixed prior and all controls]\label{ed:def:prior}
Fix the domains and prefix above, numbers
$0<\underline\gamma<\overline\gamma<\infty$, derivative bounds
$M_1,M_2,M_3>0$, a closed interval $I_{\rm tide}$ containing zero
in its interior, and $D_{\rm tide}>0$.
The prior $\mathfrak P$ is any nonempty set of smooth metrics
$g=-dt^2+\gamma_g dx^2$ on the tube such that
\[
 \operatorname{Ric}(g)=0,\quad
 \underline\gamma I_3\le\gamma_g\le\overline\gamma I_3,
 \quad
 \sup_{\mathcal T}\|\partial^\alpha\gamma_g\|_{\rm op}
       \le M_j\quad(|\alpha|=j,\ 1\le j\le3),
\]
with the common prefix, and
\begin{equation}\label{up:D}
 \sup_{t\in I_{\rm tide}}\|\mathcal E_g'(t)\|_{\rm op}
       \le D_{\rm tide}.
\end{equation}
The interval $I_{\rm tide}\times\{0\}$ lies in
$\operatorname{int}\mathcal T_{\rm der}$.
The derivative in \eqref{up:D} is the covariant proper-time derivative
written in the parallel frame. No fourth coordinate derivative is
bounded. The full list of fixed domains and constants, including the
local-query margin in Definition~\ref{ed:def:legal}, is denoted
$\boldsymbol\Theta$. Neither the list nor the prior changes with
the noise. The notation $O_{\boldsymbol\Theta}(h^j)$ means a bound
$\mathfrak c(\boldsymbol\Theta)h^j$ for
$0<h<h_0(\boldsymbol\Theta)$; further fixed arguments are displayed
when relevant.
\end{definition}

\begin{lemma}[A preparation time before the entire pilot]
\label{ed:lem:preparation-layout}
For the domains and prefix of Definitions~\ref{ed:def:tube} and
\ref{ed:def:calibration}, the lower time endpoints of the derivative
and pilot cylinders can be increased, and the positive margin reduced,
so that a fixed $t_{\rm prog}\in I_{\rm pre}$ precedes every pilot
emission. The revised cylinders still contain a neighbourhood of the
entire central segment from $t_{\rm init}$ to $t_+$. No metric,
prior, derivative control or observation domain is changed.
\end{lemma}
\begin{proof}
Let $a_{\rm der}$ be the original derivative cylinder's lower time
endpoint and set $a_{\rm prep}=\max\{a_{\rm der},\inf I_{\rm pre}\}$.
Both numbers are below $t_{\rm init}$ by the stated interior
conditions. Choose
\[
 t_{\rm prog}=\frac{3a_{\rm prep}+t_{\rm init}}4,
 \quad t_{\rm pil}=\frac{a_{\rm prep}+t_{\rm init}}2,
 \quad t_{\rm der}=\frac{a_{\rm prep}+3t_{\rm init}}4.
\]
These times belong to the prefix and obey
$a_{\rm prep}<t_{\rm prog}<t_{\rm pil}<t_{\rm der}<t_{\rm init}$.
Replace the pilot and derivative lower endpoints by $t_{\rm pil}$
and $t_{\rm der}$. Their upper endpoints and spatial balls remain
unchanged. All required inclusions are strict. Choose the new margin
smaller than the finitely many positive boundary separations. Each
control is inherited by restriction, while all pilot emissions now
occur at least $t_{\rm pil}-t_{\rm prog}>0$ after programming.
If the original $I_{\rm tide}$ begins before the new derivative
cylinder, choose a smaller fixed closed interval $I_{\rm tide,loc}$
around zero in their intersection. Use this local interval for scaled
target limits. The prior still obeys its original bound on the full
$I_{\rm tide}$; no member is added by this proof restriction.
\end{proof}
Henceforth the cylinder names denote this fixed choice when a
truncation is needed. The example below already has such a choice,
with $t_{\rm prog}=-67/16$. The choice precedes the noise limit.
When no restriction is needed, $I_{\rm tide,loc}=I_{\rm tide}$.

\begin{definition}[Query]\label{ed:def:query}
A query is a triple $\mathfrak a=(t_e,x_e,x_r)$: two distinct
prefix-calibrated clock labels $x_e\ne x_r$ and a programmed proper
emission time $t_e$. The labels and programmed emission time are exact
inputs. Only a reception timestamp is released. No separate exact
direction, frequency, arrival-order, availability or trigger record is
supplied. Finite predetermined catalogues can be programmed on the
common prefix and decoded offline after their scheduled receptions.
\end{definition}

\begin{definition}[Legal reception and local causal margin]
\label{ed:def:legal}
In a metric $g$, a query $\mathfrak a=(t_e,x_e,x_r)$ is legal if
the first future null reception at $x_r$, computed using causal
curves within $\mathcal T_{\rm obs}$, is distinct from emission,
is represented by a unique null geodesic in that domain, and is a
regular null shooting root: after the future null condition fixes the
initial temporal velocity, the spatial endpoint map has an invertible
Jacobian in the three initial spatial velocity components.
Write its proper time as
$T_g(\mathfrak a)$. A path outside the observation domain does not
define the prescribed local reception.

Every local triple whose emitting event, or whose spatial midpoint at
the emitting time, lies in $\mathcal T_{\rm pil}$ and which has
$0<|x_r-x_e|\le\ell_{\rm caus}$ is admitted to the experiment,
where $\ell_{\rm caus}>0$ is fixed. It must have its local null branch
inside $\operatorname{int}\mathcal T_{\rm obs}$ for every prior model,
with fixed bounds
\[
 c_-|x_r-x_e|\le T_g(\mathfrak a)-t_e\le c_+|x_r-x_e|,
 \qquad 0<c_-<c_+.
\]
The domains supply the boundary margin. The local shooting lemma in
Section~\ref{sec:transfer} derives a uniform inverse bound for the
normalised shooting derivative from ellipticity and the $C^2$ bounds,
and gives the same property for convex interpolations of two spatial
metrics. This is the quantitative causal condition used for all
prepared blocks. Longer queries may be legal under the first paragraph;
the lower bounds cover every such legal query.
\end{definition}

\begin{definition}[Compatible set]\label{ed:def:compatible}
For a prior $\mathfrak P$, tolerance $\delta>0$ and finite released
history $\mathscr H_j=((\mathfrak a_1,y_1),\ldots,(\mathfrak a_j,y_j))$,
define
\[
 \mathfrak C_\delta(\mathscr H_j)=
 \{g\in\mathfrak P: \mathfrak a_i\text{ is legal in }g,
       \ |T_g(\mathfrak a_i)-y_i|\le\delta\ (1\le i\le j)\}.
\]
For the empty history this set is $\mathfrak P$. It is a feasible set
of actual metrics, not a Bayesian posterior. Any enlarged tolerance in
the finite-net decoder is displayed explicitly; it does not change
the experiment's error bound.
\end{definition}

\begin{definition}[Safe protocol]\label{ed:def:protocol}
A protocol has a standard Borel private seed space with fixed
probability law, measurable rules choosing successive queries from the
seed and released history, and a measurable symmetric-matrix output.
At every reached history its next query must be legal in every member
of $\mathfrak C_\delta(\mathscr H_j)$; this is safety.
Finitely or countably many queries are allowed. In the latter case the
output is measurable in the seed and full countable transcript.
A finite predetermined protocol fixes its query list before any data
and has a measurable offline decoder. Its finite list length may
depend on $\delta$ and the prior. No noiseless availability or physical
arrival-order channel is released.
\end{definition}

\begin{definition}[Error strategy]\label{ed:def:error}
For fixed true metric $g$, a permitted error strategy is a sequence
of measurable functions of $g$, the queries chosen so far and the
released past, taking values $\epsilon_j\in[-\delta,\delta]$.
It releases $y_j=T_g(\mathfrak a_j)+\epsilon_j$ and may react to
the current query, without observing unrevealed future private seed
values. This bounded adversarial model specifies a deterministic
timestamp tolerance, not a distribution for hardware noise. The
supremum over permitted errors makes the guarantee independent of an
unassumed stochastic error law.
\end{definition}

\begin{definition}[The two risks and recovery scales]\label{ed:def:risks}
For the fixed prior and experiment, put
\[
 \mathcal R_{\rm all}(\mathfrak P,\delta)
 =\inf_{\Pi\ {\rm safe}}\sup_{g\in\mathfrak P}
   \sup_{\text{permitted error strategies}}
   \mathbb E_\Pi\|\widehat{\mathcal E}_\Pi-\mathcal E_g(0)\|_{\rm op}.
\]
The expectation averages the protocol's private seed. The risk
$\mathcal R_{\rm pred}$ restricts the infimum to finite predetermined
protocols; thus $\mathcal R_{\rm all}\le\mathcal R_{\rm pred}$.
The physical recovery width and target scale are
\begin{equation}\label{eq:scales}
 h=(\delta/D_{\rm tide})^{1/4},\qquad S=D_{\rm tide}h.
\end{equation}
All limits below fix the prior and its controls while
$\delta\downarrow0$.
\end{definition}

\begin{definition}[Four physical classes]\label{ed:def:classes}
For a fixed calibrated unit vector $p$, let $\mathfrak P_p$ be the
controlled exact vacuum plane metrics with
\begin{equation}\label{phy:plane}
 \gamma_g(t,x)=I_3+\mathsf A_g(t-p\cdot x),
 \qquad \mathsf A_g(s)p=0,
\end{equation}
where $\mathsf A_g$ is a smooth symmetric profile.
For a fixed transverse orthonormal basis,
$\mathfrak P_{p,\mathsf H}$ is its diagonal subclass, with both signs
of tidal amplitude allowed; $\mathsf H$ is the unit transverse
trace-free matrix specifying that eigenbasis. Put
\[
 \mathfrak P_{\pm p}=\mathfrak P_p\cup\mathfrak P_{-p},
 \qquad\mathfrak P_{\rm dir}=\bigcup_{|p|=1}\mathfrak P_p.
\]
For a fixed calibrated unit axis $e$, $\mathfrak P_{\rm ax}(e)$
consists of the controlled exact vacuum metrics depending only on
$t,e\cdot x$. It fixes the same axis across all candidates and includes
nonlinear collisions. The four rows are
$\mathfrak P_{p,\mathsf H}$, $\mathfrak P_p$,
$\mathfrak P_{\pm p}$ or $\mathfrak P_{\rm dir}$, and
$\mathfrak P_{\rm ax}(e)$, with constants
\[
 C_0=(6/5)^{1/4},\quad C_A=(4\sqrt3/5)^{1/4},\quad
 C_B=(12/5)^{1/4},\quad C_C=(24/(5\sqrt3))^{1/4}.
\]
\end{definition}

\subsection{Separate admission hypotheses}
The upper bounds require only the controls above. Matching lower
bounds additionally require membership of the following families in
the same prior. No such membership is inferred for an arbitrary
smaller subclass.

Fix $\psi\in C_c^\infty(\mathbb R)$ with
$\|\psi^{(4)}\|_\infty\le1$, $\psi'''(0)>0$, and a slack
$0<\lambda<1$. For a real symmetric trace-free $2$ by $2$ matrix
$\mathsf H_\perp$ of spectral norm one, put
$\mathsf H=\operatorname{diag}(\mathsf H_\perp,0)$.
For a sense $\varsigma\in\{-1,1\}$ and a width
$\varepsilon>0$, define the Jacobi matrix by
\[
 \mathsf J''(s)=-\varsigma\lambda D_{\rm tide}\varepsilon
      \psi'''(s/\varepsilon)\mathsf H_\perp\mathsf J(s),
 \qquad \mathsf J=I_2,\quad\mathsf J'=0
       \quad\hbox{before the pulse}.
\]
Its one-wave metric is
$-dt^2+dz^2+dy^T\mathsf J(t-\varsigma z)^T
\mathsf J(t-\varsigma z)dy$ in coordinates $x=(y,z)$ with the
specified propagation axis. Lemma~\ref{law:lem:rosen-admission}
verifies this construction. The map $w\mapsto\mathsf H(w)$ from
polarisation vectors to matrices was defined in
Section~\ref{law:sec:rows}.

\begin{hypothesis}[Fixed-polarisation admission]\label{ed:hyp:admission0}
For every fixed $\psi,\lambda$ as above, the one-wave pair with
common sense $\varsigma=1$ and transverse polarisations
$\mathsf H_\perp,-\mathsf H_\perp$
belongs to the same fixed $\mathfrak P_{p,\mathsf H}$ whenever
$0<\varepsilon<\varepsilon_{\rm adm}
(\boldsymbol\Theta,\psi,\lambda,\mathsf H)$.
\end{hypothesis}

\begin{hypothesis}[One-sense polarisation admission]
\label{ed:hyp:admissionA}
For every fixed $\psi,\lambda$ and equilateral triple of unit
polarisation vectors $w_1,w_2,w_3$, the three one-wave metrics with
common sense $\varsigma=1$ and matrices $\mathsf H_\perp(w_j)$ belong
to the same fixed $\mathfrak P_p$ whenever
$0<\varepsilon<\varepsilon_{\rm adm}
(\boldsymbol\Theta,\psi,\lambda,w_1,w_2,w_3)$.
\end{hypothesis}

\begin{hypothesis}[Opposite-sense admission]\label{ed:hyp:admissionB}
For every fixed $\psi,\lambda,\mathsf H$, the two one-wave metrics
with $\varsigma=1,-1$ in both the curvature profile and phase belong
to the same fixed $\mathfrak P_{\pm p}$ whenever
$0<\varepsilon<\varepsilon_{\rm adm}
(\boldsymbol\Theta,\psi,\lambda,\mathsf H)$.
Their membership also suffices for the larger $\mathfrak P_{\rm dir}$.
\end{hypothesis}

\begin{hypothesis}[Collision-triangle admission]\label{ed:hyp:admissionC}
For every fixed $\psi,\lambda$ and equilateral unit triple
$w_1,w_2,w_3$, put
\[
\begin{gathered}
 \varphi^{\rm in}_\varepsilon(s)
   =-\tfrac12\lambda D_{\rm tide}\varepsilon^3\psi'(s/\varepsilon),\\
 \qquad (r^{\rm in}_\varepsilon)''
   =-((\varphi^{\rm in}_\varepsilon)')^2r^{\rm in}_\varepsilon,
 \\
 r^{\rm in}_\varepsilon=1,\quad(r^{\rm in}_\varepsilon)'=0
       \quad\hbox{before the pulse}.
\end{gathered}
\]
On an early slice $t=-T_{\rm dev}$ before overlap, take longitudinal
factor $a_\parallel=1$, $\partial_ta_\parallel=0$, polarisation
field $\varphi=\varphi^{\rm in}_\varepsilon(t-z)
+\varphi^{\rm in}_\varepsilon(t+z)$ and area field
$\beta=\log r^{\rm in}_\varepsilon(t-z)
+\log r^{\rm in}_\varepsilon(t+z)$, together with their time
derivatives. The future domain of dependence of the initial spatial
slab contains the entire physical tube. The three exact developments, rotated to
the polarisations $\mathsf H(w_j)$, belong to the same fixed
$\mathfrak P_{\rm ax}(e)$ whenever
$0<\varepsilon<\varepsilon_{\rm adm}
(\boldsymbol\Theta,\psi,\lambda,w_1,w_2,w_3)$.
Existence, uniqueness on the needed domain, and all required controls
are proved in Section~\ref{sec:collision-complete}.
\end{hypothesis}

\begin{example}[Concrete controls]\label{ed:example:controls}
One choice is
\[
\begin{gathered}
 t_{\rm init}=-4,\quad\eta_{\rm pre}=1/2,
 \quad t_{\rm end}=1/2,\quad\rho_{\rm out}=1,\quad t_+=1/16,
 \quad I_{\rm pre}=(-17/4,-13/4),\\
 \mathcal T_{\rm der}=[-65/16,1/8]\times\overline B_{1/2},\quad
 \mathcal T_{\rm pil}=[-33/8,1/4]\times\overline B_{5/8},\quad
 \mathcal T_{\rm obs}=[-17/4,3/8]\times\overline B_{3/4},\\
 \rho_{\rm margin}=1/32,\quad T_{\max}=5,\quad
 I_{\rm tide}=[-1/16,1/16],\quad D_{\rm tide}=1,\\
 \underline\gamma=99/100,\quad\overline\gamma=101/100,
 \quad M_1=M_2=10^{-4},\quad M_3=12,\\
 \ell_{\rm caus}=10^{-6},\qquad c_-=9/10,\qquad c_+=11/10.
\end{gathered}
\]
Take the full controlled class with this local-query experiment.
The local shooting lemma verifies the stated causal numbers directly.
The flat metric belongs to the class. For each fixed smooth compact
profile and slack, the one-wave and collision constructions are flat
on the prescribed prefix, converge to the flat metric in $C^2$, and
have each original third partial bounded by $2\lambda+o(1)<12$.
Their proper derivative is at most $\lambda+o(1)<1$, with the exact
one-wave bound $\lambda\|\psi^{(4)}\|_\infty$.
The construction lemmas prove these estimates; thus the full class
satisfies all four admission hypotheses below a width threshold
depending on these controls, the fixed profile, slack and finite
polarisation family. This example adds no assumption to the upper
theorem for other controlled priors.
\end{example}

\section{From finite timestamps to complete limiting rows}\label{sec:transfer}
The prior and experiment are Definitions~\ref{ed:def:prior}--\ref{ed:def:risks}.
The fixed data are \(\boldsymbol\Theta\). Constants with this argument do not
depend on the unknown metric, errors or size of a compatible list. The scales
are \(h=(\delta/D_{\rm tide})^{1/4}\) and \(S=D_{\rm tide}h\).
Compactness below is compactness of scaled finite lists, not an assertion
that the smooth vacuum prior is closed.
For indexed models $g_i$, write $\gamma_i=\gamma_{g_i}$ and
$\mathcal E_i=\mathcal E_{g_i}$. For one common query $\mathfrak a$
under discussion, $T_i$ abbreviates the absolute reception time
$T_{g_i}(\mathfrak a)$.

\subsection{The pilot and a common actual reference}

\begin{lemma}[Local shooting and the cubic pilot remainder]
\label{ed:lem:pilot-expansion}\label{up:pilot-expansion}
Assume the ellipticity, derivative and cylinder-margin conditions of
Definition~\ref{ed:def:prior}. At a centre \((t,x)\in\mathcal T_{\rm pil}\),
in a Euclidean unit direction \(\nu\), use the labels \(x\pm\ell\nu/2\)
and emission \(t\). For
\(0<\ell<\ell_{\rm sh}(\boldsymbol\Theta)\) the regular future
reception \(T_g(t,x,\nu;\ell)\) exists in \(\mathcal T_{\rm obs}\).
The same local assertion holds for convex combinations of two controlled
spatial metrics, without a vacuum requirement on the combination. There are
bounded coefficients \(\zeta_{\nu,1},\zeta_{\nu,2}\) such that
\begin{equation}\label{up:q-expansion}
 \frac{T_g-t}{\ell}=\zeta_{\nu,0}
       +\ell\zeta_{\nu,1}+\ell^2\zeta_{\nu,2}
       +\mathscr R_{\rm pil},\qquad
 |\mathscr R_{\rm pil}|\le\mathfrak c_{\rm pil}(\boldsymbol\Theta)\ell^3,
\end{equation}
where \(\zeta_{\nu,0}=\sqrt{\nu^T\gamma_g(t,x)\nu}\).
The reception map is locally Lipschitz in the labels and emission, with
uniform bound, and
\begin{equation}\label{ed:eq:arrival-monotonicity}
 |\partial_tT_g-1|\le\mathfrak c_{\rm sh}(\boldsymbol\Theta)\ell.
\end{equation}
Only three coordinate derivatives of the metric are used.

\smallskip\noindent\emph{Uses:}
Definitions~\ref{ed:def:tube}, \ref{ed:def:prior},
\ref{ed:def:query}, \ref{ed:def:legal}.
\end{lemma}
\begin{proof}
Write \(\Gamma_g\) for the Christoffel coefficients in the fixed
coordinates, viewed as a bilinear map on Euclidean \(\mathbb R^4\).
The identity
\(\partial_\alpha\gamma^{-1}
=-\gamma^{-1}(\partial_\alpha\gamma)\gamma^{-1}\), and its derivative,
bound \(\Gamma_g,\partial\Gamma_g,\partial^2\Gamma_g\) by constants
\(\Lambda_0,\Lambda_1,\Lambda_2\) depending only on the fixed controls.
For example the following conservative choices bound the associated
Euclidean multilinear norms and maxima over coordinate partials:
\begin{align*}
 \Lambda_0&=32(1+\underline\gamma^{-1})M_1,\\
 \Lambda_1&=128(1+\underline\gamma^{-1})^2(M_2+M_1^2),\\
 \Lambda_2&=1024(1+\underline\gamma^{-1})^3
                          (M_3+M_1M_2+M_1^3).
\end{align*}
These follow by inserting the inverse-matrix derivatives into the
Christoffel formula; the displayed factors cover the sums over four
indices. Convex combinations preserve ellipticity and the derivative bounds.

Normalise the affine geodesic by
\[
 y(u)=(t,x-\ell\nu/2)+\ell Y(u),\quad 0\le u\le1.
\]
For a trial spatial initial velocity \(v\), \(|v-\nu|\le1/4\), set
\[
 Y(0)=0,\qquad
 V_{\rm in}(v,\ell)=Y'(0)
 =\left(\sqrt{v^T\gamma_g(t,x-\ell\nu/2)v},v\right).
\]
The square root is positive. The integral equations are
\begin{align}
 V(u)&=V_{\rm in}-\ell\int_0^u
   \Gamma_g((t,x-\ell\nu/2)+\ell Y(s))[V(s),V(s)]\,ds,
   \label{ed:eq:shoot-int-v}\\
 Y(u)&=\int_0^uV(s)\,ds.\label{ed:eq:shoot-int-y}
\end{align}
Put \(V_*=4(1+\sqrt{\overline\gamma})\). On a first interval with
\(|V|\le V_*\), these equations give
\[
 |V-V_{\rm in}|\le\ell\Lambda_0V_*^2,\qquad
 |Y-uV_{\rm in}|\le\tfrac12\ell\Lambda_0V_*^2.
\]
For \(\ell\Lambda_0V_*\le1/8\) and
\(\ell V_*\le\rho_{\rm margin}/4\), these strictly improve the velocity
and domain bounds. The solution therefore continues to \(u=1\).

Let \(\mathsf S_\ell(v)=Y^{\rm sp}(1)\) be the spatial shooting map.
Differentiating the integral equations in \(v\) gives
\[
 \sup_{s\le u}|\partial_vV(s)|
 \le\|\partial_vV_{\rm in}\|
 +\ell(2\Lambda_0V_*+\ell\Lambda_1V_*^2)
       \int_0^u\sup_{r\le s}|\partial_vV(r)|\,ds.
\]
The initial derivative is bounded because
\(v^T\gamma_gv\ge9\underline\gamma/16\).
Gronwall's inequality, followed by integration of \(Y'=V\), proves
\begin{equation}\label{ed:eq:endpoint-shooting}
 |\mathsf S_\ell(v)-v|
 +\|\partial_v\mathsf S_\ell(v)-I\|
 \le\mathfrak c_{\rm sh}(\boldsymbol\Theta)\ell.
\end{equation}
For \(\mathfrak c_{\rm sh}\ell\le1/8\), the map
\(v\mapsto\nu-(\mathsf S_\ell(v)-v)\) is a contraction of the closed
radius-\(1/4\) ball about \(\nu\). Its unique fixed point \(v_\ell\)
satisfies \(\mathsf S_\ell(v_\ell)=\nu\),
\(|v_\ell-\nu|\le\mathfrak c_{\rm sh}\ell\), and the inverse shooting
derivative has norm at most two. The null constraint is conserved.
After requiring \(\ell\Lambda_0V_*^2\le\sqrt{\underline\gamma}/4\),
the temporal velocity stays positive and the duration is comparable to
\(\ell\). Every branch with a comparable short duration has initial
normalised velocity \(\nu+O(\ell)\), by the same integral equations,
so belongs to this unique local shooting branch. A possible earlier
causal arrival remains in this small neighbourhood: null coordinate
speed is at most \(\underline\gamma^{-1/2}\). The regular local null
branch is its causal-boundary reception. This is the local reception
specified in Definition~\ref{ed:def:legal}.

Differentiation in either label or the emission gives the same
variational inequality with a bounded inhomogeneous term. Inverting the
spatial shooting derivative proves the label Lipschitz bound.
The emission derivative of the normalised travel ratio is bounded;
multiplication by \(\ell\) proves \eqref{ed:eq:arrival-monotonicity}.

Here is the expansion through quadratic order, including its residual.
At the centre put
\[
 \gamma_0=\gamma_g(t,x),\quad
 \gamma_1=-\tfrac12\partial_\nu\gamma_g(t,x),\quad
 \gamma_2=\tfrac18\partial_\nu^2\gamma_g(t,x).
\]
Taylor's formula gives
\(\gamma_g(t,x-\ell\nu/2)
=\gamma_0+\ell\gamma_1+\ell^2\gamma_2+O_{\boldsymbol\Theta}(\ell^3)\).
Seek \(v_\ell=\nu+\ell v_1+\ell^2v_2\) and
\(Y=Y_0+\ell Y_1+\ell^2Y_2\) to this order. Let
\(V_0=(\zeta_{\nu,0},\nu)\), \(Y_0(u)=uV_0\),
\(z_0(u)=(u\zeta_{\nu,0},(u-1/2)\nu)\), and
\(\Gamma_0=\Gamma_g(t,x)\). Then
\[
 Y_1''=-\Gamma_0[V_0,V_0],\qquad
 Y_2''=-2\Gamma_0[V_0,Y_1']
             -(\partial\Gamma_0)[z_0,V_0,V_0],\qquad Y_1(0)=Y_2(0)=0.
\]
Their initial spatial velocities are \(v_1,v_2\). Their initial temporal
velocities \(\omega_{{\rm sh},1},\omega_{{\rm sh},2}\) satisfy
\begin{align*}
 2\zeta_{\nu,0}\omega_{{\rm sh},1}
 &=2\nu^T\gamma_0v_1+\nu^T\gamma_1\nu,\\
 2\zeta_{\nu,0}\omega_{{\rm sh},2}
 &=v_1^T\gamma_0v_1+2\nu^T\gamma_0v_2+
     2\nu^T\gamma_1v_1+\nu^T\gamma_2\nu-\omega_{{\rm sh},1}^2.
\end{align*}
The zero spatial endpoint conditions on \(Y_1,Y_2\) determine
\begin{align*}
 v_1&=\tfrac12\Gamma_0^{\rm sp}[V_0,V_0],\\
 v_2&=\int_0^1(1-u)\{2\Gamma_0^{\rm sp}[V_0,Y_1'(u)]
               +(\partial\Gamma_0^{\rm sp})[z_0(u),V_0,V_0]\}\,du.
\end{align*}
All these coefficients are bounded by the fixed controls. Define
\(\zeta_{\nu,1}=Y_1^0(1)\), \(\zeta_{\nu,2}=Y_2^0(1)\).
The first-order Taylor expansion of \(\Gamma_g\) has quadratic
remainder bounded by \(\Lambda_2\). Its prefactor \(\ell\) in the
integral equation makes the residual \(O_{\boldsymbol\Theta}(\ell^3)\).
The initial null residual has the same order. The integral stability
inequality and inverse shooting derivative, each bounded above,
correct the approximate path and endpoint by
at most \(\mathfrak c_{\rm pil}\ell^3\). This proves
\eqref{up:q-expansion}, without a fourth metric derivative.

Take \(\ell_{\rm sh}\) to be the minimum of the positive thresholds
displayed above and the fixed local-query allowance. For the concrete
data in the prior, \(\underline\gamma=.99\),
\(\overline\gamma=1.01\), \(M_1=M_2=10^{-4}\), the inequalities for
the shooting map and normalised travel allow the conservative
constant \(10^4\). At \(\ell\le10^{-6}\) the travel ratio is within
\(.01\) of its frozen value, which lies between \(\sqrt{.99}\) and
\(\sqrt{1.01}\). Thus \(.9\ell\le T_g-t\le1.1\ell\).
Path and time excursions are below \(2\times10^{-6}\), inside the
fixed cylinder margins. For these values, the displayed connection bounds give
\(\Lambda_0<.0065\), \(\Lambda_1<.052\), and \(V_*<8.1\).
Also \(\|\partial_vV_{\rm in}\|<1.5\). At
\(\ell\le10^{-6}\), the coefficient in the variational
inequality is below \(1.1\times10^{-7}\), so its Gronwall
factor is below \(1.000001\). Substitution in the endpoint and
travel estimates gives constants below \(10^4\), as used above.
The third-derivative bound affects the cubic pilot remainder,
but not this existence check.
\end{proof}

\begin{lemma}[Pilot accuracy and metric reconstruction]
\label{ed:lem:pilot-accuracy}
Assume Definition~\ref{ed:def:prior}, with \(\delta=D_{\rm tide}h^4\).
At a finite grid of mesh at most \(h^3\) in \(\mathcal T_{\rm pil}\),
use the six directions \(e_a,(e_a+e_b)/\sqrt2\), \(a<b\), and
lengths \(h,h/2,h/4\). If the timestamp tolerance is
\(\beta_h\delta\), \(1\le\beta_h\le2\), a reconstructed metric obeys
\begin{equation}\label{ed:eq:pilot-accuracy}
 \|\widehat\gamma_h-\gamma_g\|_{\rm grid}
 \le\mathfrak c_{\rm met}(\boldsymbol\Theta)h^3
\end{equation}
for \(0<h<h_{\rm met}(\boldsymbol\Theta)\). Nearest-grid extension
has the same order of uniform error on the pilot cylinder.

\smallskip\noindent\emph{Uses:}
Lemma~\ref{ed:lem:pilot-expansion}; Definition~\ref{ed:def:error}.
\end{lemma}
\begin{proof}
Put \(Z_\nu(\ell)=(T_g-t)/\ell\), with a hat for its measured value.
The Richardson combination
\begin{equation}\label{up:richardson}
 \widehat\zeta_{\nu,0}
 =\tfrac13\widehat Z_\nu(h)-2\widehat Z_\nu(h/2)
                                  +\tfrac83\widehat Z_\nu(h/4)
\end{equation}
has weight sum one and vanishing first and second length moments.
Its cubic remainder is bounded by
\(\mathfrak c_{\rm pil}h^3(1/3+2/8+(8/3)/64)\).
Its timestamp contribution is exactly bounded by
\[
 \frac{\beta_h\delta}{h}\left(\frac13+4+\frac{32}3\right)
 =15\beta_hD_{\rm tide}h^3.
\]
Consequently
\(|\widehat\zeta_{\nu,0}-\zeta_{\nu,0}|
\le\mathfrak c_\zeta(\boldsymbol\Theta)h^3\).
For \(h_{\rm met}\) small enough that this error is at most one,
squaring increases it by a factor at most \(2\sqrt{\overline\gamma}+1\).
Use
\[
 \gamma_{aa}=\zeta_{e_a,0}^2,\quad
 \gamma_{ab}=\zeta_{(e_a+e_b)/\sqrt2,0}^2
                            -\tfrac12\gamma_{aa}-\tfrac12\gamma_{bb}.
\]
The spectral norm is at most three times the largest absolute
matrix entry, giving \eqref{ed:eq:pilot-accuracy}. The metric changes
by at most \(4M_1h^3\) from a point to its nearest grid point.
This proves the extension claim.
\end{proof}

\begin{lemma}[One selected reference for every retained model]
\label{ed:lem:selected-reference}
Under Definition~\ref{ed:def:prior}, choose a finite \(h^3\)-net of
actual prior metrics restricted to \(\mathcal T_{\rm pil}\) in uniform
matrix norm. A common pilot reading vector selects one indexed net
representative \(g_{\rm ref}\), by a fixed tie-breaking rule.
For \(0<h<h_{\rm ref}(\boldsymbol\Theta)\), every actual \(g\)
fitting this vector at tolerance \(\beta_h\delta\), \(1\le\beta_h\le2\),
satisfies, with this same reference,
\begin{equation}\label{up:localisation}
 \|\partial^j(\gamma_g-\gamma_{\rm ref})\|_{C^0(\mathcal T_{\rm der})}
 \le\mathfrak c_{{\rm ref},j}(\boldsymbol\Theta)h^{3-j},
 \qquad j=0,1,2,3.
\end{equation}
The order-zero bound also holds on \(\mathcal T_{\rm pil}\).

\smallskip\noindent\emph{Uses:}
Lemma~\ref{ed:lem:pilot-accuracy}; the margins and derivative controls
in Definition~\ref{ed:def:prior}.
\end{lemma}
\begin{proof}
The restrictions are equibounded and equicontinuous on the compact
pilot cylinder, hence totally bounded by Arzel\`a--Ascoli. Choose
centres from the actual family by retaining one model in each
nonempty covering ball and halving the initial radius. No closure
of the smooth prior is needed.
Select the first minimiser of
\[
 \max_{z\ {\rm on\ grid}}
          \|\gamma_{g'}(z)-\widehat\gamma_h(z)\|_{\rm op}
\]
over this finite net. For every compatible \(g\), its net
representative has objective at most
\((1+\mathfrak c_{\rm met})h^3\). The selected minimiser has no
larger value. The triangle inequality and grid interpolation thus
give the same uniform \(O(h^3)\) comparison for every compatible
model, rather than only for the truth.

For an entry \(f\) of the metric difference, Taylor's integral
formula on a segment of radius \(h\) in a coordinate direction \(v\)
gives
\[
 |\partial_v f|\le h^{-1}\|f\|_\infty
                    +\tfrac16h^2\|\partial_v^3f\|_\infty,\qquad
 |\partial_v^2f|\le4h^{-2}\|f\|_\infty
                    +\tfrac13h\|\partial_v^3f\|_\infty.
\]
For \(h<\rho_{\rm margin}\) the segments lie in the pilot cylinder.
The third derivative is at most \(2M_3\). A mixed derivative follows
from
\(2\partial_\alpha\partial_\beta
=\partial_{e_\alpha+e_\beta}^2-\partial_\alpha^2-\partial_\beta^2\),
with a shortened segment. The directional third derivative is a
sum of at most eight controlled partials. These estimates prove
the orders \(h^2,h\) at orders one and two. The third-order
difference is directly bounded by \(2M_3\). This proves the lemma.
\end{proof}

\begin{lemma}[Frame comparison from the calibration prefix]
\label{ed:lem:frame-comparison}
Under Lemma~\ref{ed:lem:selected-reference}, the parallel frames
initialised by the common calibration satisfy, on the fixed central
interval in the derivative cylinder,
\begin{equation}\label{ed:eq:frame-estimates}
 \|F_g-F_{\rm ref}\|+\|F_g'-F_{\rm ref}'\|
 \le\mathfrak c_F(\boldsymbol\Theta)h^2,\qquad
 \|F_g\|\le\underline\gamma^{-1/2},\quad
 \|F_g^{-1}\|\le\overline\gamma^{1/2}.
\end{equation}
Every compatible target list has diameter at most
\(\mathfrak c_E(\boldsymbol\Theta)h\).

\smallskip\noindent\emph{Uses:}
Lemma~\ref{ed:lem:selected-reference};
Definitions~\ref{ed:def:calibration}, \ref{ed:def:target}.
\end{lemma}
\begin{proof}
The frame equation implies \(F_g^T\mathsf M_gF_g=I\), so ellipticity
proves both norm bounds. Put
\(\Omega_g=-\mathsf M_g^{-1}\mathsf M_g'/2\). The inverse
matrix identity and \eqref{up:localisation} give
\[
 \|\Omega_g-\Omega_{\rm ref}\|
 \le\tfrac12\underline\gamma^{-1}\mathfrak c_{{\rm ref},1}h^2
 +\tfrac12\underline\gamma^{-2}M_1\mathfrak c_{{\rm ref},0}h^3.
\]
Subtract the frame equations and use zero difference at the prefix.
For fixed interval length \(T_{\rm frame}\), Gronwall gives
\[
 \|F_g-F_{\rm ref}\|\le
 T_{\rm frame}\underline\gamma^{-1/2}
 \sup\|\Omega_g-\Omega_{\rm ref}\|
       e^{T_{\rm frame}M_1/(2\underline\gamma)}.
\]
Substitution back into the difference equation gives the derivative
bound. In the target formula \eqref{up:target}, the second-derivative
difference is \(O(h)\), the first-derivative product difference is
\(O(h^2)\), and the frame difference is \(O(h^2)\). Expanding one
factor at a time gives the target-diameter bound.
\end{proof}

\subsection{Finite preparation and a measurable decoder}

\begin{lemma}[Every prepared reference block is legal]
\label{ed:lem:catalogue-legality}
Assume Definitions~\ref{ed:def:prior}--\ref{ed:def:legal}, and fix
a finite ordered set of rows \(\mathfrak q_1,\ldots,\mathfrak q_N\).
For every actual representative in the pilot net prepare the block
\begin{equation}\label{ed:eq:prepared-labels}
 x_e=hF_{\rm ref}(0)X,\quad
 x_r=hF_{\rm ref}(0)(X+L\nu),\quad t_e=h\theta
\end{equation}
for its rows \(\mathfrak q=(\theta,X,\nu,L)\), together with the
pilot. There is
\(h_{\rm cat}(\boldsymbol\Theta,\mathfrak q_1,\ldots,\mathfrak q_N)>0\)
such that the whole union can be programmed on the common prefix and
every block is legal in every prior model for \(0<h<h_{\rm cat}\).
This includes blocks that are not later selected.
Duplicate queries may be merged and receiver labels separated by
translations of size at most \(h^6\), so that all requested receptions
are distinct events. These changes preserve the pilot estimates and
alter each bounded-row reading by \(O_{\boldsymbol\Theta}(h^6)\).

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:pilot-expansion}, \ref{ed:lem:pilot-accuracy},
\ref{ed:lem:frame-comparison}, \ref{ed:lem:preparation-layout};
Definitions~\ref{ed:def:calibration}, \ref{ed:def:query},
\ref{ed:def:legal}, \ref{ed:def:row}.
\end{lemma}
\begin{proof}
For every reference, the frame bounds give
\[
 \overline\gamma^{-1/2}hL\le|x_r-x_e|
       \le\underline\gamma^{-1/2}hL,\qquad
 |x_e|+|x_r|\le\underline\gamma^{-1/2}h(2|X|+L).
\]
The finite maximum of \(|\theta|+2|X|+L\) controls every label
and emission. Choose \(h_{\rm cat}\) so these lie in the local
query region, all separations are below \(\ell_{\rm sh}\) and
\(\ell_{\rm caus}\), and all row emissions occur after
\(t_{\rm prog}\). The fixed pilot emissions also occur after that
time, by Lemma~\ref{ed:lem:preparation-layout}; this is a fixed-domain
choice, not a consequence of shrinking \(h\). The local causal condition and
Lemma~\ref{ed:lem:pilot-expansion} give a positive regular reception
in every model, with duration between fixed positive multiples of
\(hL\). This bound holds even for an unused block. Its nominal
arrival need not equal that of the selected, localised block.

There are finitely many representatives and rows at each \(h\).
Merge identical emitter-receiver-emission triples. Translate both
labels of each remaining row query by a vector of norm below
\(h^6\), preserving its displacement. For each spatial pilot centre,
use one translation for all its times, directions and three lengths.
Equality of two receiver labels in different translation groups is
a proper affine condition on the finitely many translations.
A finite union of proper affine subspaces cannot fill the product
of their open balls, so a choice avoiding all these equalities exists.
Within one pilot group, its six positive directions and three distinct
lengths give different receiver labels, except for the same link
repeated at distinct times. Those repetitions have distinct
receptions because \eqref{ed:eq:arrival-monotonicity} is positive
when \(\mathfrak c_{\rm sh}h<1/2\). Identical queries were already
merged. No clean ordering of noisy timestamps is used.

The strict cylinder margins absorb the translations. Each
three-length pilot combination still has a common translated centre,
so both Richardson cancellations are exact. Its metric differs
from the intended grid metric by at most \(M_1h^6\).
The label Lipschitz estimate of
Lemma~\ref{ed:lem:pilot-expansion} bounds the reading changes by
\(O_{\boldsymbol\Theta}(h^6)\). All translations and programmes can
be fixed before any record is released. Reference selection is
exclusively an offline operation.
\end{proof}

\begin{lemma}[Finite net decoder and its additional cost]
\label{ed:lem:finite-decoder}
For the finite prior-wide legal experiment of
Lemma~\ref{ed:lem:catalogue-legality}, choose a finite net of actual
models with clean-reading tolerance \(h\delta\) in each coordinate
and target tolerance \(h^2\) in spectral norm. Retain a net member
if every prediction fits the reported value within \((1+h)\delta\).
For each possible nonempty retained subset, preassign a spectral
circumcentre of its targets and output it. The decoder is Borel
measurable and the retained set is nonempty for admissible data.
Its loss is at most
\begin{equation}\label{ed:eq:decoder-cost}
 h^2+\operatorname{rad}_{\rm op}
       \{\mathcal E_g(0):g\text{ is retained}\}.
\end{equation}
The net cost is \(h^2/S=h/D_{\rm tide}\to0\).

\smallskip\noindent\emph{Uses:}
Lemma~\ref{ed:lem:catalogue-legality};
Definitions~\ref{ed:def:target}, \ref{ed:def:error},
\ref{ed:def:compatible}, \ref{ed:def:risks}.
\end{lemma}
\begin{proof}
There are finitely many records and each reception belongs to the
fixed bounded observation-time interval. The target formula gives
\[
 \|\mathcal E_g(0)\|_{\rm op}
 \le \frac{M_2}{2\underline\gamma}
       +\frac{M_1^2}{4\underline\gamma^2}.
\]
The joint clean-reading and target image is therefore a bounded
subset of a finite-dimensional space. It has a finite net at the
two stated tolerances, with actual-model representatives obtained
by choosing one image point in every nonempty covering ball and
halving the initial radii. This does not use a completed prior.

One net model approximates the truth's readings within \(h\delta\).
The true errors are at most \(\delta\), so that model is retained.
Its target is within \(h^2\) of the truth. A nonempty finite target
set has a circumcentre, since the maximum of finitely many distances
is continuous and coercive in \(\operatorname{Sym}(3)\).
Preassign one centre for each of the finitely many possible subsets.
Membership is determined by finitely many closed interval tests on
the reading vector. The resulting finite-valued lookup is Borel.
The retained approximant of the truth and the triangle inequality
give \eqref{ed:eq:decoder-cost}. Define the empty-subset output
arbitrarily; admissible data never use it.
\end{proof}

\begin{lemma}[Seven supporting models in spectral norm]
\label{ed:lem:seven-support}
Every nonempty finite list in \(\operatorname{Sym}(3)\) has a
sublist of at most seven targets with the same spectral circumradius.
The assertion allows arbitrary symmetric centres.

\smallskip\noindent\emph{Uses:}
The definition of spectral circumradius, finite-dimensional
separation and Carath\'eodory's theorem in dimension six.
\end{lemma}
\begin{proof}
Let \(\mathsf Z_*\) minimise
\(\max_j\|\mathsf Z-\mathsf V_j\|_{\rm op}\), with value
\(\varrho\). If \(\varrho=0\), one target suffices.
For each active target collect the projectors
\(\epsilon vv^T\), where \(|v|=1\), \(\epsilon=\pm1\), and
\((\mathsf Z_*-\mathsf V_j)v=\epsilon\varrho v\).
Zero belongs to the convex hull of this compact collection.
Otherwise strict separation gives a symmetric direction with
negative inner product against every active projector. The
directional derivative of each active spectral distance is the
maximum of those inner products, hence is negative. A small move
in that direction decreases every active distance, while inactive
distances remain below the maximum by their finite positive gap.
This contradicts minimality.

Carath\'eodory gives at most seven such projectors and nonnegative
weights summing to one, with
\(\sum_r\alpha_r\epsilon_rv_rv_r^T=0\).
Let \(j_r\) be the associated targets. For every symmetric \(\mathsf Z\),
\[
 \max_r\|\mathsf Z-\mathsf V_{j_r}\|_{\rm op}
 \ge\sum_r\alpha_r\epsilon_rv_r^T(\mathsf Z-\mathsf V_{j_r})v_r
 =\sum_r\alpha_r\epsilon_rv_r^T(\mathsf Z_*-\mathsf V_{j_r})v_r
 =\varrho.
\]
The old centre supplies the reverse inequality. Removing repeated
targets proves the claim.
\end{proof}

\subsection{Exact roots and the complete limiting rows}

\begin{lemma}[Common-root first variation and row-dependent remainder]
\label{ed:lem:root-comparison}
Let \(g_i,g_j,g_{\rm ref}\) satisfy
Lemma~\ref{ed:lem:selected-reference}. Put \(F_h=F_{\rm ref}(0)\)
and fix a finite row \(\mathfrak q=(\theta,X,\nu,L)\), \(L>0\),
with the prepared labels \eqref{ed:eq:prepared-labels}. Define
\begin{equation}\label{ed:eq:scaled-difference}
 k_{ij,h}(t,X)=
 \frac{F_h^T(\gamma_i-\gamma_j)(ht,hF_hX)F_h}
      {D_{\rm tide}h^3}.
\end{equation}
There are constants \(h_{\rm row}(\boldsymbol\Theta,\mathfrak q)>0\)
and \(\mathfrak c_{\rm row}(\boldsymbol\Theta,\mathfrak q)\) such that
\begin{equation}\label{eq:row-comparison}
 \left|\frac{T_i-T_j}{\delta}
       -\mathscr L_{\mathfrak q}k_{ij,h}\right|
 \le\mathfrak c_{\rm row}(\boldsymbol\Theta,\mathfrak q)h
 \quad(0<h<h_{\rm row}).
\end{equation}
The constants are independent of the selected reference and list.
The conclusion includes the label perturbations of
Lemma~\ref{ed:lem:catalogue-legality}.

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:pilot-expansion},
\ref{ed:lem:selected-reference}, \ref{ed:lem:frame-comparison},
\ref{ed:lem:catalogue-legality}; Definition~\ref{ed:def:row}.
\end{lemma}
\begin{proof}
Use the fixed coordinate change \(x=F_h\widetilde x\), and put
tildes on the spatial components in these coordinates. The reference
metric at the target becomes \(I\). Interpolate directly by
\[
 \widetilde\gamma_\xi
   =\widetilde\gamma_j+\xi\Delta\widetilde\gamma,\quad
 \Delta\widetilde\gamma=\widetilde\gamma_i-\widetilde\gamma_j,
 \quad0\le\xi\le1.
\]
These metrics have common positive and derivative bounds; vacuum
is unnecessary along the interpolation. The local shooting lemma
gives the whole regular branch for the same fixed emission
\(h\theta\) and spatial labels. Write its affine null geodesic
as \(y_\xi(u)\), \(0\le u\le1\).

Differentiate the zero action
\(\frac12\int_0^1g_\xi(\dot y_\xi,\dot y_\xi)\,du\).
After integration by parts, its path variation has no interior
term because \(y_\xi\) is an affine geodesic. The initial event is
fixed. The final spatial label is fixed, so the terminal variation
is \((\partial_\xi T_\xi,0,0,0)\); its boundary term is
\(-\dot y_\xi^0(1)\partial_\xi T_\xi\). Therefore
\begin{equation}\label{up:rootderivative}
 \partial_\xi T_\xi=
 \frac{\displaystyle\int_0^1
       \Delta\widetilde\gamma_{ab}(y_\xi)
                  \dot y_\xi^a\dot y_\xi^b\,du}
      {2\dot y_\xi^0(1)}.
\end{equation}
In particular, the receiver endpoint factor is retained.

Let \(s=hL\) and \(A(\mathfrak q)=1+|\theta|+|X|+L\).
On the query's short region, the interpolated metric differs from
\(I\) by at most
\[
 \chi_h=\mathfrak c_{\rm geo}(\boldsymbol\Theta)
                   \{hA(\mathfrak q)+h^3\}.
\]
The reference first derivatives give the first term; localisation
of both candidates to the reference gives the second.
The normalised integral equations
\eqref{ed:eq:shoot-int-v}--\eqref{ed:eq:shoot-int-y}, now with
link length \(s\), have forcing bounded by \(s\Lambda_0\).
Their initial null velocity differs from the flat one by
\(O(\chi_h)\), and the inverse shooting derivative is at most two.
Substitution in those equations yields
\begin{align}
 \|y_\xi-(h\theta+su,hX+su\nu)\|_{C^0_u}
 &\le\mathfrak c_{\rm shoot}s \chi_h,\label{ed:eq:row-path}\\
 \|\dot y_\xi-s(1,\nu)\|_{C^0_u}
 &\le\mathfrak c_{\rm shoot}s \chi_h,\qquad
 \left|\dot y_\xi^0(1)/s-1\right|
 \le\mathfrak c_{\rm shoot}\chi_h.\label{ed:eq:row-velocity}
\end{align}
Here \(s\Lambda_0\) is absorbed by the \(hL\) term in \(\chi_h\).
Choose \(h_{\rm row}\) to keep this region in
\(\mathcal T_{\rm der}\) and make
\(\mathfrak c_{\rm shoot}\chi_h\le1/2\).

Set \(\eta_0=\|\Delta\widetilde\gamma\|\),
\(\eta_1=\|\partial\Delta\widetilde\gamma\|\).
Localisation gives \(\eta_0\le\mathfrak c_0h^3\),
\(\eta_1\le\mathfrak c_1h^2\).
Replacing the two numerator velocities in \eqref{up:rootderivative}
by \(s\nu\) costs at most \(\mathfrak c\eta_0s^2\chi_h\).
Replacing its path argument by the straight segment costs at most
\(\mathfrak c\eta_1s^3\chi_h\).
Replacing its denominator by \(2s\) costs at most
\(\mathfrak c\eta_0s\chi_h\) after division. Integrating in \(\xi\)
therefore gives
\begin{align}
 T_i-T_j
 &=\frac12\int_0^{hL}\nu^T
   \Delta\widetilde\gamma(h\theta+u,hX+u\nu)\nu\,du
     +\mathscr R_{ij},\label{ed:eq:physical-row-remainder}\\
 |\mathscr R_{ij}|
 &\le\mathfrak c\{\eta_0hL \chi_h+\eta_1h^2L^2\chi_h\}
 \le\mathfrak c(\boldsymbol\Theta,\mathfrak q)h^5.\nonumber
\end{align}
The integral equals
\(D_{\rm tide}h^4\mathscr L_{\mathfrak q}k_{ij,h}\).
Division by \(\delta=D_{\rm tide}h^4\) proves
\eqref{eq:row-comparison}.
Label perturbations cost \(O(h^6)\) per reading, hence \(O(h^2)\)
after division by \(\delta\); include this in the displayed bound
for \(h\le1\). This is a single family of exact roots throughout.
No independent approximation of two background arrivals is subtracted.
\end{proof}

\begin{lemma}[A finite staircase supplies every limiting row]
\label{ed:lem:staircase}
Fix a countable dense enumeration
\(\mathfrak q_1,\mathfrak q_2,\ldots\) of finite rows.
Under the fixed prior there is a function \(N(h)\to\infty\), finite
for each \(h>0\), such that the pilot and the first \(N(h)\) rows of
every reference block form the legal finite experiment above.
For any sequence \(h\downarrow0\) and compatible lists of at most
seven actual models at tolerance \((1+h)\delta\), a subsequence has
\(F_h\to F\) and every pair difference
\eqref{ed:eq:scaled-difference} converging in local \(C^2\) on
\(\mathbb R^{1+3}\) to \(k_{ij}\). The limits and their derivatives
through order two are globally bounded; their second derivatives
are globally Lipschitz. They satisfy
\begin{equation}\label{eq:all-rows}
 |\mathscr L_{\mathfrak q}k_{ij}|\le2
 \quad\text{for every finite row }\mathfrak q,\qquad
 k_{ij}=k_{i1}-k_{j1}.
\end{equation}
The even fields
\(k_{ij}^+(t,X)=\{k_{ij}(t,X)+k_{ij}(-t,-X)\}/2\)
obey the same row bound.

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:selected-reference},
\ref{ed:lem:frame-comparison}, \ref{ed:lem:catalogue-legality},
\ref{ed:lem:root-comparison}; Definition~\ref{ed:def:compatible}.
\end{lemma}
\begin{proof}
For each integer \(N\ge1\), let \(B_N\) be the maximum of the
finitely many row-error constants for its first \(N\) rows.
Set \(h_0=1\). Choose thresholds \(h_N>0\) recursively, below every pilot,
geometric and row threshold for those rows, and with
\[
 h_N\le h_{N-1}/2,\qquad h_N\le2^{-N},\qquad h_N B_N\le N^{-1}.
\]
The estimates are uniform over the reference net, even though its
cardinality depends on \(h\). Define
\(N(h)=\max\{N:h\le h_N\}\) for \(0<h\le h_1\).
This maximum is finite, tends to infinity, and gives a finite
legal union. Every included row has normalised error at most
\(1/N(h)\).

Pad lists by repetition to fix their size along a subsequence.
The frame and inverse bounds give a subsequence
\(F_h\to F\in\operatorname{GL}(3)\).
The chain rule and \eqref{up:localisation} bound each scaled pair
difference and its derivatives through order three on every fixed
scaled box, with a bound independent of that box. The box lies
inside the physical derivative cylinder once \(h\) is below a
threshold depending on the box and \(\boldsymbol\Theta\).
Arzel\`a--Ascoli at orders zero through two, followed by diagonal
extraction over integer boxes, gives local \(C^2\) limits.
The order-three bound makes their second derivatives Lipschitz.
The same box-independent bounds hold globally for the limits.
The pair identity passes to the limit.

Two models fitting the common vector differ in each clean reading
by at most \(2(1+h)\delta\). Every fixed enumerated row is
eventually included, so \eqref{eq:row-comparison} proves its
limiting bound two. The finite-row integral is continuous in the
row parameters on compact sets for a continuous field. Density
therefore gives every finite row. Long-row and grazing limits are
used only after this conclusion has been obtained.

Reversing the integration parameter gives
\[
 \mathscr L_{(\theta,X,\nu,L)}[k(-t,-X)]
 =\mathscr L_{(-\theta-L,-X-L\nu,\nu,L)}k.
\]
The right side is another future-directed row.
Averaging the two row bounds proves the assertion for \(k^+\).
\end{proof}

\begin{lemma}[Linearised vacuum equations for the pair limits]
\label{ed:lem:linearised-vacuum}
For every pair limit of Lemma~\ref{ed:lem:staircase}, and for its
even part,
\begin{align}
 k_{ab,tt}&=\Delta_Xk_{ab}+\partial_a\partial_b\operatorname{tr}k
       -\partial_a\partial_c k_{cb}
       -\partial_b\partial_c k_{ca},\label{eq:linear-vacuum}\\
 (\operatorname{tr}k)_{tt}&=0,\qquad
 \partial_t(\partial_bk_{ab}-\partial_a\operatorname{tr}k)=0.
 \label{ed:eq:linearised-constraints}
\end{align}
Repeated spatial indices run from one to three. These are classical
second-derivative identities because the limits are \(C^2\).

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:selected-reference}, \ref{ed:lem:staircase};
the vacuum condition of Definition~\ref{ed:def:prior}.
\end{lemma}
\begin{proof}
Insert the Christoffel formula into
\[
 R_{\mu\nu}=\partial_\alpha\Gamma^\alpha_{\mu\nu}
 -\partial_\nu\Gamma^\alpha_{\mu\alpha}
 +\Gamma^\alpha_{\alpha\beta}\Gamma^\beta_{\mu\nu}
 -\Gamma^\alpha_{\nu\beta}\Gamma^\beta_{\mu\alpha}.
\]
Each term is of the form
\(\mathsf A(\gamma)\partial^2\gamma+
\mathsf B(\gamma)(\partial\gamma,\partial\gamma)\),
with coefficient functions smooth on the fixed ellipticity interval.
In coordinates \(x=F_h\widetilde x\), subtract the exact Ricci
equations for the two candidates. On a scaled box of radius \(A\),
the reference coefficients differ from their frozen values at
\(I\) by \(O_{\boldsymbol\Theta,A}(h)\). They multiply the
second-derivative difference \(O(h)\), giving \(O(h^2)\).
Coefficient differences between the candidates are \(O(h^3)\)
and multiply bounded individual second derivatives. The quadratic
first-derivative terms differ by \(O(h^2)\). Thus
\[
 \|\operatorname{Ric}^{(1)}_I
       (\widetilde\gamma_i-\widetilde\gamma_j)\|
 \le\mathfrak c_{\rm Ric}(\boldsymbol\Theta,A)h^2.
\]
Two physical derivatives of the difference equal \(D_{\rm tide}h\)
times two scaled derivatives of \(k_{ij,h}\). Division therefore
gives \(\operatorname{Ric}^{(1)}_I(k_{ij,h})
=O_{\boldsymbol\Theta,A}(h)\). Its limit is zero by local \(C^2\)
convergence.

The displayed Ricci formula at the flat metric, for spatial-only
perturbation, reads
\begin{align*}
 R^{(1)}_{00}&=-\tfrac12(\operatorname{tr}k)_{tt},\\
 R^{(1)}_{0a}&=\tfrac12\partial_t
                 (\partial_bk_{ab}-\partial_a\operatorname{tr}k),\\
 R^{(1)}_{ab}&=\tfrac12\{k_{ab,tt}-\Delta_Xk_{ab}
       -\partial_a\partial_b\operatorname{tr}k
       +\partial_a\partial_ck_{cb}+\partial_b\partial_ck_{ca}\}.
\end{align*}
Setting these components to zero proves the assertions.
They are invariant under joint inversion, so hold for the even
parts. No fourth coordinate derivative has been used.
\end{proof}

\begin{lemma}[Target limits and the individual Lipschitz allowance]
\label{ed:lem:target-limit}
For the lists and subsequence of Lemma~\ref{ed:lem:staircase},
\begin{equation}\label{ed:eq:target-difference}
 \frac{\mathcal E_i(ht)-\mathcal E_j(ht)}S
 \longrightarrow-\tfrac12 k_{ij,tt}(t,0)
\end{equation}
locally uniformly in \(t\).
After a further subsequence there are individually \(1\)-Lipschitz
even histories \(\mathsf e_j:\mathbb R\to\operatorname{Sym}(3)\) with
\begin{align}
 \mathsf e_{j,h}(t)
 &=\frac{\mathcal E_j(ht)+\mathcal E_j(-ht)-2\mathcal E_1(0)}
           {2S}\longrightarrow\mathsf e_j(t),\label{eq:individual-even}\\
 \mathsf e_i(t)-\mathsf e_j(t)
 &=-\tfrac12 k_{ij,tt}^+(t,0),\qquad
 \mathsf e_1(0)=0.\label{ed:eq:individual-relation}
\end{align}
The physical target list, translated by \(-\mathcal E_1(0)\) and
divided by \(S\), converges to \(\{\mathsf e_j(0)\}\), including
convergence of its circumradius.

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:selected-reference},
\ref{ed:lem:frame-comparison}, \ref{ed:lem:staircase};
Definition~\ref{ed:def:target} and its individual proper derivative cap.
\end{lemma}
\begin{proof}
The target's principal term is
\(-F_g^T\mathsf M_g''F_g/2\); its other term is
\(F_g^T\mathsf M_g'\mathsf M_g^{-1}\mathsf M_g'F_g/4\).
Expanding one factor at a time, the latter term differs by \(O(h^2)\)
between retained models, using their order-zero and order-one
metric differences and the frame comparison.
In the principal term replace both frames by the reference frame
at the same time. Its cost is \(O(h^2)\), since the individual
second derivatives are bounded. The remaining second-derivative
difference is \(O(h)\). On \(|t|\le A\) the reference frame at
physical time \(ht\) differs from \(F_h\) by
\(O_{\boldsymbol\Theta}(hA)\). Freezing it therefore costs
\(O_{\boldsymbol\Theta,A}(h^2)\). The principal difference is now
exactly \(-D_{\rm tide}h\,k_{ij,h,tt}(t,0)/2\).
Divide by \(S\) and use local \(C^2\) convergence to obtain
\eqref{ed:eq:target-difference}.

The values \(\mathsf e_{j,h}(0)\) are bounded by the compatible
target diameter divided by \(S\). Every fixed scaled interval
lies in the fixed local proper derivative interval
\(I_{\rm tide,loc}\) of Lemma~\ref{ed:lem:preparation-layout} for
\(h<h_{\rm tide}(\boldsymbol\Theta,A)\).
Direct differentiation gives
\[
 \mathsf e_{j,h}'(t)
 =\frac{\mathcal E_j'(ht)-\mathcal E_j'(-ht)}{2D_{\rm tide}},
 \qquad\|\mathsf e_{j,h}'(t)\|_{\rm op}\le1.
\]
Arzel\`a--Ascoli and diagonal extraction give the even, individually
\(1\)-Lipschitz limits. Averaging \eqref{ed:eq:target-difference}
at \(t\) and \(-t\) gives \eqref{ed:eq:individual-relation}.
At zero the definition is exactly the translated, scaled target.
Finally, the circumradii of two finite indexed lists differ by
at most the maximum distance between corresponding members:
use any centre of one as a trial centre for the other, then
reverse the comparison. This proves radius convergence.
The individual bound is one; a difference of two histories may
have Lipschitz bound two.
\end{proof}

\begin{lemma}[Closing the finite physical upper argument]
\label{ed:lem:upper-closure}
Let \(\mathfrak P_*\) be any subclass of the fixed prior.
Suppose every limiting list supplied by
Lemmas~\ref{ed:lem:staircase}--\ref{ed:lem:target-limit}, from
compatible lists in \(\mathfrak P_*\), has
\(\operatorname{rad}_{\rm op}\{\mathsf e_j(0)\}\le C_*\).
Then
\[
 \limsup_{\delta\downarrow0}
 \frac{\mathcal R_{\rm pred}(\mathfrak P_*,\delta)}
      {D_{\rm tide}^{3/4}\delta^{1/4}}\le C_*.
\]
A bound first established for each fixed scalar \(\vartheta>0\)
may be minimised in \(\vartheta\) after this conclusion.

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:finite-decoder}, \ref{ed:lem:seven-support},
\ref{ed:lem:staircase}, \ref{ed:lem:target-limit};
Definition~\ref{ed:def:risks}.
\end{lemma}
\begin{proof}
Fix \(\epsilon>0\). Suppose no threshold makes every retained
finite target radius at most \((C_*+\epsilon)S\).
Then there are \(h_n\downarrow0\) and feasible reading vectors
whose retained lists have larger radii.
Choose at most seven supporting actual models from each list by
Lemma~\ref{ed:lem:seven-support}. They still fit the same pilot
and catalogue readings at tolerance \((1+h_n)\delta_n\).
Pad by repetition and extract the limits of
Lemmas~\ref{ed:lem:staircase} and \ref{ed:lem:target-limit}.
Their limiting radius is at least \(C_*+\epsilon\), by translation,
scaling and finite-list radius continuity. The hypothesis bounds
that same radius by \(C_*\), a contradiction.

Thus a threshold \(h_\epsilon(\boldsymbol\Theta,\mathfrak P_*,\epsilon)\)
exists. The finite decoder costs at most another \(h^2\), whose
ratio to \(S\) tends to zero. The infimum over finite predetermined
experiments is no larger than this experiment's risk. This proves
the conclusion. If a \(\vartheta\)-dependent limiting bound is
available, apply the argument for each fixed \(\vartheta\) and
then take its infimum; no legality or physical limiting order changes.
\end{proof}

\section{The four physical upper laws}\label{sec:upper-laws}
The four classes and their constants are defined in
Definition~\ref{ed:def:classes}. Their upper bounds require no lower-family
admission hypothesis. Each proof below starts from the finite physical
experiment of Section~\ref{sec:transfer}.

\begin{lemma}[The limiting transverse plane on a fixed symmetry axis]
\label{ed:lem:axis-limit}
Take compatible lists from \(\mathfrak P_{\rm ax}(e)\), and the limits
and individual histories of
Lemmas~\ref{ed:lem:staircase}--\ref{ed:lem:target-limit}.
There is one unit spatial axis \(p_*\) such that all limiting target
differences lie in its transverse trace-free plane. In orthonormal
coordinates with \(p_*=e_3\), define
\[
 \pi(M)=((M_{11}-M_{22})/2,M_{12}),\qquad
 \iota(w)=
 \begin{pmatrix}w_1&w_2&0\\w_2&-w_1&0\\0&0&0\end{pmatrix}.
\]
The map \(\pi\) is contractive from spectral to Euclidean norm and
\(\iota\) is an isometry. The histories
\(\widetilde{\mathsf e}_j=\pi\mathsf e_j\) are individually
\(1\)-Lipschitz. The relative primitives
\begin{equation}\label{ed:eq:axis-primitive}
 \Phi_j(t)=-\tfrac12\int_0^t\pi k_{j1}^+(s,0)\,ds
\end{equation}
are bounded and satisfy
\begin{equation}\label{phy:increments}
 \Phi_j'''=\widetilde{\mathsf e}_j-\widetilde{\mathsf e}_1,\qquad
 |(\Phi_i-\Phi_j)(v)-(\Phi_i-\Phi_j)(u)|\le2
 \quad(u,v\in\mathbb R).
\end{equation}
The spectral circumradius of the limiting target list equals the
Euclidean circumradius of its projected list.

\smallskip\noindent\emph{Uses:}
Definition~\ref{ed:def:classes};
Lemmas~\ref{ed:lem:staircase}, \ref{ed:lem:linearised-vacuum},
\ref{ed:lem:target-limit}.
\end{lemma}
\begin{proof}
Each scaled difference depends on \(t\) and \(e\cdot F_hX\).
The covectors \(F_h^Te\) are bounded away from zero and have a
convergent subsequence. Normalise their limit to the unit vector
\(p_*\). Every spatial derivative transverse to that covector
vanishes in the limit. Rotating it to \(e_3\), the pair fields
depend only on \(t,z=X_3\); its nonunit length is absorbed in the
one-variable profile, not in the orthonormal coordinates.

For \(k=k_{ij}^+\), set \(T_\perp=k_{11}+k_{22}\).
Equations~\eqref{eq:linear-vacuum} and
\eqref{ed:eq:linearised-constraints} give, for \(a,b\le2\),
\[
 k_{ab,tt}=k_{ab,zz},\quad k_{a3,tt}=0,\quad
 k_{33,tt}=T_{\perp,zz},\quad T_{\perp,tt}+k_{33,tt}=0.
\]
Taking the transverse trace gives \(T_{\perp,tt}=T_{\perp,zz}\).
The last two identities therefore imply
\(T_{\perp,tt}=k_{33,tt}=0\). Hence \(-k_{tt}/2\) is transverse
and trace-free. The target comparison puts every target difference
in that plane.

The Euclidean norm of \(\pi(M)\) is half the eigenvalue spread of
the transverse compression of \(M\), so it is at most
\(\|M\|_{\rm op}\). Direct diagonalisation gives
\(\|\iota(w)\|_{\rm op}=|w|\) and \(\pi\iota(w)=w\).
Projecting an arbitrary symmetric centre cannot increase any
distance to the plane, and lifting a Euclidean centre preserves
all such distances. This proves radius equality.

For any \(u<v\), take the row starting at time \(u\), at \(z=0\),
of length \(v-u\), in an arbitrary transverse unit direction.
The field has no transverse spatial dependence, so the complete
row bound gives
\[
 \left|\nu^T\int_u^v k_{\perp\perp}(s,0)\,ds\,\nu\right|\le4.
\]
Taking the supremum over transverse \(\nu\) bounds the spectral
norm of the integral by four. The factor \(1/2\) in
\eqref{ed:eq:axis-primitive} and contraction by \(\pi\) prove
the increment bound two, including reversed endpoints.
The endpoint zero then bounds every \(\Phi_j\).
Differentiating the primitive three times and using
\eqref{ed:eq:individual-relation} proves its history identity.
Projection preserves the individual Lipschitz bound one.
\end{proof}

\begin{lemma}[One-sense limits and their increment allowance]
\label{ed:lem:one-sense-limit}
If the bounded pair limits from the physical experiment have one
common unit phase direction \(p\), their projected primitives in
\eqref{ed:eq:axis-primitive} satisfy the stronger increment cap one.
Their target differences lie in the transverse trace-free plane,
and their projected individual histories have Lipschitz bound one.
If the physical prior is \(\mathfrak P_{p,\mathsf H}\), the
projected differences lie on the fixed polarisation line.

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:linearised-vacuum},
\ref{ed:lem:target-limit}, \ref{ed:lem:axis-limit};
Lemma~\ref{law:lem:onephase}; Definition~\ref{ed:def:classes}.
\end{lemma}
\begin{proof}
The vacuum calculation in Lemma~\ref{ed:lem:axis-limit} applies
to a field of \(t-p\cdot X\), proving the transverse trace-free
target statement. Joint inversion preserves this common phase.
Lemma~\ref{law:lem:onephase}, applied to every bounded even pair
field with its complete row bound, changes the integral bound
four in the preceding proof to two. The projected primitive
therefore has increment cap one.
The individual histories are still those of
Lemma~\ref{ed:lem:target-limit}; projection is contractive.

For a known physical sense, each exact plane metric has
\(\gamma_gp=p\) and \((\partial_t\gamma_g)p=0\).
Its parallel frame satisfies \(F_gp=p\) and \(F_g^Tp=p\):
differentiate both identities with the frame equation, using
the symmetry of the spatial metric and its derivative, and their
prefix values. Thus \(F_h^Tp\to p\), so these physical pair
limits do have the stipulated unit phase. For a fixed transverse
principal basis, the metric and frame remain diagonal in that
basis. The limit has no off-diagonal transverse entry. Its
trace-free target differences and relative histories consequently
belong to the stated single line.
\end{proof}

\begin{proposition}[Upper law for a fixed polarisation basis]
\label{ed:prop:upper0}
For \(\mathfrak P_{p,\mathsf H}\), or any subclass with the same
fixed controls,
\[
 \limsup_{\delta\downarrow0}
 \frac{\mathcal R_{\rm pred}(\mathfrak P_{p,\mathsf H},\delta)}
      {D_{\rm tide}^{3/4}\delta^{1/4}}\le C_0.
\]
Every limiting compatible list has radius at most
\((3/10)\vartheta^{-3}+3\vartheta/4\), for every \(\vartheta>0\).

\smallskip\noindent\emph{Uses:}
Theorem~\ref{law:thm:increment};
Lemmas~\ref{ed:lem:one-sense-limit}, \ref{ed:lem:upper-closure};
Definition~\ref{ed:def:classes}.
\end{proposition}
\begin{proof}
The projected relative primitives have increment cap one and
individually \(1\)-Lipschitz histories on one Euclidean line.
Apply the relative-history form of
Theorem~\ref{law:thm:increment} in dimension one:
\[
 \operatorname{rad}\le(3/10)\vartheta^{-3}+3\vartheta/4.
\]
The ambient spectral radius equals this line radius by contraction
and isometric inclusion. Minimisation gives
\(\vartheta^4=6/5\) and value \(C_0\).
Lemma~\ref{ed:lem:upper-closure} proves the physical upper bound.
\end{proof}

\begin{proposition}[Upper law for one sense and arbitrary polarisation]
\label{ed:prop:upperA}
For \(\mathfrak P_p\), or any subclass with the same fixed controls,
\[
 \limsup_{\delta\downarrow0}
 \frac{\mathcal R_{\rm pred}(\mathfrak P_p,\delta)}
      {D_{\rm tide}^{3/4}\delta^{1/4}}\le C_A.
\]
Every limiting compatible list has radius at most
\(3J_2\vartheta^{-3}/10+3\vartheta/4\), where \(J_2=2/\sqrt3\).

\smallskip\noindent\emph{Uses:}
Theorem~\ref{law:thm:increment};
Lemmas~\ref{ed:lem:one-sense-limit}, \ref{ed:lem:upper-closure};
Definition~\ref{ed:def:classes}.
\end{proposition}
\begin{proof}
Use Lemma~\ref{ed:lem:one-sense-limit} and apply
Theorem~\ref{law:thm:increment} in the two-dimensional transverse
plane, with increment cap one and individual allowance one.
The radius bound is
\[
 \operatorname{rad}\le
      \frac{3J_2}{10}\vartheta^{-3}+\frac34\vartheta.
\]
The embedding into \(\operatorname{Sym}(3)\) preserves the radius.
Its minimiser has \(\vartheta^4=6J_2/5=4\sqrt3/5\), giving \(C_A\).
Apply Lemma~\ref{ed:lem:upper-closure}.
\end{proof}

\begin{proposition}[Upper law for arbitrary plane direction]
\label{ed:prop:upperB}
For \(\mathfrak P_{\rm dir}\), and hence for
\(\mathfrak P_{\pm p}\) and any smaller subclass with the same controls,
\[
 \limsup_{\delta\downarrow0}
 \frac{\mathcal R_{\rm pred}(\mathfrak P_{\rm dir},\delta)}
      {D_{\rm tide}^{3/4}\delta^{1/4}}\le C_B.
\]
Every limiting compatible list has radius at most
\((3/5)\vartheta^{-3}+3\vartheta/4\) for every \(\vartheta>0\).

\smallskip\noindent\emph{Uses:}
Lemmas~\ref{ed:lem:selected-reference},
\ref{ed:lem:frame-comparison}, \ref{ed:lem:staircase},
\ref{ed:lem:target-limit}, \ref{ed:lem:one-sense-limit},
\ref{ed:lem:upper-closure};
Theorem~\ref{law:thm:increment};
Lemmas~\ref{law:lem:onephase}, \ref{law:lem:phase-separation}.
\end{proposition}
\begin{proof}
Take any limiting list in the transfer argument and pass to a
subsequence with all propagation directions \(p_{i,h}\to p_i\).
The exact frame of member \(i\) preserves \(p_{i,h}\) on the
left and right, as proved in Lemma~\ref{ed:lem:one-sense-limit}.
Frame comparison therefore gives
\[
 F_h^Tp_{i,h}=p_{i,h}+O_{\boldsymbol\Theta}(h^2)\longrightarrow p_i.
\]
There are two exhaustive cases.

\emph{All limiting directions coincide.}
Suppose \(p_i=p\) for every \(i\), and write
\(\alpha_{i,h}=F_h^Tp_{i,h}\).
For a fixed spatial vector \(v\), the constant-coefficient operator
\[
 \mathscr D_{i,h}^{\,v}
   =\partial_v+(\alpha_{i,h}\cdot v)\partial_t
\]
annihilates the individually scaled plane metric of candidate \(i\).
The operators commute, so
\(\mathscr D_{i,h}^{\,v}\mathscr D_{j,h}^{\,v}k_{ij,h}=0\).
This identity is legitimate even if the individual scaled metrics
are unbounded; it is an identity for their bounded difference.
Local \(C^2\) convergence gives
\[
 \{\partial_v+(p\cdot v)\partial_t\}^2 k_{ij}=0.
\]
On every complete line
\((t,X)+u(p\cdot v,v)\) the restriction of \(k_{ij}\) is affine.
It is globally bounded by Lemma~\ref{ed:lem:staircase}; hence it is
constant. The vectors \((p\cdot v,v)\) span each fibre of
\(t-p\cdot X\). Thus \(k_{ij}\) depends only on that one phase.
No angular convergence rate was assumed.
Lemma~\ref{ed:lem:one-sense-limit} and
Theorem~\ref{law:thm:increment} give the A radius bound.
Since \(3J_2/10<3/5\), this implies the displayed B bound for
every \(\vartheta>0\).

\emph{There are at least two distinct limiting directions.}
For each \(i\), choose a partner \(j\) with \(p_i\ne p_j\).
Choose a coordinate \(a\) for which \(p_{i,a}\ne p_{j,a}\);
along this subsequence their difference in that coordinate is
bounded away from zero, say by \(\eta_{ij}>0\).
On the unscaled fixed central interval put
\[
 \mathsf B_{i,h}(t)=\partial_t\gamma_{i,h}(t,0),\qquad
 \mathsf C_{i,h}(t)=\partial_t^2\gamma_{i,h}(t,0).
\]
Plane dependence gives
\(\partial_a\gamma_{i,h}=-p_{i,h,a}\mathsf B_{i,h}\) and
\(\partial_a\partial_t\gamma_{i,h}
=-p_{i,h,a}\mathsf C_{i,h}\) at the central line.
The first-derivative pilot comparison therefore gives
\begin{align*}
 \mathsf B_{i,h}-\mathsf B_{j,h}&=O_{\boldsymbol\Theta}(h^2),\\
 -p_{i,h,a}\mathsf B_{i,h}
       +p_{j,h,a}\mathsf B_{j,h}&=O_{\boldsymbol\Theta}(h^2).
\end{align*}
Subtracting \(p_{j,h,a}\) times the first relation from the negative
of the second isolates
\((p_{i,h,a}-p_{j,h,a})\mathsf B_{i,h}\).
Consequently both \(\mathsf B_{i,h},\mathsf B_{j,h}\) are
\(O_{\boldsymbol\Theta,\eta_{ij}}(h^2)\).

The corresponding second-derivative comparison uses both the
time-time partial and the mixed time-space partial:
\begin{align*}
 \mathsf C_{i,h}-\mathsf C_{j,h}&=O_{\boldsymbol\Theta}(h),\\
 -p_{i,h,a}\mathsf C_{i,h}
       +p_{j,h,a}\mathsf C_{j,h}&=O_{\boldsymbol\Theta}(h).
\end{align*}
The same elimination gives
\(\mathsf C_{i,h},\mathsf C_{j,h}
=O_{\boldsymbol\Theta,\eta_{ij}}(h)\).
This is the individual second-derivative estimate; it does not
follow from the time-time difference alone.
The finite list has a partner for every member, so these estimates
hold for all members, with constants depending on the finitely
many positive limiting direction gaps.
Integrating \(\mathsf B_{i,h}=O(h^2)\) from the common prefix gives
\(\gamma_{i,h}(t,0)=I+O(h^2)\).
The frame equation then gives \(F_{i,h}(t)=I+O(h^2)\), and frame
comparison gives \(F_h=I+O(h^2)\).

Define the individually centred phase profiles
\[
 \mathsf A_{i,h}(s)=
 \frac{F_h^T[\gamma_{i,h}(hs,0)-\gamma_{i,h}(0,0)]F_h}
      {D_{\rm tide}h^3}.
\]
On any fixed interval in \(s\), their value bounds follow by
integrating the \(O(h^2)\) first derivative over length \(O(h)\).
Their first derivatives are bounded by that same estimate divided
by \(D_{\rm tide}h^2\); their second derivatives use the
\(O(h)\) estimate divided by \(D_{\rm tide}h\); their third
derivatives use the original third-partial control divided by
\(D_{\rm tide}\). Thus a further diagonal subsequence converges
in local \(C^2\) to profiles \(\mathsf A_i\).
The exact plane representation yields
\begin{equation}\label{ed:eq:distinct-profiles}
 k_{ij}(t,X)=\mathsf A_i(t-p_i\cdot X)
             -\mathsf A_j(t-p_j\cdot X)+k_{ij}(0,0).
\end{equation}
For a distinct pair the map
\((t,X)\mapsto(t-p_i\cdot X,t-p_j\cdot X)\) is onto
\(\mathbb R^2\). Set the second phase to zero. Since \(k_{ij}\)
is globally bounded, \(\mathsf A_i\) is globally bounded;
interchanging the phases proves this for its partner. Every
profile is therefore bounded.

The individual target formula, the \(O(h^2)\) first derivative and
the \(O(h)\) second derivative imply
\[
 \mathcal E_i(ht)/S\longrightarrow-\tfrac12\mathsf A_i''(t).
\]
Indeed its quadratic first-derivative term is \(O(h^4)\), and
changing its frame to \(F_h\) costs \(O(h^3)\); both vanish after
division by \(S\). Each displayed history is \(1\)-Lipschitz,
since the prelimit derivative is \(\mathcal E_i'(ht)/D_{\rm tide}\).
Its value at zero is the limiting absolute target, up to the
one common translation used in
Lemma~\ref{ed:lem:target-limit}.

Apply Lemma~\ref{law:lem:phase-separation} to
\eqref{ed:eq:distinct-profiles} and a distinct partner of each
member. Subtraction of a constant matrix produces a bounded
one-phase profile with complete row bound two and does not change
its second derivative. Lemma~\ref{law:lem:onephase}, with individual
allowance one, gives
\[
 \|-\mathsf A_i''(0)/2\|_{\rm op}
 \le\tfrac35\vartheta^{-3}+\tfrac34\vartheta
 \quad\text{for every member }i.
\]
Zero is one common centre for these absolute representatives.
This proves the limiting B radius bound in the second case as well.
Its minimiser has \(\vartheta^4=12/5\) and value \(C_B\).
Lemma~\ref{ed:lem:upper-closure} proves the physical result.
Restriction to \(\mathfrak P_{\pm p}\) or a smaller subclass
cannot invalidate this same upper experiment.
\end{proof}

\begin{proposition}[Upper law for collisions on one fixed axis]
\label{ed:prop:upperC}
For \(\mathfrak P_{\rm ax}(e)\), or any subclass with the same
controls,
\[
 \limsup_{\delta\downarrow0}
 \frac{\mathcal R_{\rm pred}(\mathfrak P_{\rm ax}(e),\delta)}
      {D_{\rm tide}^{3/4}\delta^{1/4}}\le C_C.
\]
Every limiting compatible list has radius at most
\((6/(5\sqrt3))\vartheta^{-3}+3\vartheta/4\) for all \(\vartheta>0\).

\smallskip\noindent\emph{Uses:}
Theorem~\ref{law:thm:increment};
Lemmas~\ref{ed:lem:axis-limit}, \ref{ed:lem:upper-closure};
Definition~\ref{ed:def:classes}.
\end{proposition}
\begin{proof}
Lemma~\ref{ed:lem:axis-limit} supplies bounded relative primitives
in the Euclidean transverse plane, increment cap two, and
individually \(1\)-Lipschitz histories. Theorem~\ref{law:thm:increment}
therefore gives
\[
 \operatorname{rad}\le
 \frac{3\cdot2J_2}{10}\vartheta^{-3}+\frac34\vartheta
 =\frac{6}{5\sqrt3}\vartheta^{-3}+\frac34\vartheta.
\]
Ambient symmetric centres have the same radius as the transverse
centres by the contraction argument in that lemma.
The optimum has \(\vartheta^4=24/(5\sqrt3)\) and value \(C_C\).
Lemma~\ref{ed:lem:upper-closure} gives the physical conclusion.
\end{proof}

\begin{theorem}[Four upper coefficients]\label{phy:upper}
For the four classes of Definition~\ref{ed:def:classes}, or any
subclasses with the same fixed controls,
\[
 \limsup_{\delta\downarrow0}
 \frac{\mathcal R_{\rm pred}(\mathfrak P,\delta)}
      {D_{\rm tide}^{3/4}\delta^{1/4}}
 \le C_0,\ C_A,\ C_B,\ C_C,
\]
respectively. In every case the limiting compatible radius obeys,
for each \(\vartheta>0\),
\begin{equation}\label{phy:radius-law}
 \operatorname{rad}\{\mathsf e_j(0)\}
 \le\frac3{10}\sigma\tau\vartheta^{-3}+\frac34\vartheta,
\end{equation}
with the factors of the table in the introduction.

\smallskip\noindent\emph{Uses:}
Propositions~\ref{ed:prop:upper0}, \ref{ed:prop:upperA},
\ref{ed:prop:upperB}, \ref{ed:prop:upperC}.
\end{theorem}
\begin{proof}
The four cited propositions prove the respective radius inequalities
and physical upper bounds. The B proposition includes both the
two-sense union and the arbitrary-direction union. Their factors
are exactly \((1,1),(1,2/\sqrt3),(2,1),(2,2/\sqrt3)\).
\end{proof}

The B class contains A and hence contains polarisation triangles.
Its worst branch is nevertheless the distinct-direction branch with
one common centre, attained by an opposite-sense binary family.
Its common-direction branch has the smaller A coefficient.
Only the fixed-axis collision class permits an equilateral family
to attain the standing-pattern cost simultaneously.
The factors describe joint extremal mechanisms, not independent
membership tests.

\section{Exact plane alternatives for the first two rows}
\label{law:sec:physical-one-sense}
The upper bounds have already been proved in Theorem~\ref{phy:upper}.
This section constructs matching smooth exact alternatives in that same
fixed synchronous prior.
\subsection{An exact smooth Rosen construction for both equality rows}

Rotate so that \(p=e_3\), and write \(x=(y,z)\), \(y\in\mathbb R^2\).
Let \(w_i\) be either the two opposite unit vectors on a fixed
polarisation line or three equilateral unit vectors in the
polarisation plane. Write
\(\mathsf H_{\perp,i}=\mathsf H_\perp(w_i)\) for the \(2\times2\)
trace-free matrices and
\(\mathsf H_i=\operatorname{diag}(\mathsf H_{\perp,i},0)=\mathsf H(w_i)\)
for their \(3\times3\) extensions. Thus
\[
 \|\mathsf H_i\|_{\mathrm{op}}=1,\qquad
 \kappa_{\rm pol}:=\max_{i,j}\|\mathsf H_i-\mathsf H_j\|_{\mathrm{op}}
 =\frac2{J_{d_{\rm alg}}},\qquad {d_{\rm alg}}=1\ \hbox{or}\ 2 .
\]
Fix \({\psi}\in C_c^\infty(\mathbb R)\), supported in \([-{M_\psi},{M_\psi}]\), with
\[
 \|{\psi}^{(4)}\|_\infty\leq1,\qquad
 {\psi}'''(0)>0,\qquad {A_\psi}=\|{\psi}\|_\infty.
\]
The smooth Euler sequence has \({\psi}'''(0)\to1\), \({A_\psi}\to5/24\).
Fix a derivative slack \(0<\lambda<1\). At physical width \({\varepsilon}>0\)
define the trace-free curvature profile and its Jacobi solution by
\begin{align}
 \mathcal V_{i,{\varepsilon}}(s)&=-\lambda D_{\rm tide} {\varepsilon}\,{\psi}'''(s/{\varepsilon})\mathsf H_{\perp,i},
 \label{law:eq:rosen-profile}\\
 {\mathsf J}_{i,{\varepsilon}}''&=\mathcal V_{i,{\varepsilon}}{\mathsf J}_{i,{\varepsilon}},\qquad
 {\mathsf J}_{i,{\varepsilon}}=I_2,\quad {\mathsf J}_{i,{\varepsilon}}'=0\quad(s<-{M_\psi}{\varepsilon}).
 \label{law:eq:rosen-jacobi}
\end{align}
The exact metric is
\begin{equation}
 g_{i,{\varepsilon}}=-dt^2+dz^2+
             dy^T {\mathsf J}_{i,{\varepsilon}}(t-z)^T{\mathsf J}_{i,{\varepsilon}}(t-z)\,dy .
 \label{law:eq:rosen-exact}
\end{equation}

\begin{lemma}[Vacuum, admission and exact proper tides]
\label{law:lem:rosen-admission}
Fix the tube, profile \(\psi\) and slack \(\lambda\), and suppose
the prefix has strict phase separation,
\[
 \sup\{t-z:(t,x)\in I_{\rm pre}\times B_{\rho_{\rm out}}(0)\}<0.
\]
There is
\(\varepsilon_{\rm Ros}(\boldsymbol\Theta,\psi,\lambda)>0\)
such that all widths \(0<\varepsilon<\varepsilon_{\rm Ros}\) in
\eqref{law:eq:rosen-exact} give smooth exact vacuum metrics on
the fixed tube, flat on the prescribed prefix. In the calibrated
parallel frame,
\begin{equation}
 \mathcal E_{i,{\varepsilon}}(t)
 =\lambda D_{\rm tide} {\varepsilon}\,{\psi}'''(t/{\varepsilon})\mathsf H_i,\qquad
 \mathcal E_{i,{\varepsilon}}'(t)
 =\lambda D_{\rm tide} {\psi}^{(4)}(t/{\varepsilon})\mathsf H_i,
 \label{law:eq:rosen-target}
\end{equation}
where \(\mathsf H_i\) has zero longitudinal row and column.
The construction also satisfies all fixed controls after decreasing
\(\varepsilon_{\rm Ros}\) if
\(\underline\gamma<1<\overline\gamma\), \(M_1,M_2>0\),
\(M_3\geq2D_{\rm tide}\), and the fixed local-query duration
inequalities and boundary margins hold with strict slack at
the flat metric. It then belongs to the full class defined by
those controls. Membership in an arbitrary smaller prior is
asserted only under the corresponding
Hypothesis~\ref{ed:hyp:admission0} or~\ref{ed:hyp:admissionA}.
The geometric identities and control estimates themselves do
not assume either membership hypothesis.
\end{lemma}

\begin{proof}
\emph{Uses:} Definitions~\ref{ed:def:prior} and~\ref{ed:def:target},
and the local shooting bounds in
Lemma~\ref{ed:lem:pilot-expansion}.
Hypotheses~\ref{ed:hyp:admission0} and~\ref{ed:hyp:admissionA}
are used only for the final assertion about an arbitrary smaller prior.
Set \(s=t-z\) and \(W=(t+z)/2\). Then
\[
 g=-2\,ds\,dW+dy^T{\mathsf J}(s)^T{\mathsf J}(s)\,dy .
\]
The constant polarisation matrix makes \({\mathsf J}\), \({\mathsf J}'\), \({\mathsf J}''\)
commute and remain symmetric. Put
\(\mathsf G_\perp=\mathsf J^T\mathsf J\).
Apart from the symmetric copies in the lower indices, the
nonzero connection coefficients are
\[
 \Gamma^a_{sb}
   =\tfrac12(\mathsf G_\perp^{-1}\mathsf G_\perp')_{ab},
 \qquad
 \Gamma^W_{ab}=\tfrac12(\mathsf G_\perp')_{ab}.
\]
The only potentially nonzero curvature block is
\[
 R_{sasb}
   =-\tfrac12(\mathsf G_\perp'')_{ab}
     +\tfrac14(\mathsf G_\perp'
                \mathsf G_\perp^{-1}\mathsf G_\perp')_{ab}.
\]
Its contraction is the only possibly nonzero Ricci component,
and commutation of the Jacobi factors gives
\[
 \operatorname{Ric}_{ss}=-\operatorname{tr}({\mathsf J}''{\mathsf J}^{-1})
 =-\operatorname{tr}\mathcal V_{i,{\varepsilon}}=0.
\]
Thus the solution is exactly vacuum wherever \({\mathsf J}\) is invertible.
Here are the estimates needed for invertibility and admission.
Put \(\mathfrak c_V=\lambda D_{\rm tide}\|\psi'''\|_\infty\), and
on \([-M_\psi\varepsilon,M_\psi\varepsilon]\) define
\[
 (\mathcal T_\varepsilon f)(s)
 =\int_{-M_\psi\varepsilon}^s(s-u)
       \mathcal V_{i,\varepsilon}(u)f(u)\,du.
\]
Its operator norm on continuous matrix functions satisfies
\[
 \|\mathcal T_\varepsilon\|
 \leq 2M_\psi^2\mathfrak c_V\varepsilon^3.
\]
Choose \(\varepsilon\) so that this bound is at most \(1/2\).
The Volterra equation \(\mathsf J=I_2+\mathcal T_\varepsilon\mathsf J\)
then gives
\[
 \|\mathsf J\|_\infty\leq2,\qquad
 \|\mathsf J-I_2\|_\infty
 \leq4M_\psi^2\mathfrak c_V\varepsilon^3.
\]
Since \(\psi'\) and \(\psi''\) vanish before the pulse,
\(\mathcal T_\varepsilon I_2
=-\lambda D_{\rm tide}\varepsilon^3\psi'(s/\varepsilon)
  \mathsf H_{\perp,i}\).
The residual
\[
 \mathsf E_\varepsilon
 :=\mathsf J-I_2+\lambda D_{\rm tide}\varepsilon^3
                \psi'(s/\varepsilon)\mathsf H_{\perp,i}
 =\mathcal T_\varepsilon(\mathsf J-I_2)
\]
therefore obeys, on the pulse,
\begin{align*}
 \|\mathsf E_\varepsilon\|_\infty&\leq\mathfrak c\varepsilon^6,
 &\|\mathsf E_\varepsilon'\|_\infty&\leq\mathfrak c\varepsilon^5,\\
 \mathsf E_\varepsilon''&=\mathcal V_{i,\varepsilon}(\mathsf J-I_2),
 &\mathsf E_\varepsilon'''&=\mathcal V_{i,\varepsilon}'(\mathsf J-I_2)
                         +\mathcal V_{i,\varepsilon}\mathsf J'.
\end{align*}
The last two identities give bounds
\(\mathfrak c\varepsilon^4\) and \(\mathfrak c\varepsilon^3\),
respectively. All constants here depend only on
\(\boldsymbol\Theta,\psi,\lambda\).
After the pulse \(\mathsf J''=0\). Thus, at
\(s_+=M_\psi\varepsilon\),
\[
 \mathsf E_\varepsilon(s)
 =\mathsf E_\varepsilon(s_+)
        +(s-s_+)\mathsf E_\varepsilon'(s_+),\qquad s\geq s_+.
\]
On any fixed enlarged phase interval this is \(O(\varepsilon^5)\);
its first derivative is \(O(\varepsilon^5)\), and its higher
derivatives vanish. Before the pulse the residual is zero.
Consequently \(\|\mathsf J-I_2\|\leq\mathfrak c\varepsilon^3\)
on that interval. Taking \(\mathfrak c\varepsilon^3<1/2\)
proves invertibility there.

Multiplication of the two Jacobi factors gives
\[
 \gamma_i=I_3-2\lambda D_{\rm tide}\varepsilon^3
       \psi'((t-z)/\varepsilon)\mathsf H_i+\mathsf R_{i,\varepsilon},
 \qquad
 \|\partial^\alpha\mathsf R_{i,\varepsilon}\|_\infty
       \leq\mathfrak c\varepsilon^{5-|\alpha|}
       \quad(0\leq|\alpha|\leq3).
\]
Indeed, on the pulse the product residual has the stronger
order \(\varepsilon^{6-|\alpha|}\); outside it the preceding
affine formula and the product rule give the displayed bounds.
All lower-order controls approach their flat values. Every
leading third coordinate partial has norm at most
\(2\lambda D_{\rm tide}\). Choosing
\(\mathfrak c\varepsilon^2<2(1-\lambda)D_{\rm tide}\)
absorbs the remainder in the fixed third-derivative allowance.
Here \(M_3\geq2D_{\rm tide}\) is one of the stated sufficient
conditions for the full controlled class.
The strict lower-order and causal margins in that class are
preserved once these displayed
\(C^2\) differences lie below their fixed margins; the shooting
bound of Lemma~\ref{ed:lem:pilot-expansion} supplies the stated
causal conclusion. These finitely many restrictions define a
positive \(\varepsilon_{\rm Ros}(\boldsymbol\Theta,\psi,\lambda)\).

Every stationary labelled worldline is a unit-speed geodesic,
and the metric is flat on the common early prefix once
\[
 M_\psi\varepsilon<
 -\sup\{t-z:(t,x)\in I_{\rm pre}\times B_{\rho_{\rm out}}(0)\}.
\]
Include this positive bound in \(\varepsilon_{\rm Ros}\).
Along the central clock the transverse parallel frame is \({\mathsf J}^{-1}\),
because \({\mathsf J}\) commutes with \({\mathsf J}'\). The transverse electric tide
in that frame is \(-{\mathsf J}''{\mathsf J}^{-1}=-\mathcal V_{i,{\varepsilon}}\).
This proves both exact identities in
\eqref{law:eq:rosen-target}, including the proper derivative cap.
This proves the geometric and full-control assertions without
any membership assumption. If the prior is a smaller subclass,
the applicable admission hypothesis supplies membership;
take the minimum of its threshold and
\(\varepsilon_{\rm Ros}\). In particular the concrete full-class
example can use the estimates just proved to verify the admission
hypotheses, without assuming those hypotheses in this proof.
\end{proof}

\subsection{Every legal reception, including grazing and equal phases}

The lower proof needs a bound for all actual legal queries, not
only for a finite selected list. Assume the fixed observation
tube places the emission and reception phases in a fixed compact
interval \(I_{\rm phase}\), and enlarge it by a fixed positive margin to
\(I_{\rm phase}^+\). All analytic comparisons below take place on
\(I_{\rm phase}^+\).
The intermediate metric and its null root do not have to be
admitted experimental queries.
Choose a fixed primitive base point \(s_0\) before the left
endpoint of \(I_{\rm phase}\), enlarge \(I_{\rm phase}^+\)
to include it, and take \(s_0<0\).
Impose \(M_\psi\varepsilon<-s_0\), so that the pulse begins
strictly after \(s_0\). This restriction is included in the
width thresholds below.

For a pair \(i,j\), replace \(\mathsf H_{\perp,i}\) in
\eqref{law:eq:rosen-profile} by
\(\mathsf H_{\perp,\theta}=(1-\theta)\mathsf H_{\perp,i}
                         +\theta\mathsf H_{\perp,j}\),
\(0\leq\theta\leq1\).
This remains a trace-free constant matrix of norm at most one.
Let
\[
 \mathsf Z_\theta=({\mathsf J}_\theta^T{\mathsf J}_\theta)^{-1},\qquad
 \mathsf I_\theta(s)=\int_{s_0}^s \mathsf Z_\theta(u)\,du .
\]
A dot denotes \(\theta\) differentiation.
On \(I_{\rm phase}^+\), uniformly in \(\theta\), the preceding
Volterra estimates give
\begin{align}
 \mathsf Z_\theta&=I_2+O({\varepsilon}^3),\label{law:eq:A-close}\\
 \mathsf I_\theta(s)&=(s-s_0)I_2+
       2\lambda D_{\rm tide} {\varepsilon}^4{\psi}(s/{\varepsilon})\mathsf H_{\perp,\theta}+O({\varepsilon}^5),\\
 \dot{\mathsf I}_\theta(s)&=
       2\lambda D_{\rm tide} {\varepsilon}^4{\psi}(s/{\varepsilon})
          (\mathsf H_{\perp,j}-\mathsf H_{\perp,i})+O({\varepsilon}^5).
 \label{law:eq:Bdot}
\end{align}
Inside the pulse the residual after subtracting the explicit leading
term of \(\mathsf Z_\theta\) is \(O({\varepsilon}^6)\);
after the pulse it is \(O({\varepsilon}^5)\) on a bounded interval. Integrating
these two regions proves the primitive estimates. The differentiated
Volterra equation is
\[
 \dot{\mathsf J}_\theta
 =\dot{\mathcal T}_{\varepsilon,\theta}\mathsf J_\theta
      +\mathcal T_{\varepsilon,\theta}\dot{\mathsf J}_\theta .
\]
The bound \(\|\mathcal T_{\varepsilon,\theta}\|\leq1/2\)
and \(\|\dot{\mathcal T}_{\varepsilon,\theta}\|\leq
\mathfrak c\varepsilon^3\) give
\(\|\dot{\mathsf J}_\theta\|\leq\mathfrak c\varepsilon^3\)
on the pulse. Subtracting its explicit leading term leaves
\[
 \dot{\mathcal T}_{\varepsilon,\theta}(\mathsf J_\theta-I_2)
       +\mathcal T_{\varepsilon,\theta}\dot{\mathsf J}_\theta,
\]
which is \(O(\varepsilon^6)\). Differentiating in \(s\)
and using the same two factors gives orders
\(\varepsilon^5,\varepsilon^4,\varepsilon^3\) through the
third derivative, exactly as in the preceding proof. After the
pulse its affine continuation is \(O(\varepsilon^5)\).
Finally,
\[
 \dot{\mathsf Z}_\theta
 =-\mathsf Z_\theta
  (\dot{\mathsf J}_\theta^T\mathsf J_\theta
      +\mathsf J_\theta^T\dot{\mathsf J}_\theta)\mathsf Z_\theta
\]
proves the corresponding inverse-matrix estimates. Their
integrals give \eqref{law:eq:Bdot}. The constants depend on
\(\boldsymbol\Theta,\psi,\lambda,I_{\rm phase}^+\), including
its fixed margin, and not on the queried ray.

\begin{lemma}[Uniform one-sense all-query range]
\label{law:lem:one-sense-range}
For any query legal in both actual worlds \(i,j\),
\begin{equation}
 |T_i-T_j|
 \leq4\lambda D_{\rm tide} {A_\psi}\,{\varepsilon}^4
                   \|\mathsf H_i-\mathsf H_j\|_{\mathrm{op}}+O({\varepsilon}^5).
 \label{law:eq:one-sense-range}
\end{equation}
The remainder is uniform over every permitted clock pair and
emission time, every positive shrinking phase gap, every grazing
ray, and distinct equal-phase receptions.
\end{lemma}

\begin{proof}
\emph{Uses:} Lemma~\ref{law:lem:rosen-admission}, the interpolated
Volterra estimates \eqref{law:eq:A-close}--\eqref{law:eq:Bdot},
and Definition~\ref{ed:def:legal}.
For the query $\mathfrak a=(t_e,x_e,x_r)$, write
$x_e=(y_{\rm em},z_{\rm em})$, $x_r=(y_{\rm rec},z_{\rm rec})$,
$t_{\rm em}=t_e$ and $T=T_g(\mathfrak a)$ in the model under consideration.
Write \({\Delta y}=y_{\rm rec}-y_{\rm em}\), \({\Delta z}=z_{\rm rec}-z_{\rm em}\), and
\[
 {s_e}=t_{\rm em}-z_{\rm em},\qquad {s_r}=T-z_{\rm rec},\qquad \Delta s={s_r}-{s_e}.
\]
For \({\Delta y}\ne0\), the future root has \(\Delta s>0\).
To derive its equation, use the Rosen coordinates \(s,W,y\)
from the preceding proof. The Killing field \(\partial_W\)
makes \(ds/d\ell_{\rm aff}\) constant along an affinely
parametrised geodesic. Future causality gives \(ds/d\ell_{\rm aff}\geq0\).
If this constant were zero, the null equation would force
\(dy/d\ell_{\rm aff}=0\), contrary to \(\Delta y\ne0\).
Thus \(s\) itself is a valid affine parameter up to a positive
constant. The transverse Killing fields give a conserved
covector \(\pi_{\rm ray}\) satisfying
\[
 \frac{dy}{ds}=\mathsf Z_\theta(s)\pi_{\rm ray},\qquad
 \Delta y=\mathsf S_\theta\pi_{\rm ray},\qquad
 \mathsf S_\theta
   =\mathsf I_\theta(s_r)-\mathsf I_\theta(s_e).
\]
The matrix \(\mathsf S_\theta\) is positive definite for every
positive gap. The null equation gives
\[
 \frac{dW}{ds}
 =\frac12\pi_{\rm ray}^T\mathsf Z_\theta(s)\pi_{\rm ray},
 \qquad
 2(W_r-W_e)=\Delta y^T\mathsf S_\theta^{-1}\Delta y .
\]
Since \(2(W_r-W_e)=2\Delta z+\Delta s\), the exact root equation is
\begin{equation}
 2{\Delta z}+\Delta s-{\Delta y}^T\mathsf S_\theta^{-1}{\Delta y}=0.
 \label{law:eq:exact-root}
\end{equation}
At the root set \(\zeta=\mathsf S_\theta^{-1}\Delta y\).
The derivative of the left side at fixed \(s_r\) with respect
to \(\theta\) is
\(\zeta^T[\dot{\mathsf I}_\theta(s_r)
          -\dot{\mathsf I}_\theta(s_e)]\zeta\).
Its derivative with respect to \(s_r\) is
\(1+\zeta^T\mathsf Z_\theta(s_r)\zeta\), because
\(\partial_{s_r}\mathsf S_\theta=\mathsf Z_\theta(s_r)\).
Implicit differentiation therefore gives
\begin{equation}
 \dot T=\dot {s_r}
 =\frac{\zeta^T[\dot{\mathsf I}_\theta({s_e})-\dot{\mathsf I}_\theta({s_r})]\zeta}
        {1+\zeta^T\mathsf Z_\theta({s_r})\zeta}.
 \label{law:eq:exact-root-derivative}
\end{equation}
The receiver is its full timelike worldline; its motion in phase
is included in the denominator.
From \eqref{law:eq:A-close},
\[
 \frac{|\zeta|^2}{1+\zeta^T\mathsf Z_\theta({s_r})\zeta}
 \leq\frac1{\inf_{\theta,s}\lambda_{\min} \mathsf Z_\theta(s)}
 =1+O({\varepsilon}^3).
\]
This bound is uniform as \(\Delta s\downarrow0\) or the ray slope
diverges. Equation~\eqref{law:eq:Bdot} therefore gives, as long
as the root stays in \(I_{\rm phase}^+\),
\[
 |\dot T|\leq
 4\lambda D_{\rm tide} {A_\psi}\,{\varepsilon}^4\|\mathsf H_i-\mathsf H_j\|_{\mathrm{op}}+O({\varepsilon}^5).
\]

Start at the actual root in world \(i\) and continue along
\(\theta\). Let \(\rho_{\rm phase}>0\) be the distance from
\(I_{\rm phase}\) to the boundary of \(I_{\rm phase}^+\).
The displayed derivative bound gives total displacement at most
\(\mathfrak c\varepsilon^4\). Choose
\(\varepsilon<\varepsilon_{\rm root}
(\boldsymbol\Theta,\psi,\lambda,I_{\rm phase}^+)\)
so that \(\mathfrak c\varepsilon^4<\rho_{\rm phase}/2\)
and the preceding inverse-matrix bounds hold. The root then
cannot reach the enlarged interval's boundary.
It cannot terminate at zero positive gap: for each fixed query,
\[
 {\Delta y}^T\mathsf S_\theta^{-1}{\Delta y}\geq
 \frac{|{\Delta y}|^2}{(1+O({\varepsilon}^3))\Delta s}\longrightarrow+\infty,
 \qquad \Delta s\downarrow0,
\]
whereas \(2{\Delta z}+\Delta s\) remains finite. At any positive limiting gap
the derivative of the left side of
\eqref{law:eq:exact-root} with respect to \({s_r}\) is
\(1+\zeta^T\mathsf Z_\theta({s_r})\zeta>0\), so the implicit function theorem
continues the root. It reaches \(\theta=1\), and uniqueness
identifies it with the actual root in world \(j\).
Integration proves \eqref{law:eq:one-sense-range}.

If \({\Delta y}=0,{\Delta z}\ne0\), the ray is in the exactly flat \(t,z\) part and
\(T=t_{\rm em}+|\Delta z|\) in every world. For \({\Delta z}<0\) it is the positive-phase
branch; for \({\Delta z}>0\) it is the distinct equal-phase branch.
If \({\Delta y}={\Delta z}=0\), the two labelled curves coincide, so there is no
distinct null reception. That case is not a legal query.
These alternatives exhaust the remaining rays.
\end{proof}

\subsection{Matching sequences in the original fixed derivative prior}

Fix an observation slack \(0<\xi<1\), and choose
\begin{equation}
 {\varepsilon}^4=\frac{2(1-\xi)\delta}
              {4\lambda D_{\rm tide} {A_\psi}\,\kappa_{\rm pol}},
 \qquad \kappa_{\rm pol}=\frac2{J_{d_{\rm alg}}}.
 \label{law:eq:one-sense-width}
\end{equation}
Set
\(\alpha_\varepsilon=2(1-\xi)/
 (4\lambda D_{\rm tide}A_\psi\kappa_{\rm pol})\), so that
\(\varepsilon^4=\alpha_\varepsilon\delta\).
Let \(\mathfrak c_{\rm range}\varepsilon^5\) bound the
remainder in Lemma~\ref{law:lem:one-sense-range}.
Choose \(\delta<\delta_{\rm pair}
(\boldsymbol\Theta,\psi,\lambda,\xi)\) so that
\[
 \varepsilon<\min\{\varepsilon_{\rm Ros},\varepsilon_{\rm root}\},
 \qquad
 \mathfrak c_{\rm range}\alpha_\varepsilon\varepsilon\leq2\xi .
\]
The lemma then makes every jointly legal
timestamp range at most \(2\delta\). The error policy releases
the midrange of the actual clean timestamps. This is a permissible
answer in every candidate world.
At each common history, safety forces the next query to remain
legal in every surviving world. Induction therefore gives one
law of every finite history and of the completed countable
transcript. Private randomness can be coupled identically and
does not change that fact.

The targets in \eqref{law:eq:rosen-target} at zero form the
opposite pair or the equilateral triangle of radius
\[
 \lambda D_{\rm tide} {\varepsilon}\,{\psi}'''(0)
\]
in the transverse plane. The contraction \(\pi\) covers arbitrary
symmetric outputs. Averaging projections onto the balanced unit
vectors, or applying Jensen's inequality to a common output law,
shows that some candidate has expected spectral loss at least
that radius.
After division by \(D_{\rm tide}^{3/4}\delta^{1/4}\), its fourth power
is
\begin{equation}
 \lambda^3(1-\xi)
 \frac{J_{d_{\rm alg}}[{\psi}'''(0)]^4}{4\|{\psi}\|_\infty}.
 \label{law:eq:one-sense-lower-fourth}
\end{equation}
First let \(\delta\downarrow0\) with \({\psi},\lambda,\xi\) fixed.
Then remove the two slacks and approach the smooth Euler limit.
The expression tends to
\[
 \frac{J_{d_{\rm alg}}}{4(5/24)}=\frac65J_{d_{\rm alg}} .
\]
Thus the fixed-polarisation and arbitrary-polarisation synchronous
priors have matching lower constants \(C_0\) and \(C_A\).
Combined with Theorem~\ref{phy:upper}, this gives
the claimed equalities under the fixed-prior admission conditions
of Section~\ref{sec:experiment}.

This is an admitted sequence for these specified fixed priors.
The quantifiers do not change the prior with the noise: for each
fixed smooth Euler approximation and each fixed slack, every
width below \(\varepsilon_{\rm Ros}(\boldsymbol\Theta,\psi,\lambda)\)
belongs to the same prior. A diagonal
choice, with each later width below the preceding admission
thresholds, gives one sequence whose corrected values tend to the
stated constant.

% Replacement for the collision introduction and existence subsection.
\section{Exact synchronous collisions and their reception times}
\label{sec:collision-complete}
Fix $\psi\in C_c^\infty(\mathbb R)$, $M_\psi>0$,
$D_{\rm tide}>0$ and $\lambda\in(0,1)$, with
$\operatorname{supp}\psi\subset[-M_\psi,M_\psi]$ and
$\|\psi^{(4)}\|_\infty\le1$. These objects remain fixed as the
width $\varepsilon$ tends to zero. Define
\begin{equation}\label{col:profile}
 \varphi^{\rm in}_\varepsilon(s)
 =-\frac{\lambda D_{\rm tide}\varepsilon^3}{2}\psi'(s/\varepsilon),
 \qquad \varphi_0(t,z)=\varphi^{\rm in}_\varepsilon(t-z)
                         +\varphi^{\rm in}_\varepsilon(t+z).
\end{equation}
Within each candidate the incoming waves have one common constant
polarisation matrix. The following construction is first made in a
transverse eigenbasis; different candidates use different constant
rotations of that basis.

\subsection{Reduced equations and vacuum constraints}
The longitudinal scale factor $a_\parallel$ is positive. The other
metric fields are $\beta$ and $\varphi$. Put
\begin{equation}\label{col:metric-exact}
 g=-dt^2+a_\parallel(t,z)^2dz^2
       +e^{2\beta(t,z)+2\varphi(t,z)}dx^2
       +e^{2\beta(t,z)-2\varphi(t,z)}dy^2.
\end{equation}
For the base metric $g_{\rm base}=-dt^2+a_\parallel^2dz^2$ define
\begin{align}
 \Box_{\rm base}U&=-U_{tt}
 -\frac{a_{\parallel,t}}{a_\parallel}U_t
 +a_\parallel^{-2}U_{zz}-a_\parallel^{-3}a_{\parallel,z}U_z,
 \label{ed:col:base-box}\\
 \langle\nabla U,\nabla V\rangle_{\rm base}
 &=-U_tV_t+a_\parallel^{-2}U_zV_z.
 \label{ed:col:base-inner}
\end{align}
Here $U,V$ denote scalar functions of $(t,z)$ only.

\begin{lemma}[Metric reduction and constraint propagation]
\label{ed:col:reduction}\label{col:reduction}
Suppose $a_\parallel,\beta,\varphi$ are smooth, $a_\parallel>0$, and
\begin{equation}\label{col:evolution}
 \Box_{\rm base}U+2\langle\nabla\beta,\nabla U\rangle_{\rm base}=0
 \quad(U=\beta,\varphi),\qquad
 \frac{a_{\parallel,tt}}{a_\parallel}
 =\langle\nabla\varphi,\nabla\varphi\rangle_{\rm base}
  -\langle\nabla\beta,\nabla\beta\rangle_{\rm base}.
\end{equation}
If the vacuum constraints vanish on a spacelike initial interval,
then $\operatorname{Ric}(g)=0$ in its domain of dependence.
Here the initial constraints mean
$\operatorname{Ric}_{tt}=\operatorname{Ric}_{tz}=0$, with normal
second derivatives evaluated using \eqref{col:evolution}.
\end{lemma}
\begin{proof}
\emph{Uses:} \eqref{col:metric-exact}--\eqref{ed:col:base-inner}
and the contracted Bianchi identity.
The nonzero base connection coefficients are
\[
 \Gamma^t_{zz}=a_\parallel a_{\parallel,t},\quad
 \Gamma^z_{tz}=\Gamma^z_{zt}=a_{\parallel,t}/a_\parallel,
 \quad \Gamma^z_{zz}=a_{\parallel,z}/a_\parallel.
\]
For $f_\pm=\beta\pm\varphi$ and $I\in\{t,z\}$, the additional
coefficients are
\[
 \Gamma^x_{Ix}=\partial_I f_+,\quad
 \Gamma^y_{Iy}=\partial_I f_-,\quad
 \Gamma^I_{xx}=-e^{2f_+}\nabla^I f_+,\quad
 \Gamma^I_{yy}=-e^{2f_-}\nabla^I f_-.
\]
Include the symmetric copies in the lower indices. Substitution in
the coordinate definition of the Ricci tensor gives
\begin{align}
 \operatorname{Ric}_{tt}
 &=-a_{\parallel,tt}/a_\parallel
                  -2(\beta_{tt}+\beta_t^2+\varphi_t^2),\nonumber\\
 \operatorname{Ric}_{tz}
 &=-2(\beta_{tz}-a_{\parallel,t}\beta_z/a_\parallel
                    +\beta_t\beta_z+\varphi_t\varphi_z),\nonumber\\
 \operatorname{Ric}_{zz}
 &=a_\parallel a_{\parallel,tt}
 -2(\beta_{zz}-a_\parallel a_{\parallel,t}\beta_t
       -a_{\parallel,z}\beta_z/a_\parallel
       +\beta_z^2+\varphi_z^2),\nonumber\\
 e^{-2f_\pm}\operatorname{Ric}_{\pm\pm}
 &=-\Box_{\rm base}f_\pm
       -2\langle\nabla\beta,\nabla f_\pm\rangle_{\rm base}.
 \label{ed:col:ricci-components}
\end{align}
The final signs label the $x,y$ fibres. All other components vanish.
The base tensor is
$\operatorname{Ric}(g_{\rm base})
-2(\nabla^2\beta+d\beta\otimes d\beta+d\varphi\otimes d\varphi)$,
and the base scalar curvature is $2a_{\parallel,tt}/a_\parallel$.
Taking the trace of the displayed components and applying
\eqref{col:evolution} sets both fibre components and the full scalar
curvature to zero. Thus the remaining base tensor
$\mathscr C_{IJ}=\operatorname{Ric}_{IJ}$ has zero base trace.

The contracted Bianchi identity now reads
\begin{equation}\label{ed:col:constraint-divergence}
 \nabla_{\rm base}^I\mathscr C_{IJ}
       +2(\nabla_{\rm base}^I\beta)\mathscr C_{IJ}=0.
\end{equation}
The coefficient $2\,d\beta$ is the sum of the two fibre logarithmic
warp derivatives. In local null coordinates $(u,v)$, zero trace gives
$\mathscr C_{uv}=0$, and the two remaining equations are
\begin{equation}\label{ed:col:constraint-transport}
 \partial_v\mathscr C_{uu}+2\beta_v\mathscr C_{uu}=0,\qquad
 \partial_u\mathscr C_{vv}+2\beta_u\mathscr C_{vv}=0.
\end{equation}
The products $e^{2\beta}\mathscr C_{uu}$ and
$e^{2\beta}\mathscr C_{vv}$ are constant along the respective
characteristics. Each past characteristic in the domain of dependence
meets the initial interval. Both quantities therefore vanish there,
proving the assertion.
\end{proof}

\subsection{Initial data and the auxiliary global problem}
Choose a fixed bounded open tube $\mathcal T_{\rm ext}$ with
$\overline{\mathcal T}\subset\mathcal T_{\rm ext}$ and compact closure.
This is the enlarged tube used only for the existence proof; it contains
the entire physical metric domain, not only the observation cylinder.
Choose fixed $T_{\rm dev}>0$, $t_{\rm col,end}>t_{\rm end}$ and
$\rho_{\rm obs}>\rho_{\rm out}$ such that the $(t,z)$ projection of
$\overline{\mathcal T_{\rm ext}}$ lies strictly inside
$(-T_{\rm dev},t_{\rm col,end})\times(-\rho_{\rm obs},\rho_{\rm obs})$.
Such choices exist because the physical tube is bounded.
No physical domain or prior is enlarged by this auxiliary choice.
Set $\Delta t_{\rm col}=T_{\rm dev}+t_{\rm col,end}$. Choose
\begin{equation}\label{ed:col:domain-constants}
 \rho_{\rm in}>\rho_{\rm obs}+2\Delta t_{\rm col},\qquad
 \rho_{\rm per}>\rho_{\rm in}+2,\qquad
 \rho_{\rm per}>\max(T_{\rm dev},|t_{\rm col,end}|)+1.
\end{equation}
Use a circle of period $2\rho_{\rm per}$ and a fixed smooth cutoff
$\chi_{\rm in}$ equal to one on $[-\rho_{\rm in},\rho_{\rm in}]$
and zero near its endpoint identification. This auxiliary circle
does not alter the physical domain or its prior. For the physical tube
in Example~\ref{ed:example:controls}, one can take
$T_{\rm dev}=6$, $t_{\rm col,end}=1$, $\rho_{\rm obs}=5/4$,
$\rho_{\rm in}=16$ and $\rho_{\rm per}=20$.
The final inward speed-two cone has radius $16-2(6+1)=2>5/4$,
so it contains a fixed enlargement of the physical tube. These are
auxiliary existence domains; $t_{\rm col,end}$ is not the physical
terminal coordinate time $t_{\rm end}$.

For $M_\psi\varepsilon<\min(T_{\rm dev}/2,1/2)$ solve
\begin{equation}\label{col:incoming-constraint}
 (r^{\rm in}_\varepsilon)''
  =-((\varphi^{\rm in}_\varepsilon)')^2r^{\rm in}_\varepsilon,\qquad
 r^{\rm in}_\varepsilon=1,\quad(r^{\rm in}_\varepsilon)'=0
                 \quad(s<-M_\psi\varepsilon).
\end{equation}
Only the fixed phase interval
$[-T_{\rm dev}-\rho_{\rm per},-T_{\rm dev}+\rho_{\rm per}]$ is needed
for the data. Let $\varphi^{\rm per}_\varepsilon$ be the periodisation
of $\varphi^{\rm in}_\varepsilon$ and define
\[
 \varphi^{\rm per}_0(t,z)=\varphi^{\rm per}_\varepsilon(t-z)
                          +\varphi^{\rm per}_\varepsilon(t+z).
\]
It agrees with \eqref{col:profile} on the physical domain. At
$t=-T_{\rm dev}$ prescribe
\begin{align}
 a_\parallel=1,\quad a_{\parallel,t}=0,\quad
 \varphi=\varphi^{\rm per}_0,\quad
 \varphi_t=\partial_t\varphi^{\rm per}_0,\nonumber\\
 \beta=\chi_{\rm in}(z)\beta^{\rm in}(-T_{\rm dev},z),\quad
 \beta_t=\chi_{\rm in}(z)\partial_t\beta^{\rm in}(-T_{\rm dev},z),
 \label{ed:col:initial-data}\\
 \beta^{\rm in}(t,z)=\log r^{\rm in}_\varepsilon(t-z)
                              +\log r^{\rm in}_\varepsilon(t+z).
 \nonumber
\end{align}
The spatial derivative fields are obtained by differentiating these
data, including the cutoff. No vacuum constraint is required outside
$|z|<\rho_{\rm in}$.

For a scalar field on the circle define
\begin{equation}\label{ed:col:weighted-norm}
 \|f(t)\|_{\varepsilon,j}
  =\sum_{k=0}^j\frac{\varepsilon^k}{k!}
                \|\partial_z^k f(t,\cdot)\|_\infty.
\end{equation}
For a finite vector use the sum of its component norms.

\begin{lemma}[Incoming bounds and initial constraints]
\label{ed:col:incoming}
There are $\varepsilon_{\rm data}>0$ and
$\mathfrak c_{\rm data}\ge1$, depending only on
\[
 T_{\rm dev},t_{\rm col,end},\rho_{\rm obs},\rho_{\rm in},\rho_{\rm per},
 \chi_{\rm in},M_\psi,\lambda,D_{\rm tide},
 \max_{0\le j\le6}\|\psi^{(j)}\|_\infty,
\]
such that for $0<\varepsilon\le\varepsilon_{\rm data}$ the initial
logarithms are defined. Put $V_U=U_t$, $W_U=a_\parallel^{-1}U_z$,
$Z_U^\pm=V_U\pm W_U$ for $U=\beta,\varphi$. Initially,
\begin{align}
 \|\beta\|_{\varepsilon,3}+\|Z_\beta^+\|_{\varepsilon,3}
                  +\|Z_\beta^-\|_{\varepsilon,3}
 &\le\mathfrak c_{\rm data}\varepsilon^5,\nonumber\\
 \|Z_\varphi^+\|_{\varepsilon,3}+\|Z_\varphi^-\|_{\varepsilon,3}
 &\le\mathfrak c_{\rm data}\varepsilon^2.
 \label{ed:col:data-bounds}
\end{align}
The free fields $V_{\varphi,0}=\partial_t\varphi^{\rm per}_0$,
$W_{\varphi,0}=\partial_z\varphi^{\rm per}_0$ satisfy throughout the fixed
time interval
\begin{equation}\label{ed:col:free-bounds}
 \|(V_{\varphi,0},W_{\varphi,0})\|_{\varepsilon,3}\le\mathfrak c_{\rm data}\varepsilon^2,
 \qquad
 \|\partial_z(V_{\varphi,0},W_{\varphi,0})\|_{\varepsilon,3}
                 \le\mathfrak c_{\rm data}\varepsilon.
\end{equation}
The vacuum constraints hold initially on $|z|<\rho_{\rm in}$.
\end{lemma}
\begin{proof}
\emph{Uses:} Lemma~\ref{ed:col:reduction} and
\eqref{col:incoming-constraint}--\eqref{ed:col:initial-data}.
The squared incoming derivative has integral
\[
 \int ((\varphi^{\rm in}_\varepsilon)'(s))^2ds
 =\frac{\lambda^2D_{\rm tide}^2}{4}\varepsilon^5
                       \int(\psi''(u))^2du.
\]
On the required fixed phase interval, the Volterra equation bounds
$\sup|r^{\rm in}_\varepsilon|$ by $1$ plus a fixed multiple of
$\varepsilon^5\sup|r^{\rm in}_\varepsilon|$. Choose the width
threshold so that this multiple is at most $1/2$. Integration of the
ODE then gives, successively,
\[
 \sup|r^{\rm in}_\varepsilon|\le2,\quad
 \sup|(r^{\rm in}_\varepsilon)'|\le\mathfrak c_1\varepsilon^5,\quad
 \sup|r^{\rm in}_\varepsilon-1|\le\mathfrak c_2\varepsilon^5.
\]
Decrease the threshold until $\mathfrak c_2\varepsilon^5\le1/2$.
Writing $q_\varepsilon=((\varphi^{\rm in}_\varepsilon)')^2$ gives
\[
 r''=-q_\varepsilon r,\quad
 r'''=-q_\varepsilon'r-q_\varepsilon r',\quad
 r^{(4)}=-q_\varepsilon''r-2q_\varepsilon'r'-q_\varepsilon r''.
\]
The bounds on $q_\varepsilon,q_\varepsilon',q_\varepsilon''$ have
orders $\varepsilon^4,\varepsilon^3,\varepsilon^2$. Therefore
$\|(r^{\rm in}_\varepsilon)'\|_{\varepsilon,3}$ and
$\|r^{\rm in}_\varepsilon-1\|_{\varepsilon,3}$ are bounded by fixed
multiples of $\varepsilon^5$. The lower bound $r\ge1/2$ permits the
same conclusion for $\log r$ and its first derivative through the
required weighted orders. Multiplication by the fixed cutoff preserves
these estimates. This proves the first line of \eqref{ed:col:data-bounds}.
Every derivative of the explicit free profile contributes one factor
$\varepsilon^{-1}$ and one derivative of $\psi$. This proves all the
remaining estimates with dependence through $\psi^{(6)}$; enlarge
$\mathfrak c_{\rm data}$ to cover them simultaneously.

At the initial time the phases sum to $-2T_{\rm dev}$, so they cannot
both have reached $-M_\psi\varepsilon$. On $|z|<\rho_{\rm in}$ each
point consequently has a neighbourhood whose data are those of flat
space or of one Rosen wave. Substitution of
$a_\parallel=1$, $\varphi=\varphi^{\rm in}_\varepsilon(t\mp z)$,
$\beta=\log r^{\rm in}_\varepsilon(t\mp z)$ in
\eqref{ed:col:ricci-components} makes every Ricci component zero by
\eqref{col:incoming-constraint}. Smoothness covers all joins. These
are the required initial constraints.
\end{proof}

\subsection{Local existence, continuation and finite propagation}
Write $\upsilon_\parallel=a_{\parallel,t}$. The first-order equations are
\begin{align}
 (V_U)_t-a_\parallel^{-1}(W_U)_z
 &=-\upsilon_\parallel V_U/a_\parallel
              -2V_\beta V_U+2W_\beta W_U,\nonumber\\
 (W_U)_t-a_\parallel^{-1}(V_U)_z
 &=-\upsilon_\parallel W_U/a_\parallel,\nonumber\\
 a_{\parallel,t}&=\upsilon_\parallel,\qquad
 \upsilon_{\parallel,t}
 =a_\parallel(-V_\varphi^2+W_\varphi^2+V_\beta^2-W_\beta^2).
 \label{col:first-order}
\end{align}
In terms of $Z_U^\pm$ the transport equations become
\begin{align}
 (\partial_t-a_\parallel^{-1}\partial_z)Z_U^+
 &=-(\upsilon_\parallel/a_\parallel+Z_\beta^-)Z_U^+
                                      -Z_\beta^+Z_U^-,\nonumber\\
 (\partial_t+a_\parallel^{-1}\partial_z)Z_U^-
 &=-(\upsilon_\parallel/a_\parallel+Z_\beta^+)Z_U^-
                                      -Z_\beta^-Z_U^+.
 \label{ed:col:diagonal-system}
\end{align}

\begin{lemma}[Applicable continuation theorem and localisation]
\label{ed:col:local}
Smooth data \eqref{ed:col:initial-data} with positive $a_\parallel$
have a unique smooth local solution of \eqref{col:first-order}.
It continues across a finite time while the six first-order fields
$(a_\parallel,\upsilon_\parallel,Z_\beta^+,Z_\beta^-,
Z_\varphi^+,Z_\varphi^-)$ have bounded spatial $C^1$ norm and
$a_\parallel$ remains in a compact subinterval of $(0,\infty)$.
Two such solutions with $3/4\le a_\parallel\le5/4$ and identical
initial data on $|z|<\rho_{\rm in}$ agree on
\begin{equation}\label{ed:col:dependence-domain}
 |z|<\rho_{\rm in}-2(t+T_{\rm dev}),\qquad t\ge-T_{\rm dev}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Uses:} Taylor's author-hosted revised text
\cite[Theorem~5.1.B and Propositions~5.1.C--5.1.E]{Taylor1991Author}
and the explicit system \eqref{col:first-order}.
That theorem gives local $H^s$ existence for smooth symmetric
first-order systems with $s>n/2+1$. The cited propositions give
uniqueness, continuity in $H^s$, and continuation under a bounded
$C^1$ norm. Here $n=1$, so any fixed integer $s\ge3$ suffices.
In the variables $(V_U,W_U)$ the principal matrix has symmetric
blocks $\left(\begin{smallmatrix}0&-a_\parallel^{-1}\\
-a_\parallel^{-1}&0\end{smallmatrix}\right)$ and two zero entries.
All sources are smooth for $a_\parallel>0$. Extend the coefficients
smoothly outside $[1/2,3/2]$ before applying the theorem. Smooth
periodic data lie in every $H^s$. Applying the theorem for every
$s$ and using uniqueness preserves smoothness.

Localisation can be checked directly. Subtract two first-order
solutions and denote their difference by $\mathbf w$. The mean-value
formula gives
$\mathbf w_t+\mathsf A(t,z)\mathbf w_z=\mathsf B(t,z)\mathbf w$,
where $\mathsf A$ is symmetric, all its eigenvalues have absolute
value at most $4/3$, and $\mathsf B$ is bounded while the solutions
have bounded $C^1$ norms. On the shrinking interval
$I(t)=(-\rho_{\rm in}+2(t+T_{\rm dev}),
\rho_{\rm in}-2(t+T_{\rm dev}))$, differentiate the energy and
integrate by parts to obtain
\[
 \frac{d}{dt}\frac12\int_{I(t)}|\mathbf w|^2dz
 \le\bigl(2\|\mathsf B\|_\infty+\|\partial_z\mathsf A\|_\infty\bigr)
                \frac12\int_{I(t)}|\mathbf w|^2dz.
\]
The moving-boundary terms are nonpositive because their inward speed
is $2>4/3$. Zero initial energy and Gronwall's inequality prove
\eqref{ed:col:dependence-domain}.

Define $U$ by integrating $U_t=V_U$ with its initial value.
The second equation of \eqref{col:first-order} gives
$\partial_t(U_z-a_\parallel W_U)=0$. The initial compatibility
$U_z=a_\parallel W_U$ therefore persists, so the first-order
solution reconstructs a solution of \eqref{col:evolution}.
\end{proof}

\subsection{The weighted bootstrap}
Define the scalar norm bounds
\[
 Y_U(t)=\|Z_U^+(t)\|_{\varepsilon,3}+\|Z_U^-(t)\|_{\varepsilon,3}
 \quad(U=\beta,\varphi),\qquad
 A_0(t)=\|a_\parallel(t)-1\|_{\varepsilon,3},\quad
 A_1(t)=\|\upsilon_\parallel(t)\|_{\varepsilon,3}.
\]

\begin{lemma}[Weighted product and transport estimates]
\label{ed:col:weighted}
The norm \eqref{ed:col:weighted-norm} obeys
$\|fg\|_{\varepsilon,3}\le
\|f\|_{\varepsilon,3}\|g\|_{\varepsilon,3}$.
If $A_0\le1/4$, then
\begin{align}
 \|a_\parallel^{-1}\|_{\varepsilon,3}&\le4/3,\qquad
 \|a_\parallel^{-1}-1\|_{\varepsilon,3}\le(4/3)A_0,\nonumber\\
 \sum_{j=0}^3\frac{\varepsilon^j}{j!}
 \|[\partial_z^j,a_\parallel^{-1}]\partial_z f\|_\infty
 &\le4\varepsilon^{-1}A_0\|f\|_{\varepsilon,3}.
 \label{ed:col:commutator}
\end{align}
Every smooth solution of \eqref{ed:col:diagonal-system} with
$A_0\le1/4$ satisfies
\begin{equation}\label{ed:col:transport-bound}
 Y_U(t)\le Y_U(-T_{\rm dev})+
 \int_{-T_{\rm dev}}^t
 8\bigl(\varepsilon^{-1}A_0(s)+A_1(s)+Y_\beta(s)\bigr)
                       Y_U(s)\,ds.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Uses:} the product rule, \eqref{ed:col:weighted-norm}, and
\eqref{ed:col:diagonal-system}.
The factorial weights turn every product-rule term into a product
of two weighted derivatives. Summation proves the algebra bound.
Apply it to the geometric series for
$(1+(a_\parallel-1))^{-1}$ to obtain the two inverse bounds.
For the commutator, a term with $i\ge1$ derivatives on the inverse is
\[
 \frac{\varepsilon^i}{i!}\partial_z^i(a_\parallel^{-1}-1)
 \frac{\varepsilon^{j-i}}{(j-i)!}\partial_z^{j-i+1}f.
\]
The last factor is $(j-i+1)/\varepsilon$ times the weighted
derivative of order $j-i+1\le3$. Summing and using the inverse bound
proves \eqref{ed:col:commutator}.
Commute the spatial derivatives with both transports and integrate
along their characteristics. The commutator contributes
$4\varepsilon^{-1}A_0Y_U$, and the source products contribute at most
$((4/3)A_1+2Y_\beta)Y_U$. The coefficient in
\eqref{ed:col:transport-bound} bounds their sum. Supremising over
the initial footpoints of all characteristics proves the assertion.
\end{proof}

\begin{lemma}[A closed coarse bootstrap on the fixed interval]
\label{ed:col:coarse}
Under Lemma~\ref{ed:col:incoming}, put
\[
 \mathfrak k=4\mathfrak c_{\rm data},\qquad
 \mathfrak c_4=3\Delta t_{\rm col}(1+\Delta t_{\rm col})\mathfrak k^2.
\]
There is $\varepsilon_{\rm coarse}>0$, depending only on these
constants and $\varepsilon_{\rm data}$, for which the solution
exists up to $t_{\rm col,end}$ and satisfies
\begin{align}
 Y_\varphi(t)&\le2\mathfrak c_{\rm data}\varepsilon^2,\qquad
 Y_\beta(t)\le2\mathfrak c_{\rm data}\varepsilon^5,\nonumber\\
 A_0(t)+A_1(t)&\le\mathfrak c_4\varepsilon^4,\qquad
 3/4<a_\parallel(t,z)<5/4 .
 \label{ed:col:coarse-bounds}
\end{align}
\end{lemma}
\begin{proof}
\emph{Uses:} Lemmas~\ref{ed:col:incoming}, \ref{ed:col:local},
and \ref{ed:col:weighted}.
Take $\varepsilon_{\rm coarse}\le\min(1,\varepsilon_{\rm data})$
small enough that
\begin{equation}\label{ed:col:coarse-threshold}
 \mathfrak k\varepsilon_{\rm coarse}^2\le\tfrac14,\qquad
 24\mathfrak k\Delta t_{\rm col}\varepsilon_{\rm coarse}\le\log2,\qquad
 \mathfrak c_4\varepsilon_{\rm coarse}^2\le\tfrac12\mathfrak k.
\end{equation}
Bootstrap the four inequalities
\[
 Y_\varphi\le\mathfrak k\varepsilon^2,\quad
 Y_\beta\le\mathfrak k\varepsilon^2,\quad
 A_0\le\mathfrak k\varepsilon^2,\quad A_1\le\mathfrak k\varepsilon^2.
\]
They hold strictly initially. On a bootstrap interval the transport
coefficient in \eqref{ed:col:transport-bound} is at most
$24\mathfrak k\varepsilon$. Thus
\begin{align}
 Y_\varphi(t)&\le\mathfrak c_{\rm data}\varepsilon^2
       e^{24\mathfrak k\Delta t_{\rm col}\varepsilon}
        \le\tfrac12\mathfrak k\varepsilon^2,\nonumber\\
 Y_\beta(t)&\le\mathfrak c_{\rm data}\varepsilon^5
       e^{24\mathfrak k\Delta t_{\rm col}\varepsilon}
        \le\tfrac12\mathfrak k\varepsilon^5
        \le\tfrac12\mathfrak k\varepsilon^2.
 \label{ed:col:transport-improvements}
\end{align}
Since $V_U=(Z_U^++Z_U^-)/2$ and $W_U=(Z_U^+-Z_U^-)/2$,
the final equation in \eqref{col:first-order} gives
\begin{align}
 A_1(t)&\le\tfrac54\int_{-T_{\rm dev}}^t
               (Y_\varphi(s)^2+Y_\beta(s)^2)\,ds
       \le\tfrac52\Delta t_{\rm col}\mathfrak k^2\varepsilon^4,\nonumber\\
 A_0(t)&\le\Delta t_{\rm col}\sup_{s\le t}A_1(s),\nonumber\\
 A_0(t)+A_1(t)&\le\mathfrak c_4\varepsilon^4
                         \le\tfrac12\mathfrak k\varepsilon^2.
 \label{ed:col:longitudinal-coarse}
\end{align}
These strict improvements exclude a first exit by continuity.
For each fixed positive width they bound the spatial $C^1$ norm of
every first-order field, since
$\|\partial_z f\|_\infty\le\varepsilon^{-1}\|f\|_{\varepsilon,3}$.
They also keep $a_\parallel$ away from zero. Therefore
Lemma~\ref{ed:col:local} excludes an earlier maximal existence time.
The solution reaches $t_{\rm col,end}$ with the displayed bounds.
\end{proof}

\begin{lemma}[Comparison with the free incoming fields]
\label{ed:col:comparison}
For widths below a threshold depending on the fixed data of
Lemma~\ref{ed:col:incoming},
\begin{equation}\label{ed:col:comparison-bound}
 \|(V_\varphi-V_{\varphi,0},W_\varphi-W_{\varphi,0})(t)\|_{\varepsilon,3}
 \le\mathfrak c_5\varepsilon^5
 \quad(-T_{\rm dev}\le t\le t_{\rm col,end}),
\end{equation}
where $\mathfrak c_5$ depends only on those fixed data.
\end{lemma}
\begin{proof}
\emph{Uses:} Lemmas~\ref{ed:col:incoming}, \ref{ed:col:weighted},
and \ref{ed:col:coarse}.
Set $\Delta V=V_\varphi-V_{\varphi,0}$ and $\Delta W=W_\varphi-W_{\varphi,0}$.
They vanish initially. Subtraction of the free equations gives
\begin{align}
 (\Delta V)_t-a_\parallel^{-1}(\Delta W)_z
 &=(a_\parallel^{-1}-1)(W_{\varphi,0})_z
  -\upsilon_\parallel V_\varphi/a_\parallel
  -2V_\beta V_\varphi+2W_\beta W_\varphi,\nonumber\\
 (\Delta W)_t-a_\parallel^{-1}(\Delta V)_z
 &=(a_\parallel^{-1}-1)(V_{\varphi,0})_z
  -\upsilon_\parallel W_\varphi/a_\parallel .
 \label{ed:col:comparison-system}
\end{align}
The sum of the source norms is bounded by
\begin{align}
 &\tfrac43\mathfrak c_4\mathfrak c_{\rm data}\varepsilon^5
 +\tfrac83\mathfrak c_4\mathfrak c_{\rm data}\varepsilon^6
 +8\mathfrak c_{\rm data}^2\varepsilon^7
 \le\mathfrak c_{\rm cmp}\varepsilon^5,\nonumber\\
 &\mathfrak c_{\rm cmp}
   =4\mathfrak c_4\mathfrak c_{\rm data}+8\mathfrak c_{\rm data}^2.
 \label{ed:col:comparison-source}
\end{align}
The commutator coefficient for the differences is at most
$4\mathfrak c_4\varepsilon^3$. Decrease the width threshold until
$4\mathfrak c_4\Delta t_{\rm col}\varepsilon^3\le\log2$.
Characteristic integration of the sum and difference of
\eqref{ed:col:comparison-system} then gives
\[
 \|(\Delta V,\Delta W)(t)\|_{\varepsilon,3}
       \le4\Delta t_{\rm col}\mathfrak c_{\rm cmp}\varepsilon^5.
\]
The factor four covers the source conversion and the exponential bound. This defines
$\mathfrak c_5$ and proves \eqref{ed:col:comparison-bound}.
\end{proof}

\begin{lemma}[Short overlap and the refined longitudinal bound]
\label{ed:col:null-improvement}
For the same fixed data and widths below the preceding thresholds,
\begin{equation}\label{ed:col:refined-spatial}
 \|\beta\|_{\varepsilon,3}
 +\|\varphi-\varphi^{\rm per}_0\|_{\varepsilon,3}
 +\|a_\parallel-1\|_{\varepsilon,3}
 +\|\upsilon_\parallel\|_{\varepsilon,3}
             \le\mathfrak c_6\varepsilon^5 .
\end{equation}
The constant depends only on the data of Lemma~\ref{ed:col:incoming}.
\end{lemma}
\begin{proof}
\emph{Uses:} Lemmas~\ref{ed:col:coarse}, \ref{ed:col:comparison},
and \eqref{col:first-order}.
The free quadratic term is
\begin{equation}\label{ed:col:null-product}
 -V_{\varphi,0}^2+W_{\varphi,0}^2
 =-4(\varphi^{\rm per}_\varepsilon)'(t-z)
                   (\varphi^{\rm per}_\varepsilon)'(t+z).
\end{equation}
Its weighted norm is at most
$4\mathfrak c_{\rm data}^2\varepsilon^4$.
If both factors are nonzero, each phase lies within $M_\psi\varepsilon$
of an integer multiple of $2\rho_{\rm per}$, and $t$ lies within that
distance of an integer multiple of $\rho_{\rm per}$. By
\eqref{ed:col:domain-constants}, only the multiple zero is possible
in the prescribed time interval. Thus the product is supported in
$|t|\le M_\psi\varepsilon$.

Expand $V_\varphi=V_{\varphi,0}+\Delta V$, $W_\varphi=W_{\varphi,0}+\Delta W$ in
the last equation of \eqref{col:first-order}. The error obeys
\begin{align}
 \|\upsilon_{\parallel,t}-(-V_{\varphi,0}^2+W_{\varphi,0}^2)\|_{\varepsilon,3}
 &\le4\mathfrak c_4\mathfrak c_{\rm data}^2\varepsilon^8
   +5\mathfrak c_{\rm data}\mathfrak c_5\varepsilon^7
   +\tfrac54\mathfrak c_5^2\varepsilon^{10}\nonumber\\
 &\hspace{5mm}+10\mathfrak c_{\rm data}^2\varepsilon^{10}
 \le\mathfrak c_7\varepsilon^7,
 \label{ed:col:null-error}
\end{align}
where $\mathfrak c_7$ is the sum of the four fixed coefficients.
Integrating the supported main term and its error yields
\begin{align}
 A_1(t)&\le8M_\psi\mathfrak c_{\rm data}^2\varepsilon^5
             +\Delta t_{\rm col}\mathfrak c_7\varepsilon^7,\nonumber\\
 A_0(t)&\le\Delta t_{\rm col}\sup_s A_1(s).
 \label{ed:col:longitudinal-improvement}
\end{align}
Integration of $\beta_t=V_\beta$ and
$(\varphi-\varphi^{\rm per}_0)_t=\Delta V$ gives
\[
 \|\beta(t)\|_{\varepsilon,3}
 \le(1+2\Delta t_{\rm col})\mathfrak c_{\rm data}\varepsilon^5,
 \qquad
 \|\varphi-\varphi^{\rm per}_0\|_{\varepsilon,3}
 \le\Delta t_{\rm col}\mathfrak c_5\varepsilon^5.
\]
Adding these coefficients and those in
\eqref{ed:col:longitudinal-improvement} defines $\mathfrak c_6$.
\end{proof}

\subsection{Mixed derivatives and the exact development}
\begin{lemma}[Time-space derivatives through total order three]
\label{ed:col:mixed}
Under the fixed hypotheses of Lemma~\ref{ed:col:incoming}, on the
physical domain, every pair of nonnegative integers $j,k$ with
$j+k\le3$ satisfies
\begin{equation}\label{ed:col:mixed-bound}
 \|\partial_t^j\partial_z^k\beta\|_\infty
 +\|\partial_t^j\partial_z^k(a_\parallel-1)\|_\infty
 +\|\partial_t^j\partial_z^k(\varphi-\varphi_0)\|_\infty
 \le\mathfrak c_{\rm mix}\varepsilon^{5-j-k}.
\end{equation}
The threshold and constant depend only on the fixed data in that
lemma, and not on the width.
\end{lemma}
\begin{proof}
\emph{Uses:} Lemmas~\ref{ed:col:coarse},
\ref{ed:col:comparison}, \ref{ed:col:null-improvement}, and
\eqref{col:first-order}, \eqref{ed:col:comparison-system}.
Pure spatial derivatives follow by removing the weights from
\eqref{ed:col:refined-spatial}. In this proof put
$w_\varphi=\varphi-\varphi^{\rm per}_0$. The first time derivatives are
\[
 \beta_t=V_\beta,\qquad (w_\varphi)_t=\Delta V,\qquad
 a_{\parallel,t}=\upsilon_\parallel.
\]
The cited bounds therefore give, for $0\le k\le2$,
\begin{equation}\label{ed:col:mixed-one-time}
 \|\partial_z^k(\beta_t,(w_\varphi)_t,a_{\parallel,t})\|_\infty
 \le\mathfrak c_{t1}\varepsilon^{5-k}.
\end{equation}
For two time derivatives the exact equations are
\begin{align}
 \beta_{tt}
 &=a_\parallel^{-1}(W_\beta)_z
   -\upsilon_\parallel V_\beta/a_\parallel
   -2V_\beta^2+2W_\beta^2,\nonumber\\
 (w_\varphi)_{tt}
 &=a_\parallel^{-1}(\Delta W)_z
   +(a_\parallel^{-1}-1)(W_{\varphi,0})_z
   -\upsilon_\parallel V_\varphi/a_\parallel
   -2V_\beta V_\varphi+2W_\beta W_\varphi,\nonumber\\
 a_{\parallel,tt}
 &=a_\parallel(-V_\varphi^2+W_\varphi^2+V_\beta^2-W_\beta^2).
 \label{ed:col:second-time-identities}
\end{align}
For $k=0,1$, the first spatial-derivative term in either of the first
two lines is bounded by a fixed multiple of $\varepsilon^{4-k}$.
The free derivative $(W_{\varphi,0})_z$ is of order $\varepsilon$ and its
coefficient $a_\parallel^{-1}-1$ is of order $\varepsilon^5$.
That product is therefore $O(\varepsilon^{6-k})$. The other products
in those two lines are $O(\varepsilon^{7-k})$ or smaller.
The last line is $O(\varepsilon^{4-k})$. The product rule gives
\begin{equation}\label{ed:col:mixed-two-time}
 \|\partial_z^k(\beta_{tt},(w_\varphi)_{tt},a_{\parallel,tt})\|_\infty
 \le\mathfrak c_{t2}\varepsilon^{4-k},\qquad k=0,1.
\end{equation}

For a third time derivative, differentiate
\eqref{ed:col:second-time-identities} and substitute
\begin{align*}
 (W_\beta)_t
 &=a_\parallel^{-1}(V_\beta)_z
                  -\upsilon_\parallel W_\beta/a_\parallel,\\
 (\Delta W)_t
 &=a_\parallel^{-1}(\Delta V)_z
   +(a_\parallel^{-1}-1)(V_{\varphi,0})_z
                  -\upsilon_\parallel W_\varphi/a_\parallel,\\
 \partial_t a_\parallel^{-1}
 &=-a_\parallel^{-2}\upsilon_\parallel .
\end{align*}
After one spatial derivative the first two lines involve
$(V_\beta)_{zz}$ and $(\Delta V)_{zz}$, each
$O(\varepsilon^3)$. All other terms in those differentiated lines
are $O(\varepsilon^5)$ or smaller. The second free derivatives of
$(V_{\varphi,0},W_{\varphi,0})$ are $O(1)$, so a speed-error coefficient still gives
$O(\varepsilon^5)$. The original equations give
$(V_\varphi)_t,(W_\varphi)_t=O(\varepsilon)$.
Differentiating the last line of
\eqref{ed:col:second-time-identities} thus gives products of orders
$\varepsilon^2\varepsilon$ and higher. Consequently
\begin{equation}\label{ed:col:mixed-three-time}
 \|(\beta_{ttt},(w_\varphi)_{ttt},a_{\parallel,ttt})\|_\infty
 \le\mathfrak c_{t3}\varepsilon^3 .
\end{equation}
For $\varepsilon\le1$, these estimates imply
\eqref{ed:col:mixed-bound}. The periodic free field equals
$\varphi_0$ on the physical domain. Additional derivatives of the
fixed smooth profile are used in this construction, but no fourth
derivative bound is imposed on the physical prior.
\end{proof}

\begin{proposition}[Uniform exact development]
\label{col:existence}\label{ed:col:existence}
For the fixed tube, fixed profile and fixed positive slacks above,
there is $\varepsilon_{\rm col}>0$ such that every
$0<\varepsilon\le\varepsilon_{\rm col}$ has a smooth exact-vacuum
development on $\mathcal T_{\rm ext}$, hence on the entire fixed
physical tube. For every time-space
multi-index $\alpha$ with $|\alpha|\le3$,
\begin{equation}\label{col:nonlinear-remainder}
 |\partial^\alpha\beta|+|\partial^\alpha(a_\parallel-1)|
       +|\partial^\alpha(\varphi-\varphi_0)|
 \le\mathfrak c_{\rm col}\varepsilon^{5-|\alpha|}.
\end{equation}
After a constant transverse rotation the spatial metric is
\begin{equation}\label{col:metric-remainder}
 \gamma_{\mathsf H}
       =I+2\varphi_0\mathsf H+\mathsf{Rem}_{\mathsf H},\qquad
 \|\partial^\alpha\mathsf{Rem}_{\mathsf H}\|_\infty
       \le\mathfrak c_{\rm col,met}\varepsilon^{5-|\alpha|}
                     \quad(|\alpha|\le3),
\end{equation}
where $\mathsf H$ is transverse trace-free with eigenvalues $1,-1,0$.
All constants and the threshold depend only on the fixed data of
Lemma~\ref{ed:col:incoming} and the fixed auxiliary enlarged tube.
\end{proposition}
\begin{proof}
\emph{Uses:} Lemmas~\ref{ed:col:reduction}, \ref{ed:col:incoming},
\ref{ed:col:local}, \ref{ed:col:coarse},
\ref{ed:col:null-improvement}, and \ref{ed:col:mixed}.
The coarse bootstrap and continuation lemma supply a smooth solution
on the auxiliary circle throughout the fixed time interval.
The inequalities \eqref{ed:col:domain-constants} put the observation
tube $\mathcal T_{\rm ext}$ strictly inside \eqref{ed:col:dependence-domain}, so its solution
is independent of the extension outside the initial constraint
interval. The incoming lemma verifies the constraints on that
interval, and the reduction lemma propagates them. The restriction
to $\mathcal T_{\rm ext}$ is therefore exactly vacuum.

Before $t<-M_\psi\varepsilon$, the uncut fields
$a_\parallel=1$, $\beta=\beta^{\rm in}$ and $\varphi=\varphi_0$
solve the equations: the two phases cannot both have reached their
incoming support, so every point lies in a single-wave or flat
region. They have the prescribed initial data on
$|z|<\rho_{\rm in}$. Localisation and uniqueness identify them with
the constructed solution in the corresponding physical domain.
Thus any fixed calibration prefix on which both phases are strictly
less than $-M_\psi\varepsilon$ is exactly flat.

The mixed derivative lemma gives \eqref{col:nonlinear-remainder}.
The explicit leading field has
$\partial^\alpha\varphi_0=O(\varepsilon^{3-|\alpha|})$ through
order three. Expand $e^{2\beta\pm2\varphi}$ to first order in
$\varphi_0$, and $a_\parallel^2$ to zeroth order.
Every remaining linear term is bounded by
\eqref{col:nonlinear-remainder}. Every quadratic leading term has
order $\varepsilon^{6-|\alpha|}$ by the product rule.
The differentiated exponential remainders satisfy the same bound,
because $\beta$ and $\varphi$ are uniformly small.
This proves \eqref{col:metric-remainder}. Constant transverse
rotations preserve spectral norm and commute with time and axial
derivatives.
\end{proof}

\subsection{Admission, all third partials, and the proper derivative cap}

Here \(\mathsf H=\mathsf H(w)\), \(|w|=1\), is the \(3\times3\)
matrix in Proposition~\ref{col:existence};
\(\mathsf H_\perp=\mathsf H_\perp(w)\) is its \(2\times2\)
transverse block. Their operator norms agree.
The prescribed prefix is kept fixed. A sufficient condition for
full-class admission, satisfied by Example~\ref{ed:example:controls}, is
\[
 s_{\rm pre}:=\sup\{t\pm e\cdot x:
      (t,x)\in I_{\rm pre}\times B_{\rho_{\rm out}}\}<0.
\]
For $M_\psi\varepsilon<-s_{\rm pre}$, both incoming phases precede
the pulse there. Uniqueness and domain of dependence make the
development exactly flat on this same prefix for every width and
polarisation. The fixed-label clocks therefore have identical
mutual-rest calibration there. Suppose also that the fixed controls
have strict slack at flat space: $\underline\gamma<1<\overline\gamma$,
$M_1,M_2>0$, and the local-query length and duration conditions lie
strictly inside the flat shooting and boundary margins of
Lemma~\ref{ed:lem:pilot-expansion}. Since the $C^2$
distance from flat space tends to zero, every fixed ellipticity,
lower-order and causal-margin condition with strict slack at flat space
holds for
\(\varepsilon<\varepsilon_{\rm adm}
(\boldsymbol\Theta,\psi,\lambda)\).
Take the threshold from Proposition~\ref{col:existence}, then
decrease it until the bounds in \eqref{col:metric-remainder}
lie below these fixed positive gaps. These are sufficient conditions
for the full controlled class, with $M_3\ge2D_{\rm tide}$ as used below.
For an arbitrary smaller prior, membership is instead the explicit
assumption in Hypothesis~\ref{ed:hyp:admissionC}; no membership follows
from bounds alone.
The causal margin is preserved by the shooting bounds of
Lemma~\ref{ed:lem:pilot-expansion}.

There are twenty third partial derivatives in four coordinates. Only
derivatives in $t,z$ can be nonzero before an axis rotation. After a
constant spatial rotation sending the axis to a unit vector $e$, each
spatial differentiation contributes a factor $\pm e_j$. Thus, in the
original physical derivative coordinates, every third partial obeys
\begin{equation}
 \|\partial^\alpha(2\varphi_0{\mathsf H})\|_\infty\leq2\lambda {D_{\rm tide}},
 \qquad |\alpha|=3.
 \label{col:twenty-controls}
\end{equation}
This uses $\|{\psi}^{(4)}\|_\infty\leq1$ and $|e_j|\leq1$, and holds in
spectral norm as well as componentwise. The remainder costs $O({\varepsilon}^2)$.
Hence a bound $2{D_{\rm tide}}$ on each individual third partial admits the
construction once
\(\mathfrak c\varepsilon^2<2(1-\lambda)D_{\rm tide}\), where
\(\mathfrak c\) is the remainder constant in
Proposition~\ref{col:existence}.

At the central clock, in a fixed eigenbasis of ${\mathsf H}$, the parallel frame is
\[
 F(t)=\operatorname{diag}(e^{-{\beta}-{\varphi}},e^{-{\beta}+{\varphi}},{a_\parallel}^{-1})(t,0)
\]
in coordinate order $(x,y,z)$, with prefix value $I_3$. The electric tide
has diagonal entries
\[
 -({\beta}+{\varphi})_{tt}-({\beta}+{\varphi})_t^2,\quad
 -({\beta}-{\varphi})_{tt}-({\beta}-{\varphi})_t^2,\quad -{a_\parallel}_{tt}/{a_\parallel}.
\]
As tensors in the calibrated parallel frame, therefore,
\begin{equation}
 \mathcal E_{\mathsf H}(t)=\lambda {D_{\rm tide}}{\varepsilon} {\psi}'''(t/{\varepsilon}){\mathsf H}+O({\varepsilon}^3),\qquad
 \mathcal E_{\mathsf H}'(t)=\lambda {D_{\rm tide}} {\psi}^{(4)}(t/{\varepsilon}){\mathsf H}+O({\varepsilon}^2).
 \label{col:proper-cap}
\end{equation}
These estimates hold uniformly on the fixed central interval:
differentiate the exact tide entries and apply
Lemma~\ref{ed:col:mixed} to every occurrence of
\(\beta,a_\parallel-1,\varphi-\varphi_0\).
Their second derivatives are \(O(\varepsilon^3)\), their third
derivatives are \(O(\varepsilon^2)\), and products of first
derivatives are \(O(\varepsilon^4)\) in the tide and
\(O(\varepsilon^3)\) in its derivative.
At \(z=0\),
\(-\varphi_{0,tt}=\lambda D_{\rm tide}\varepsilon\psi'''(t/\varepsilon)\).
The prime
here is the proper-time derivative in the parallel frame. Thus the cap
\(D_{\rm tide}\) holds once
\(\mathfrak c\varepsilon^2<(1-\lambda)D_{\rm tide}\).
Decrease \(\varepsilon_{\rm adm}(\boldsymbol\Theta,\psi,\lambda)\)
to impose this restriction. The cap has not been replaced by a
coordinate derivative constraint.

\subsection{Uniform fifth-order remainder for every legal ray}

\begin{lemma}[All-ray reception expansion]
\label{col:all-ray}
Let a legal reception ray stay in the fixed tube, with duration $T_{\rm ray}$
bounded by the experimental horizon. Its emission event is $(t_e,x_e)$,
with $z_e=(x_e)_3$,
its receiver label is \(x_{\rm rec}\), and
\(\ell_{\rm ray}=|x_{\rm rec}-x_e|>0\),
\(\nu=(x_{\rm rec}-x_e)/\ell_{\rm ray}\).
Uniformly over all such rays,
\begin{equation}
 T_{\rm ray}=\ell_{\rm ray}+\lambda {D_{\rm tide}}{\varepsilon}^4 \mathscr L_{\mathfrak q_\varepsilon}k_{\mathsf H}+O({\varepsilon}^5),\qquad
 k_{\mathsf H}(t,X)=-{\mathsf H}\{{\psi}'(t-X_3)+{\psi}'(t+X_3)\},
 \label{col:reception}
\end{equation}
where $\mathfrak q_\varepsilon$ starts at $(t_e/{\varepsilon},x_e/{\varepsilon})$, has direction ${\nu}$, length $\ell_{\rm ray}/{\varepsilon}$,
and $\mathscr L_{\mathfrak q}k=\frac12\int_0^L {\nu}^Tk(t+s,X+s{\nu}){\nu}\,ds$.
The comparison chord need not itself be an admissible query.
\end{lemma}
\begin{proof}
\emph{Uses:} Proposition~\ref{col:existence},
Lemma~\ref{ed:col:mixed}, and Definitions~\ref{ed:def:query}
and~\ref{ed:def:legal}.
Use coordinate time and write the spatial velocity as $v=(v_\perp,v_z)$.
The metric estimate first bounds \(|v|\) uniformly. Nullity
\(\gamma(v,v)=1\) then gives $|v|^2=1+O({\varepsilon}^3)$.
For $s_\pm=t\pm z(t)$,
\[
 \dot s_\pm\geq-{\mathfrak c}{\varepsilon}^3,\qquad
 |v_\perp|^2\leq2\dot s_\pm+{\mathfrak c}{\varepsilon}^3.
\]
The second bound uses
\(1-v_z^2\leq2(1\pm v_z)\) and the nullity estimate.
All ray integrals without limits below are over
$[t_e,t_e+T_{\rm ray}]$. Write $a_+=\max(a,0)$ for the positive
part and $\operatorname{clip}(a,l,u)=\min\{u,\max\{l,a\}\}$ for
$l\le u$. Let \(\chi_\pm\) indicate \(|s_\pm|\leq M_\psi\varepsilon\).
The clipped function
\(\operatorname{clip}(s_\pm,-M_\psi\varepsilon,M_\psi\varepsilon)\)
is absolutely continuous, with derivative
\(\chi_\pm\dot s_\pm\) almost everywhere. Its endpoint
change is at most \(2M_\psi\varepsilon\); the integral of the
negative part of its derivative is at most
\(\mathfrak c\varepsilon^3T_{\rm ray}\).
Using \(|a|=a+2(-a)_+\) gives
\begin{equation}
 \int\chi_\pm|\dot s_\pm|\,dt\leq2M_\psi\varepsilon+{\mathfrak c}{\varepsilon}^3T_{\rm ray},\qquad
 \int\chi_\pm|v_\perp|^2\,dt\leq4M_\psi\varepsilon+{\mathfrak c}{\varepsilon}^3T_{\rm ray}.
 \label{col:clipped}
\end{equation}
These inequalities do not assume monotonicity of either phase.

Retain the component structure of the connection before taking norms.
For transverse indices \(a,b\in\{1,2\}\), the leading connection
coefficients from \eqref{col:metric-remainder} are
\[
 \Gamma^0_{ab}=\varphi_{0,t}(\mathsf H_\perp)_{ab}
                    +O(\varepsilon^4),\quad
 \Gamma^a_{0b}=\varphi_{0,t}(\mathsf H_\perp)_{ab}
                    +O(\varepsilon^4),
\]
\[
 \Gamma^a_{zb}=\varphi_{0,z}(\mathsf H_\perp)_{ab}
                    +O(\varepsilon^4),\quad
 \Gamma^z_{ab}=-\varphi_{0,z}(\mathsf H_\perp)_{ab}
                    +O(\varepsilon^4).
\]
All other leading terms vanish. In coordinate time the exact
spatial geodesic equation is
\[
 \dot v^i=-2\Gamma^i_{0j}v^j-\Gamma^i_{jk}v^jv^k
                        +v^i\Gamma^0_{jk}v^jv^k .
\]
Define
\(\mathsf H_\perp[v_\perp,v_\perp]
   :=v_\perp^T\mathsf H_\perp v_\perp\).
Substitution of the four displayed connection terms gives
\begin{align}
 \dot v_\perp&=-2({\varphi}_{0,t}+v_z{\varphi}_{0,z}){\mathsf H}_\perp v_\perp
                 +{\varphi}_{0,t}\mathsf H_\perp[v_\perp,v_\perp]v_\perp+O({\varepsilon}^4),\nonumber\\
 \dot v_z&=({\varphi}_{0,z}+v_z{\varphi}_{0,t})\mathsf H_\perp[v_\perp,v_\perp]+O({\varepsilon}^4).
 \label{col:velocity}
\end{align}
The error includes the derivative of the metric remainder and the
smaller products of the leading metric with its derivative. It is
uniform for bounded velocities. The accompanying computer-algebra
producer checks this algebraic substitution from the exact metric;
Proposition~\ref{col:existence} supplies the analytic remainder.

The two combinations retain their own phase speeds:
\[
 {\varphi}_{0,t}+v_z{\varphi}_{0,z}=(\varphi^{\rm in}_\varepsilon)'(s_-)\dot s_-+(\varphi^{\rm in}_\varepsilon)'(s_+)\dot s_+,
\]
\[
 {\varphi}_{0,z}+v_z{\varphi}_{0,t}=-(\varphi^{\rm in}_\varepsilon)'(s_-)\dot s_-+(\varphi^{\rm in}_\varepsilon)'(s_+)\dot s_+.
\]
As $|(\varphi^{\rm in}_\varepsilon)'|\leq {\mathfrak c}{\varepsilon}^2$ on the phase bands, their contributions integrate
to $O({\varepsilon}^3)$ by the first bound in \eqref{col:clipped}. The remaining
energy term has $|\mathsf H_\perp[v_\perp,v_\perp]|\leq|v_\perp|^2$ and integrates to $O({\varepsilon}^3)$ by
the second bound. Hence
\begin{equation}
 \int|\dot v|\,dt\leq {\mathfrak c}{\varepsilon}^3.
 \label{col:velocity-variation}
\end{equation}
This improves the $O({\varepsilon}^{5/2})$ estimate obtained by discarding phase
speeds and using Cauchy--Schwarz alone.

The average velocity is
\(\bar v=T_{\rm ray}^{-1}\int v\,dt
        =(\ell_{\rm ray}/T_{\rm ray})\nu\).
Averaging the inequality
\(|v(t)-v(s)|\leq\int|\dot v|\,dt\) gives
\(|v(t)-\bar v|\leq\mathfrak c\varepsilon^3\).
Together with \(|v(t)|=1+O(\varepsilon^3)\), this proves
\[
 \bigl||\bar v|-1\bigr|\leq\mathfrak c\varepsilon^3,\qquad
 \ell_{\rm ray}/T_{\rm ray}=1+O(\varepsilon^3),\qquad
 v=\nu+O(\varepsilon^3).
\]
No error was divided by \(\ell_{\rm ray}\). The estimate is uniform for
shrinking links. In particular a positive-duration ray cannot join
identical spatial labels in this perturbative regime. Expanding nullity gives
\[
 |v|^2=1-2\varphi_0(t,z(t))\nu^T\mathsf H\nu
                         +O(\varepsilon^5).
\]
Replacing \(v\) by \(\nu\) in its leading quadratic term costs
\(O(\varepsilon^6)\). The squared component of \(v\) orthogonal
to \(\nu\) is also \(O(\varepsilon^6)\), and
\(\nu\cdot v>0\) for the chosen width threshold. Taking the
positive square root gives
\[
 {\nu}\cdot v=1-\varphi_0(t,z(t)){\nu}^T{\mathsf H}{\nu}+O({\varepsilon}^5).
\]
Integration uses
\(\int_{t_e}^{t_e+T_{\rm ray}}\nu\cdot v\,dt=\ell_{\rm ray}\).
The path differs from its unit-speed chord at equal elapsed time
by at most \(\mathfrak c\varepsilon^3T_{\rm ray}\).
Since \(|\nabla\varphi_0|\leq\mathfrak c\varepsilon^2\),
substituting the chord costs at most
\(\mathfrak c\varepsilon^5T_{\rm ray}^2\) in the integral.
Also \(|T_{\rm ray}-\ell_{\rm ray}|
      \leq\mathfrak c\varepsilon^3T_{\rm ray}\);
the change of integration limit costs at most
\(\mathfrak c\varepsilon^6T_{\rm ray}\).
The fixed horizon bounds \(T_{\rm ray}\), so
\[
 T_{\rm ray}=\ell_{\rm ray}+\int_0^{\ell_{\rm ray}}
    \varphi_0(t_e+s,z_e+s{\nu}_3){\nu}^T{\mathsf H}{\nu}\,ds
    +O({\varepsilon}^5),
\]
which is \eqref{col:reception}. The leading profile is defined on the
whole comparison chord. No bound uses an inverse phase speed, scaled
length, or scaled offset.
All constants and the width threshold depend only on
\(\boldsymbol\Theta,\psi,\lambda\), including the fixed
experimental horizon. None depends on the ray's phase speed,
link length or offset.
\end{proof}

\subsection{The triangular alternatives and the exact lower coefficient}

For this lower construction take a profile from
Section~\ref{sec:experiment} with $\psi'''(0)>0$.
Thus $\|\psi\|_\infty>0$; all observation scales divided by its
norm below are positive. The existence result above also permits the
zero profile, but that profile is not used for a lower bound.
Choose three unit vectors \(w_i\in\mathbb R^2\) separated by
\(120\) degrees, and use the fixed maps
\[
 \mathsf H_\perp(w)
  =\begin{pmatrix}w^{(1)}&w^{(2)}\\w^{(2)}&-w^{(1)}\end{pmatrix},
 \qquad \mathsf H(w)=\operatorname{diag}(\mathsf H_\perp(w),0).
\]
Set \(\mathsf H_{\perp,i}=\mathsf H_\perp(w_i)\) and
\(\mathsf H_i=\mathsf H(w_i)\). Then
\[
 \sum_i{\mathsf H}_i=0,\quad\|{\mathsf H}_i\|_{\rm op}=1,\quad
 \|{\mathsf H}_i-{\mathsf H}_j\|_{\rm op}=\sqrt3\quad(i\ne j).
\]
Use the same scalar development for the three models, rotating the
transverse axes in the common calibration labels. Every member is an
admitted exact vacuum model under Hypothesis~\ref{ed:hyp:admissionC},
or in the full controlled class under the sufficient conditions
verified above.

For a row let ${\mu}={\nu}_3$. When $|{\mu}|<1$, set
$v_0={\nu}_\perp/\sqrt{1-{\mu}^2}$. Integration gives
\begin{equation}
 \mathscr L_{\mathfrak q}(k_{{\mathsf H}_i}-k_{{\mathsf H}_j})=-\frac12v_0^T({\mathsf H}_{\perp,i}-{\mathsf H}_{\perp,j})v_0
          \{(1+{\mu})\Delta_-{\psi}+(1-{\mu})\Delta_+{\psi}\}.
 \label{col:two-phase-row}
\end{equation}
Explicitly, if the row starts at \((t,X)\) and has length
\(L\), the increments are
\[
 \Delta_\pm\psi
 =\psi(t\pm X_3+(1\pm\mu)L)-\psi(t\pm X_3).
\]
To obtain \eqref{col:two-phase-row}, integrate each derivative
along its phase and cancel
\((1-\mu^2)/(1\mp\mu)=1\pm\mu\).
The coefficients \(1+\mu\) and \(1-\mu\) are nonnegative and
sum to two; each increment has absolute value at most
\(2\|\psi\|_\infty\). Consequently
\begin{equation}
 |\mathscr L_{\mathfrak q}(k_{{\mathsf H}_i}-k_{{\mathsf H}_j})|\leq \Delta_{\rm row,\psi}:=2\sqrt3\|{\psi}\|_\infty.
 \label{col:row-width}
\end{equation}
For ${\mu}=\pm1$ the transverse contraction is identically zero; no division
by $1\mp {\mu}$ is made. For the periodic Euler profile a horizontal link
at $z=0$ from phase $-1$ to $1$, along an eigenaxis of ${\mathsf H}_i-{\mathsf H}_j$,
attains the bound.

Fix $0<\xi<1$ and set
\[
 {\varepsilon}^4=\frac{2(1-\xi)\delta}{\lambda {D_{\rm tide}}\Delta_{\rm row,\psi}}.
\]
At each common history answer the next legal action by the midrange of
the three leading reception timestamps, including the programmed
emission time. The true timestamp error is at most
\((1-\xi)\delta+\mathfrak c\varepsilon^5\leq\delta\).
Indeed, put
\(\alpha_{\rm col}=2(1-\xi)/
(\lambda D_{\rm tide}\Delta_{\rm row,\psi})\), so that
\(\varepsilon^4=\alpha_{\rm col}\delta\).
Take
\(\delta<\delta_{\rm col}(\boldsymbol\Theta,\psi,\lambda,\xi)\)
so that \(\varepsilon<\varepsilon_{\rm adm}\), the all-ray
threshold holds, and
\(\mathfrak c\alpha_{\rm col}\varepsilon\leq\xi\).
The rule is measurable as a function of the action. Every safe next
action must be legal in the three surviving models. Induction gives
the same finite-history law, hence the same countable-transcript and
private-seed output law, in all three. This supplies no auxiliary
direction, order, or validity observation.

Compression and trace removal to the transverse plane are a spectral
contraction. For every planar vector $y$ and ${\varrho}\geq0$,
\[
 \frac13\sum_{i=1}^3|{\varrho}w_i-y|
   \geq\frac13\sum_{i=1}^3 w_i\cdot({\varrho}w_i-y)={\varrho}.
\]
Thus the worst expected spectral loss is at least
$\lambda {D_{\rm tide}}{\varepsilon}{\psi}'''(0)-O({\varepsilon}^3)$. On division by
$S={D_{\rm tide}}^{3/4}\delta^{1/4}$ its asymptotic fourth power is at least
\[
 \lambda^3\frac{2(1-\xi)}{\Delta_{\rm row,\psi}}{\psi}'''(0)^4.
\]
First let $\delta\downarrow0$ for the fixed profile and slacks; then
remove the slacks and use the compact smooth Euler approximations from
the scalar theorem, with ${\psi}'''(0)\to1$, $\|{\psi}\|_\infty\to5/24$.
The resulting fourth power is
\begin{equation}
 \frac{2}{2\sqrt3(5/24)}=\frac{24}{5\sqrt3}.
 \label{col:sharp-lower}
\end{equation}
It matches the complete transverse posterior upper certificate
\[
 \inf_{\vartheta>0}\left\{\frac6{5\sqrt3}\vartheta^{-3}+\frac34\vartheta\right\}
       =\left(\frac{24}{5\sqrt3}\right)^{1/4}.
\]
The exact developments are an admitted extremising sequence, rather
than merely compatible linearised fields.

\subsection{Focusing lies outside the fixed observation problem}
\label{col:focusing}

Proposition~\ref{col:existence} proves regularity on the whole fixed tube
directly. No global completeness claim is required. The relation to
plane-wave focusing can nevertheless be quantified. Use incoming null
coordinates $(u,v)$ agreeing with $t-z,t+z$ in the respective single-wave
regions. They need not equal those expressions inside the interaction.
The transverse orbit area \(\mathscr A=e^{2\beta}\) satisfies
\[
 \Box_{\rm base}\mathscr A
 =2e^{2\beta}\Box_{\rm base}\beta
       +4e^{2\beta}\langle\nabla\beta,\nabla\beta\rangle_{\rm base}
 =0
\]
by \eqref{col:evolution}.
In two-dimensional null coordinates the wave operator is a
nonzero scalar multiple of \(\partial_u\partial_v\), so
\(\mathscr A_{uv}=0\). Matching
the incoming Rosen regions yields the exact identity
\begin{equation}
 {\mathscr A}(u,v)=r^{\rm in}_\varepsilon(u)^2+r^{\rm in}_\varepsilon(v)^2-1.
 \label{col:area}
\end{equation}

After the pulse \(r^{\rm in}_\varepsilon\) is affine. If \(\psi''\) is nonzero, write its slope
as $-\kappa_{{\rm foc},\varepsilon}$. Integrating \eqref{col:incoming-constraint} and using
\(r^{\rm in}_\varepsilon=1+O(\varepsilon^6)\) within the pulse gives
\begin{equation}
 \kappa_{{\rm foc},\varepsilon}=\kappa_{\rm foc}{\varepsilon}^5+O({\varepsilon}^{11}),\qquad
 \kappa_{\rm foc}=\frac{\lambda^2{D_{\rm tide}}^2}{4}
                      \int_{\mathbb R}({\psi}''(s))^2\,ds>0.
 \label{col:kappa}
\end{equation}
On $u=v=s$, the area-zero locus is at the affine-tail phase
\[
 s=M_\psi\varepsilon
      +\frac{r^{\rm in}_\varepsilon(M_\psi\varepsilon)-1/\sqrt2}{\kappa_{{\rm foc},\varepsilon}}
   =\frac{1-1/\sqrt2}{\kappa_{\rm foc}}{\varepsilon}^{-5}+O({\varepsilon}).
\]
This is an incoming-phase focusing scale. On every fixed compact
null-coordinate domain, in contrast, ${\mathscr A}=1+O({\varepsilon}^5)$ and is strictly
positive. The synchronous fixed-tube regularity was proved separately.

Area collapse, Gaussian-coordinate caustics, and curvature blow-up are
distinct statements. The classical colliding-wave setting and its
focusing problem are treated by Khan--Penrose, Szekeres and Griffiths
\cite{KhanPenrose1971,Szekeres1972,Griffiths1991}. No assertion is made
that every smooth profile has the same global singularity type, or that
the synchronous proper-time distance equals the displayed phase
distance. Neither claim is needed for admission or the sharp limit.

\section{The opposite-sense equality and the common transcript}
\label{sec:binary-lower}

The remaining B lower family uses the same Jacobi construction as
\eqref{law:eq:rosen-jacobi}. Fix a unit polarisation vector \(w\),
put \(\mathsf H_\perp=\mathsf H_\perp(w)\), and set
\(\mathsf H=\mathsf H(w)=\operatorname{diag}(\mathsf H_\perp,0)\).
The curvature ODE acts on the \(2\times2\) block; the target
is a \(3\times3\) tensor. Put
\[
 \mathcal V_{\varsigma,{\varepsilon}}(s)
 =-\varsigma\lambda D_{\rm tide} {\varepsilon}{\psi}'''(s/{\varepsilon}){\mathsf H}_\perp,\qquad
 s=t-\varsigma z,\qquad \varsigma\in\{+1,-1\}.
\]
The two synchronous metrics have opposite calibrated targets
$\varsigma\lambda D_{\rm tide} {\varepsilon}{\psi}'''(t/{\varepsilon}){\mathsf H}$, exactly. The admission proof
for the one-sense families applies to each. In particular these are
actual members of the fixed prior for
\(0<\varepsilon<\varepsilon_{\rm bin}
(\boldsymbol\Theta,\psi,\lambda,w)\), where the threshold is
the minimum of the two thresholds in
Lemma~\ref{law:lem:rosen-admission} and
Hypothesis~\ref{ed:hyp:admissionB},
with one common flat prefix and the original proper derivative cap.

Their leading metric profiles are
\[
 k_\varsigma(t,X)=-2\varsigma {\mathsf H} {\psi}'(t-\varsigma X_3).
\]
The all-ray proof in Lemma~\ref{col:all-ray} also applies with one
incoming profile zero and the other doubled, with its sign changed
when \(\varsigma=-1\). Its component equations
use only the transverse leading metric, phase-band support and the
$O({\varepsilon}^{5-j})$ remainders through order three. These are exactly the
Jacobi estimates in Lemma~\ref{law:lem:rosen-admission}.
In detail, nullity and the one remaining clipped phase give
\eqref{col:clipped}; the component equation
\eqref{col:velocity} then gives
\(\int|\dot v|\,dt\leq\mathfrak c\varepsilon^3\).
The mean-velocity, nullity and chord substitutions in that lemma
depend only on this inequality and the metric remainder.
They therefore yield
\[
 T_\varsigma=t_e+\ell_{\rm ray}+\lambda D_{\rm tide} {\varepsilon}^4\mathscr L_{\mathfrak q_\varepsilon}k_\varsigma+O({\varepsilon}^5)
\]
uniformly for every legal ray, including shrinking links and grazing
or equal phases. This use is a consequence of the written all-ray
proof, not a comparison restricted to a selected catalogue.

For ${\mu}={\nu}_3$ and $|{\mu}|<1$, set
${\upsilon}={\nu}_\perp/\sqrt{1-{\mu}^2}$. The difference of the leading rows is
\[
 \mathscr L_{\mathfrak q}(k_+-k_-)=-{\upsilon}^T{\mathsf H}_\perp{\upsilon}\{(1+{\mu})\Delta_-{\psi}+(1-{\mu})\Delta_+{\psi}\}.
\]
It has absolute value at most $4{A_\psi}$, where ${A_\psi}=\|{\psi}\|_\infty$.
At ${\mu}=\pm1$ both transverse contractions vanish. The periodic Euler
limit attains the bound on a horizontal ray at $z=0$ crossing the
opposite primitive extrema. Fix $0<\xi<1$ and choose
\[
 {\varepsilon}^4=\frac{2(1-\xi)\delta}{4\lambda D_{\rm tide} {A_\psi}}.
\]
The midpoint of the two leading arrivals lies within
\((1-\xi)\delta+\mathfrak c\varepsilon^5\leq\delta\)
of each exact arrival once
\(\delta<\delta_{\rm bin}(\boldsymbol\Theta,\psi,\lambda,w,\xi)\).
To define this threshold explicitly, write
\(\alpha_{\rm bin}=2(1-\xi)/(4\lambda D_{\rm tide}A_\psi)\);
require \(\varepsilon^4=\alpha_{\rm bin}\delta\),
\(\varepsilon<\varepsilon_{\rm bin}\), the all-ray threshold,
and \(\mathfrak c\alpha_{\rm bin}\varepsilon\leq\xi\).
Release that
same midpoint at every reached history. Both exact alternatives
remain compatible; safety makes each next action legal in both.
The response is a function of the action and fixed alternative
metrics, with no access to unrevealed private random bits.

Couple a protocol's seed across the two worlds. Its queries,
timestamps, finite histories and hence its countable transcript have
the same law. Its output $Z$ therefore has the same law. The triangle
inequality gives
\[
 \mathbb E\|Z-\mathcal E_+(0)\|_{\op}
 +\mathbb E\|Z-\mathcal E_-(0)\|_{\op}
 \ge2\lambda D_{\rm tide} {\varepsilon}{\psi}'''(0).
\]
At least one fixed world has expected loss at least half the right
side. This does not choose the world after observing the private seed.
After first sending $\delta\downarrow0$ for fixed ${\psi},\lambda,\xi$,
then removing the slacks and taking smooth Euler approximations,
the fourth power of the lower coefficient is
\[
 \frac{2}{4(5/24)}=\frac{12}{5}.
\]
The two-sense class and its all-direction enlargement thus both attain
$C_B$, matching Theorem~\ref{phy:upper}.

The simplex argument for A and C uses exactly the same coupling.
For unit simplex vectors $w_i$ with zero sum and every output $y$,
the average of $|{\varrho}w_i-y|$ is at least ${\varrho}$ by projection onto $w_i$.
For every seed law some fixed candidate has expected loss at least
that average. The alternatives are fixed before the seed, and the
common answer rule works after every history. This is the required
fixed-prior randomised lower argument; no a posteriori choice of
the physical world is assumed.

\begin{theorem}[One law in four exact-vacuum classes]\label{thm:physical-law}
Under the common experiment and the corresponding admission
conditions of Section~\ref{sec:experiment}, for each of the four
classes in Theorem~\ref{phy:upper},
\[
 \lim_{\delta\downarrow0}\frac{\mathcal R_{\rm all}(\mathfrak P,\delta)}{S}
 =\lim_{\delta\downarrow0}\frac{\mathcal R_{\rm pred}(\mathfrak P,\delta)}{S}
 =\left(\frac65\sigma\tau\right)^{1/4}.
\]
The equality sequences are, respectively, a one-sense binary Euler
family, a one-sense equilateral polarisation family, an opposite-sense
binary family, and an equilateral family of exact collisions.
\end{theorem}
\begin{proof}
\emph{Uses:} Theorem~\ref{phy:upper},
Lemmas~\ref{law:lem:rosen-admission},
\ref{law:lem:one-sense-range} and~\ref{col:all-ray},
Proposition~\ref{col:existence}, and the applicable
Hypothesis~\ref{ed:hyp:admission0}, \ref{ed:hyp:admissionA},
\ref{ed:hyp:admissionB} or~\ref{ed:hyp:admissionC}.
The upper is Theorem~\ref{phy:upper}. The matching exact lower
sequences are supplied by the one-sense construction, the present
binary construction and Section~\ref{sec:collision-complete}.
Each lower applies to all safe protocols, while each upper uses
finite predetermined catalogues. Taking infima over these nested
protocol classes gives both limits with the same value.
\end{proof}

\section{Equality in the limiting problems}
\label{ed:eq:section}

The statements in this section concern finite compatible limiting clouds.
They characterise supporting targets and, where stated, their central
histories or one-phase profiles. They do not assert uniqueness of the
exact spacetimes approaching a coefficient. Central equality does not
determine the splitting of a collision into incoming waves. No additional
small-noise threshold is used in this section.

\begin{lemma}[Equality in the scalar rule]\label{ed:eq:scalar}
Let $A_{\rm sc}>0$, $D_{\rm rec}>0$, and let
$f\in W^{4,\infty}_{\rm loc}(\mathbb R)$ satisfy
$\|f\|_\infty\le A_{\rm sc}$ and
$\|f^{(4)}\|_\infty\le D_{\rm rec}$. Define
\[
 \vartheta_{\rm sc}=
 \left(\frac{24A_{\rm sc}}{5D_{\rm rec}}\right)^{1/4},
 \qquad \Lambda_{\rm sc}=D_{\rm rec}\vartheta_{\rm sc}.
\]
If $f'''(0)=\Lambda_{\rm sc}$, then
\[
 f(s)=D_{\rm rec}\vartheta_{\rm sc}^{4}
            q_{\rm E}(s/\vartheta_{\rm sc})\qquad(s\in\mathbb R),
\]
where $q_{\rm E}$ is the odd Euler spline in
Theorem~\ref{law:thm:increment}. If $f'''(0)=-\Lambda_{\rm sc}$,
the right side has the opposite sign.
\end{lemma}
\noindent\textit{Uses:} Lemma~\ref{law:lem:scalar} and the Euler
spline in Theorem~\ref{law:thm:increment}.
\begin{proof}
At scale $\vartheta_{\rm sc}$ the discrete term in the scalar identity
is at most $(6/5)A_{\rm sc}\vartheta_{\rm sc}^{-3}
=\Lambda_{\rm sc}/4$ and the integral term is at most
$3D_{\rm rec}\vartheta_{\rm sc}/4=3\Lambda_{\rm sc}/4$.
Their sum is $\Lambda_{\rm sc}$. Equality therefore forces
\[
 0=\int_{\mathbb R}|\mathscr K(u)|
 \left[D_{\rm rec}-\operatorname{sgn}(\mathscr K(u))
                  f^{(4)}(\vartheta_{\rm sc}u)\right]du.
\]
The integrand is nonnegative. The kernel is nonzero almost everywhere,
since its countably many open pieces are nonzero polynomials. Hence
$f^{(4)}(\vartheta_{\rm sc}u)
=D_{\rm rec}\operatorname{sgn}(\mathscr K(u))$ almost everywhere.
The explicit signs give
$q_{\rm E}^{(4)}(u)=\operatorname{sgn}(\mathscr K(u))$: both are
$-1$ on $(0,2)$ and change sign under translation by two and reflection.
Subtracting the displayed Euler function from $f$ gives a distribution
with fourth derivative zero, hence a polynomial of degree at most
three. Boundedness makes it constant. The Euler function attains both
$A_{\rm sc}$ and $-A_{\rm sc}$, so the bound on $f$ makes the constant
zero. Apply the positive case to $-f$ for the last assertion.
\end{proof}

\begin{theorem}[Supporting equality cloud for the compatible-increment law]
\label{ed:eq:simplex}
Assume the relative-history hypotheses of
Theorem~\ref{law:thm:increment} in dimension $d_{\rm alg}\ge1$, with
increment allowance $\sigma>0$ and individual Lipschitz allowance
$D_{\rm rec}>0$. Denote the histories by $\mathsf e_i$ and the bounded
relative primitives by $\Phi_i$. Put
\[
 J_{d_{\rm alg}}=\sqrt{\frac{2d_{\rm alg}}{d_{\rm alg}+1}},
 \quad
 \vartheta_*=
 \left(\frac{6\sigma J_{d_{\rm alg}}}{5D_{\rm rec}}\right)^{1/4},
 \quad \Lambda_*=D_{\rm rec}\vartheta_*.
\]
If $\operatorname{rad}\{\mathsf e_i(0)\}=\Lambda_*$, there are
$d_{\rm alg}+1$ indices $\iota_0,\ldots,\iota_{d_{\rm alg}}$,
a vector $z_*$, and unit vectors $w_0,\ldots,w_{d_{\rm alg}}$ such that
\[
 w_j\cdot w_k=-1/d_{\rm alg}\quad(j\ne k),\qquad
 \sum_jw_j=0,
\]
and
\begin{equation}\label{ed:eq:central-simplex}
 \mathsf e_{\iota_j}(s)
   =z_*+\Lambda_*q_{\rm E}'''(s/\vartheta_*)w_j
 \qquad(s\in\mathbb R).
\end{equation}
These targets support the full radius. Conversely, under the same
hypotheses, the presence of these histories implies equality.

In the original formulation, writing the functions as $\Psi_i$, the
corresponding supporting members satisfy
\begin{equation}\label{ed:eq:primitive-simplex}
 \Psi_{\iota_j}(s)=\mathfrak p(s)+
 D_{\rm rec}\vartheta_*^4q_{\rm E}(s/\vartheta_*)w_j+z_j,
\end{equation}
where $\mathfrak p$ is one common vector polynomial of degree at most
three and $z_j$ are constant vectors. Non-supporting members are not
classified by this assertion.
\end{theorem}
\noindent\textit{Uses:} Theorem~\ref{law:thm:increment}, its exact
measured/bias decomposition, Lemma~\ref{law:lem:jung}, and the kernel
sign property in Lemma~\ref{ed:eq:scalar}.
\begin{proof}
Use the decomposition in Theorem~\ref{law:thm:increment} at
$\vartheta_*$. With the cardinal weights $\omega_j$ and nodes $\xi_j$
of Lemma~\ref{law:lem:scalar}, put
\[
 \mathsf n_i=\vartheta_*^{-3}
                \sum_j\omega_j\Phi_i(\vartheta_*\xi_j),\qquad
 \mathsf b_i=\vartheta_*\int_{\mathbb R}
                 \mathscr K(u)\mathsf e_i'(\vartheta_*u)\,du.
\]
Then
\[
 \mathsf e_i(0)=\mathsf e_1(0)-\mathsf b_1+\mathsf n_i+\mathsf b_i,
 \quad
 \operatorname{diam}\{\mathsf n_i\}
 \le\frac{\Lambda_*}{2J_{d_{\rm alg}}},
 \quad |\mathsf b_i|\le\frac{3\Lambda_*}{4}.
\]
Let $o_*$ be a smallest-ball centre for the measured points. Its radius
is at most $\Lambda_*/4$. Thus
$z_*=\mathsf e_1(0)-\mathsf b_1+o_*$ is a centre of a target ball
of radius $\Lambda_*$. Equality of the target radius makes this ball
minimal and the measured radius exactly $\Lambda_*/4$.

For each contact write
$\mathsf e_i(0)-z_*=\Lambda_*w_i$, $|w_i|=1$.
Equality in the triangle inequality and in both component bounds gives
\begin{equation}\label{ed:eq:aligned-contact}
 \mathsf n_i-o_*=(\Lambda_*/4)w_i,\qquad
 \mathsf b_i=(3\Lambda_*/4)w_i.
\end{equation}
The contact directions contain zero in their convex hull. Otherwise
there is a unit vector $u_{\rm sep}$ and $\eta_{\rm sep}>0$ with
$u_{\rm sep}\cdot w_i\ge\eta_{\rm sep}$ for every contact.
Let $\Delta_{\rm gap}>0$ be the smallest non-contact distance gap,
or $+\infty$ if every point is a contact. For
$0<\epsilon_{\rm ctr}<\min\{\Lambda_*\eta_{\rm sep},
\Delta_{\rm gap}/2\}$, the centre $z_*+\epsilon_{\rm ctr}u_{\rm sep}$
strictly decreases every contact distance, since its squared contact
distances are at most
$\Lambda_*^2-2\epsilon_{\rm ctr}\Lambda_*\eta_{\rm sep}
+\epsilon_{\rm ctr}^2<\Lambda_*^2$.
Every non-contact remains inside by the triangle inequality.
That contradicts minimality. Choose $k\le d_{\rm alg}+1$ supporting
contacts with positive weights $\alpha_j$, where
$\sum_j\alpha_j=1$ and $\sum_j\alpha_jw_j=0$.

The measured diameter and \eqref{ed:eq:aligned-contact} give
$w_j\cdot w_k\ge-1/d_{\rm alg}$ for distinct contacts. Consequently
\[
 \begin{split}
 0=\left|\sum_j\alpha_jw_j\right|^2
 &\ge\frac{d_{\rm alg}+1}{d_{\rm alg}}\sum_j\alpha_j^2
                  -\frac1{d_{\rm alg}}\\
 &\ge\frac1{d_{\rm alg}}
             \left(\frac{d_{\rm alg}+1}{k}-1\right)\ge0.
 \end{split}
\]
Every inequality is an equality. Thus $k=d_{\rm alg}+1$,
$\alpha_j=1/(d_{\rm alg}+1)$, and all distinct scalar products are
$-1/d_{\rm alg}$. The selected targets form the stated regular
simplex and alone have radius $\Lambda_*$.

For each selected contact, equality of its bias projection gives
\[
 0=\vartheta_*\int_{\mathbb R}|\mathscr K(u)|
 \left[D_{\rm rec}-\operatorname{sgn}(\mathscr K(u))
             w_j\cdot\mathsf e_{\iota_j}'(\vartheta_*u)\right]du.
\]
The individual cap and nonvanishing of the kernel force
$w_j\cdot\mathsf e_{\iota_j}'(\vartheta_*u)
=D_{\rm rec}\operatorname{sgn}(\mathscr K(u))$ almost everywhere.
Equality with the full Euclidean norm cap then forces
$\mathsf e_{\iota_j}'(\vartheta_*u)
=D_{\rm rec}\operatorname{sgn}(\mathscr K(u))w_j$.
Integrating, using $q_{\rm E}'''(0)=1$ and the contact values at zero,
proves \eqref{ed:eq:central-simplex}. Lipschitz continuity upgrades
the integrated equality to every real $s$.

Conversely those targets have radius $\Lambda_*$; the original upper
theorem supplies the other inequality. For the original formulation,
integrate the third-derivative equality three times. The remainders
are cubic polynomials with a common cubic coefficient. The increment
condition bounds every difference of two remainders after subtraction
of the bounded Euler terms. A bounded polynomial on the whole line
is constant, so their linear and quadratic coefficients agree.
This proves \eqref{ed:eq:primitive-simplex}.
\end{proof}

\begin{corollary}[Central equality in rows one, A and C]
\label{ed:eq:three-rows}
Consider a finite limiting cloud under the hypotheses of
Proposition~\ref{law:prop:one-sense} on a fixed polarisation line,
that proposition on the full polarisation plane, or
Proposition~\ref{law:prop:C}, respectively. Use the projected even
central histories supplied by those reductions, with individual
Lipschitz cap one. If the target radius is respectively $C_0$, $C_A$
or $C_C$, a supporting pair or triple satisfies
\[
 \mathsf e_{\iota_j}(s)=z_*+
       C_\star q_{\rm E}'''(s/C_\star)w_j.
\]
For row one, $w_0=1,w_1=-1$ and $C_\star=C_0$.
For A, the $w_j$ form an equilateral triple of unit planar vectors
and $C_\star=C_A$. For C, the same geometry holds with $C_\star=C_C$.
\end{corollary}
\noindent\textit{Uses:} Theorem~\ref{ed:eq:simplex},
Propositions~\ref{law:prop:one-sense} and~\ref{law:prop:C}, and their
contractive identification of the polarisation line or plane.
\begin{proof}
The three reductions give respectively
$(d_{\rm alg},\sigma,D_{\rm rec})=(1,1,1),(2,1,1),(2,2,1)$.
The corresponding $\vartheta_*=\Lambda_*$ are $C_0,C_A,C_C$.
Apply Theorem~\ref{ed:eq:simplex}. The isometric embedding of the
polarisation plane and its contractive projection make its Euclidean
radius equal to the radius for arbitrary symmetric matrix outputs.
For C, this central equality does not determine the two incoming
profiles separately.
\end{proof}

\begin{theorem}[Antipodal rigidity at the plane coefficient]
\label{ed:eq:antipodal}
Let a finite compatible limiting plane cloud satisfy the distinct-
direction alternative of Proposition~\ref{law:prop:B}. Its target
representatives are $V_i=-\mathsf A_i''(0)/2$, its bounded locally
$C^{2,1}$ profiles satisfy $\operatorname{tr}\mathsf A_i''=0$ and have
individually $1$-Lipschitz tides $-\mathsf A_i''/2$, and every row of
\[
 k_{ij}(t,X)=
 \mathsf A_i(t-p_i\cdot X)-\mathsf A_j(t-p_j\cdot X)+\mathsf Z_{ij}
\]
is bounded by two in absolute value, where $\mathsf Z_{ij}$ is constant.
Suppose their target radius is $C_B$. Call a member active if
$\|V_i\|_{\rm op}=C_B$ in these representatives. The active directions
form exactly one antipodal pair $\{p,-p\}$. After subtraction of
constant matrices, every active profile has the form
\begin{equation}\label{ed:eq:active-profile}
 \mathsf A_i(s)=-2\Psi_B'(s)\mathsf H_i,\qquad
 \Psi_B(s)=C_B^4q_{\rm E}(s/C_B),
\end{equation}
where $\mathsf H_ip_i=0$ and $\mathsf H_i$ has eigenvalues $1,-1,0$.
Two active members with the same direction satisfy
$\|\mathsf H_i-\mathsf H_j\|_{\rm op}\le1$.
\end{theorem}
\noindent\textit{Uses:} Propositions~\ref{law:prop:one-sense}
and~\ref{law:prop:B}, Lemmas~\ref{law:lem:onephase},
\ref{law:lem:phase-separation} and~\ref{ed:eq:scalar}, and the spectral
norm of a transverse trace-free block.
\begin{proof}
Proposition~\ref{law:prop:B} gives $\|V_i\|_{\rm op}\le C_B$.
Zero is therefore a centre of a radius-$C_B$ ball, and the assumed
radius makes it minimising. The active sublist has radius $C_B$.
Indeed, if a centre $Z$ placed every active point at distance strictly
less than $C_B$, then $Z\ne0$. Let $\Delta_{\rm act}>0$ be the smallest
active improvement at $Z$, and let $\Delta_{\rm inact}>0$ be the
smallest inactive gap at zero, or $+\infty$ if there are no inactive
members. For
$0<\epsilon_{\rm mix}<\min\{1,\Delta_{\rm inact}/(2\|Z\|_{\rm op})\}$,
convexity gives active distances at $\epsilon_{\rm mix}Z$ at most
$C_B-\epsilon_{\rm mix}\Delta_{\rm act}$, and the triangle inequality
gives inactive distances at most $C_B-\Delta_{\rm inact}/2$.
The full radius would improve. The active sublist cannot have only one direction:
Proposition~\ref{law:prop:one-sense} would bound its radius by
$C_A<C_B$.

Fix an active member and a member with another direction.
Lemma~\ref{law:lem:phase-separation} supplies a constant matrix whose
subtraction from its profile leaves a one-phase field with row bound
two. Call the centred profile $\widehat{\mathsf A}_i$.
Lemma~\ref{law:lem:onephase} gives
$\widehat{\mathsf A}_ip_i=0$ and bounds the oscillation of every
transverse scalar primitive of $-\widehat{\mathsf A}_i/2$ by one.
Its trace is affine by the vacuum trace condition and constant by
boundedness. The sum of two bounded transverse primitives is a
primitive of this trace, so the trace constant is zero. Thus the
centred profile is transverse and trace-free.

The target $V_i$ has eigenvalues $C_B,-C_B,0$. Choose a transverse
unit eigenvector $v_i$ for $C_B$. Subtract the midrange from a
primitive of $-v_i^T\widehat{\mathsf A}_iv_i/2$ to obtain
\[
 \|f_i\|_\infty\le\tfrac12,\qquad
 \|f_i^{(4)}\|_\infty\le1,\qquad f_i'''(0)=C_B.
\]
Lemma~\ref{ed:eq:scalar} with $A_{\rm sc}=1/2$ and $D_{\rm rec}=1$
gives $f_i=\Psi_B$. In a transverse orthonormal basis beginning with
$v_i$, write
\[
 -\tfrac12\widehat{\mathsf A}_i''(s)
 =\begin{pmatrix}
   \Psi_B'''(s)&\zeta_i(s)\\
   \zeta_i(s)&-\Psi_B'''(s)
  \end{pmatrix}.
\]
Its derivative has norm
$\sqrt{|\Psi_B^{(4)}|^2+|\zeta_i'|^2}\le1$ almost everywhere.
Since $|\Psi_B^{(4)}|=1$ almost everywhere, $\zeta_i'=0$ almost
everywhere. The off-diagonal profile entry is therefore a polynomial
of degree at most two. Boundedness makes it constant. Its primitive
is bounded, by polarisation of the bounded transverse scalar
primitives, so the constant is zero. The two diagonal profile entries
are $-2\Psi_B'$ and $2\Psi_B'$, proving
\eqref{ed:eq:active-profile}.

For a pair of active members, the constant remaining in the pair field
after these subtractions is zero. Both profiles in
\eqref{ed:eq:active-profile} have zero average in the starting time:
$\Psi_B'$ is periodic with zero mean. Averaging a fixed row over that
time leaves $L\nu^T\mathsf Z\nu/2$. Its bound by two for every finite
$L>0$ and every unit $\nu$ forces $\mathsf Z=0$.
For equal directions, the primitive of the pair field is
$\Psi_B(\mathsf H_i-\mathsf H_j)$ up to a constant. Its scalar
oscillation in every transverse direction is at most one by
Lemma~\ref{law:lem:onephase}. Since
$\operatorname{osc}\Psi_B=1$, taking a transverse eigenvector of
$\mathsf H_i-\mathsf H_j$ proves the same-direction bound.

Now take distinct active directions $p_i,p_j$. Away from their poles
define, for unit $\nu$,
\[
 \mathfrak a_i(\nu)=
   \frac{\nu^T\mathsf H_i\nu}{1-(p_i\cdot\nu)^2},\qquad
 \mathfrak a_j(\nu)=
   \frac{\nu^T\mathsf H_j\nu}{1-(p_j\cdot\nu)^2}.
\]
The starting phases can be chosen independently, because the linear
map $(t,X)\mapsto(t-p_i\cdot X,t-p_j\cdot X)$ has rank two.
Direct integration of the pair field gives
\[
 \mathscr L_{\mathfrak q}k_{ij}
 =-(1+p_i\cdot\nu)\mathfrak a_i(\nu)\,\Delta_i\Psi_B
  +(1+p_j\cdot\nu)\mathfrak a_j(\nu)\,\Delta_j\Psi_B,
\]
where the two increments have gaps
$L(1-p_i\cdot\nu)$ and $L(1-p_j\cdot\nu)$.

First suppose
$\alpha=(1-p_j\cdot\nu)/(1-p_i\cdot\nu)$ is irrational.
Take lengths with first gap $2C_B+4C_Bk$, $k\ge0$.
The second gaps are dense modulo $4C_B$. The needed elementary
irrational-rotation fact follows as follows. The closure of the
integer multiples of an irrational angle is an infinite closed
subgroup of the circle. Pigeonhole approximation supplies arbitrarily
small nonzero angles in this subgroup; their multiples approximate
every circle point, so the closure is the circle. Positive multiples
have the same closure, since positive returns to zero give negative
multiples as limits. Adding a fixed angle preserves the conclusion.
Thus a sequence of the selected lengths has second gap tending to
$2C_B$ modulo $4C_B$.

At gap $2C_B$, an increment of $\Psi_B$ can be $1$ or $-1$ according
to its starting phase. Independence of the two starting phases makes
the two row contributions have the same sign and full magnitudes.
The all-row bound, followed by the selected sequence of lengths, gives
\begin{equation}\label{ed:eq:angular-budget}
 (1+p_i\cdot\nu)|\mathfrak a_i(\nu)|
 +(1+p_j\cdot\nu)|\mathfrak a_j(\nu)|\le2.
\end{equation}
Irrational-ratio directions are dense off the poles. A fixed ratio
restricts $\nu$ to a proper affine section of the sphere, so the
continuous ratio is nonconstant on every open connected spherical
patch. Its image contains an interval and hence an irrational number.
Continuity extends \eqref{ed:eq:angular-budget} to every direction
off the poles.

Suppose $p_j\ne-p_i$. Approach $p_i$ along either of the two great
circles tangent to the orthogonal transverse eigenaxes of
$\mathsf H_i$:
$\nu(\theta)=\cos\theta\,p_i+\sin\theta\,v$.
On each circle $|\mathfrak a_i(\nu)|=1$, so the first term in
\eqref{ed:eq:angular-budget} is $1+\cos\theta$.
Since $p_j\ne\pm p_i$, the denominator $1-p_j\cdot\nu$ stays positive
near zero. The second term consequently yields
\[
 |\nu(\theta)^T\mathsf H_j\nu(\theta)|
 \le(1-p_j\cdot\nu(\theta))(1-\cos\theta)=O(\theta^2).
\]
Its value and first derivative at zero vanish. Thus
$p_i^T\mathsf H_jp_i=0$ and
$v^T\mathsf H_jp_i=0$ for both transverse eigenaxes $v$.
These three vectors form a basis, giving $\mathsf H_jp_i=0$.
The kernel of $\mathsf H_j$ is exactly the line through $p_j$;
therefore $p_i$ is parallel to $p_j$, a contradiction.
Every pair of distinct active directions is antipodal. There are at
least two distinct active directions, as already proved, so their
set is exactly one antipodal pair.
\end{proof}

\section{One fixed class with no limit}\label{sec:no-limit}
The fixed-prior equality for B requires admission of its
counterpropagating families. The following construction concerns
subclasses with those inclusions. Fix the axis \(e=e_3\), and
retain all controlled Rosen planes in its two senses.
Use \(D_{\rm tide}=1\), unit outer spatial ball,
\(t_{\rm init}=-4\), outer time interval \([-9/2,1/2]\),
prefix \(I_{\rm pre}=(-17/4,-13/4)\), central interval
\(I_{\rm tide}=[-1/4,1/4]\), ellipticity constants
\(99/100,101/100\), and \(M_1=M_2=M_3=12\).
For definiteness, take
\[
 \mathcal T_{\rm der}=[-65/16,5/16]\times\overline B_{1/2},
 \quad
 \mathcal T_{\rm pil}=[-33/8,11/32]\times\overline B_{5/8},
 \quad
 \mathcal T_{\rm obs}=[-17/4,3/8]\times\overline B_{3/4}.
\]
The interior margin may be \(1/64\), the horizon \(T_{\max}=5\),
and the duration comparison constants
\(c_-=9/10\), \(c_+=11/10\).
Fix the positive local causal length below the uniform shooting
threshold of Lemma~\ref{ed:lem:pilot-expansion} for these
ellipticity, derivative and interior-margin constants.
Decrease it, if needed, until the travel-time error divided
by link length is below \(1/100\); then the square-root
ellipticity bounds imply the stated \(c_-,c_+\).
All actual phases lie in \([-7,7]\). For each fixed compact
Euler profile and each fixed slack, the construction lemmas
admit every width below a positive threshold depending on these
fixed controls, that profile and that slack.
No sign or polarisation is supplied to the estimator.
In this section
\(\mathcal R_\bullet\) means either
\(\mathcal R_{\rm all}\) or \(\mathcal R_{\rm pred}\),
with \(\bullet\in\{\mathrm{all},\mathrm{pred}\}\).

\begin{theorem}[A fixed class without a limit]\label{ed:thm:no-limit}
There is a fixed class \(\mathfrak P_{\rm osc}\subset\mathfrak P_{\rm ax}(e_3)\)
containing these planes for which, for each of the two risks,
\[
 \liminf_{\delta\downarrow0}
 \mathcal R_\bullet(\mathfrak P_{\rm osc},\delta)/S=(12/5)^{1/4},
 \qquad
 \limsup_{\delta\downarrow0}
 \mathcal R_\bullet(\mathfrak P_{\rm osc},\delta)/S
      =(24/(5\sqrt3))^{1/4}.
\]
\end{theorem}
\begin{proof}
\emph{Uses:} Lemmas~\ref{ed:lem:pilot-accuracy},
\ref{ed:lem:finite-decoder}, \ref{ed:lem:seven-support},
\ref{ed:lem:staircase} and~\ref{ed:lem:upper-closure},
Propositions~\ref{ed:prop:upperB}, \ref{ed:prop:upperC}
and~\ref{col:existence}, Lemma~\ref{col:all-ray}, and
Theorem~\ref{thm:physical-law}.

\paragraph{Separation from every retained plane.}
For either choice of sign, the distributional identity
\((\partial_t\pm\partial_z)\gamma=0\) defines a closed subset
of the continuous matrix fields on the pilot cylinder. To see
closedness, multiply by any compactly supported test function,
integrate by parts, and pass to a uniform limit; the identity
persists. The union of these two closed sets is therefore
closed and contains every retained plane, including flat space.

For each collision profile choose a number \(s_\psi\) with
\(\psi''(s_\psi)\ne0\). At \(z=0\), \(t=\varepsilon s_\psi\),
either phase derivative of the leading metric has norm
\[
 2\lambda D_{\rm tide}\varepsilon^2|\psi''(s_\psi)|.
\]
The differentiated remainder in \eqref{col:metric-remainder}
has norm at most \(\mathfrak c_\psi\varepsilon^4\).
Taking
\[
 \varepsilon^2<
   \lambda D_{\rm tide}|\psi''(s_\psi)|/\mathfrak c_\psi
\]
and \(\varepsilon|s_\psi|<1/8\) makes both distributional
identities fail at an interior point of the pilot cylinder.
Every added collision is thus at positive uniform distance
from the closed union, and hence from the entire retained
plane class. This distance need not have a uniform lower
bound as the pulse widths tend to zero.

\paragraph{A single diagonal choice of the class.}
At stage \(j\), choose a smooth Euler profile and slacks whose
collision lower coefficient is within \(1/(2j)\) of \(C_C\).
The collision construction then supplies, for arbitrarily small
noise \(\delta_{{\rm col},j}>0\), a finite triple whose
normalised exact lower bound is at least \(C_C-1/j\).
Choose its width below the admission, all-ray and separation
thresholds just stated. All constants at this step depend
only on the fixed controls, that stage's profile and slacks,
and the finitely many earlier stages.

Let \(d_{{\rm sep},j}>0\) be the minimum distance from the
finitely many additions through stage \(j\) to the closed
union of plane identities. Let \(d_{{\rm old},j}>0\) be
the minimum of their nonzero pairwise distances on the pilot
cylinder; if there is no such pair, set
\(d_{{\rm old},j}=1\). By
Lemma~\ref{ed:lem:pilot-accuracy}, a retained compatible set
has uniform metric diameter at most
\(\mathfrak c_{\rm diam}h^3\), with a constant fixed by the
controls and a bounded inflation of the timestamp tolerance.
Choose
\(\delta_{{\rm quiet},j}<\delta_{{\rm col},j}/2\)
below the pilot threshold so that
\[
 \mathfrak c_{\rm diam}h(\delta_{{\rm quiet},j})^3
 <\min\{d_{{\rm sep},j}/3,d_{{\rm old},j}/3\}.
\]
At every later stage \(k>j\) require
\(\delta_{{\rm col},k}<\delta_{{\rm quiet},k-1}/2\)
and, for each previous \(j\), impose
\[
 \|\gamma-I_3\|_{C^0(\mathcal T_{\rm pil})}
 <\min\left\{
       d_{{\rm sep},j}/3,\,
       D_{\rm tide}h(\delta_{{\rm quiet},j})^3/j
       \right\}.
\]
There are only finitely many such requirements when stage
\(k\) is chosen. Proposition~\ref{col:existence} gives
\(\gamma\to I_3\) in \(C^0\), so decreasing that stage's
noise meets all of them while retaining its lower bound.
The class \(\mathfrak P_{\rm osc}\) is now fixed as the union
of the plane class and all these triples. It is not changed
when a later experiment chooses its noise.

\paragraph{The upper bound on the quiet subsequence.}
Write \(h_j=h(\delta_{{\rm quiet},j})\).
A retained compatible set at that noise which contains an
addition from stages \(1,\ldots,j\) cannot contain a plane:
their distance is at least \(d_{{\rm sep},j}\).
It cannot contain a later addition either, since the latter's
distance from flat space is below \(d_{{\rm sep},j}/3\),
whereas the earlier addition's distance from flat space is
at least \(d_{{\rm sep},j}\). Nor can it contain two unequal
earlier restrictions. Each conclusion contradicts the
displayed pilot diameter. Identical restrictions on the pilot
cylinder have identical derivatives near the central clock
and the same calibrated frame along that clock, hence
identical targets. Such a compatible set has target radius zero.

Every other compatible set consists of planes and later
additions satisfying
\(\|\gamma-I_3\|_\infty\leq D_{\rm tide}h_j^3/j\).
Replace only the later additions by flat space for the
following limiting argument. Interior interpolation with
the fixed third-derivative bound gives
\[
 \|\partial(\gamma-I_3)\|_\infty
       \leq\mathfrak c h_j^2j^{-2/3},\qquad
 \|\partial^2(\gamma-I_3)\|_\infty
       \leq\mathfrak c h_jj^{-1/3}
\]
on each fixed inner cylinder. These are the interpolation
bounds used in Lemma~\ref{ed:lem:selected-reference};
the fixed interior margin absorbs the lower-order endpoint
terms. The parallel-frame comparison of
Lemma~\ref{ed:lem:frame-comparison} gives a frame difference
of order \(h_j^2j^{-2/3}\), since the common prefix frame is
the identity. The exact target formula
\eqref{up:target} therefore changes each target by
\(O(h_jj^{-1/3})=o(S_j)\), where
\(S_j=D_{\rm tide}h_j\). After physical rescaling the
metric replacement changes local \(C^2\) norms by
\(O(j^{-1/3})\), hence by \(o(1)\).

For completeness, suppose the finite-catalogue upper
coefficient on this subsequence exceeded \(C_B\) by some
fixed \(\eta>0\). Lemma~\ref{ed:lem:seven-support} would
supply at most seven retained models at each of a subsequence
of quiet levels whose target radius still exceeded
\((C_B+\eta/2)S_j\); the finite net errors can be chosen
\(o(S_j)\) by Lemma~\ref{ed:lem:finite-decoder}.
The preceding replacements alter those radii by \(o(S_j)\).
Lemma~\ref{ed:lem:staircase} passes every fixed finite row
to the limit. Its constraints are unchanged, because the
scaled fields and their replacements differ by \(o(1)\).
The resulting list contains only the two fixed plane senses
and flat profiles. If all nonconstant profiles have one
sense, the one-phase part of
Proposition~\ref{ed:prop:upperB} bounds its radius by \(C_B\).
If both senses remain, the distinct-direction part of that
proposition applies: the independent phase variables give
the individual second-derivative cap by its mixed-partial
argument, and its complete row bound again gives radius at
most \(C_B\). These are statements about the limiting rows;
no additional physical query has been introduced.
This contradicts the retained radius
\(C_B+\eta/2\). The finite-catalogue upper risk therefore
satisfies
\[
 \limsup_{j\to\infty}
   \frac{\mathcal R_{\rm pred}
     (\mathfrak P_{\rm osc},\delta_{{\rm quiet},j})}
        {D_{\rm tide}h_j}
 \leq C_B .
\]

\paragraph{Both endpoints.}
The contained opposite-sense plane families give the
liminf lower bound \(C_B\) for every safe protocol by
Theorem~\ref{thm:physical-law}. The quiet upper bound proves
equality at the liminf, since
\(\mathcal R_{\rm all}\leq\mathcal R_{\rm pred}\).
The uniform upper bound \(C_C\) is
Proposition~\ref{ed:prop:upperC}.
At the collision levels the inserted triples give a lower
bound \(C_C-1/j\) for every safe protocol. This proves
equality at the limsup for both risks.
\end{proof}
This example evaluates both endpoints for this one fixed union. It does
not assert nonconvergence for the full controlled ball, for every
subclass, or for a different union containing all rotated planes.

\section{What the limit does and does not buy}
\label{sec:interpretation}

The lower alternatives are actual members of one fixed prior before
the protocol's private seed is drawn. A single response policy preserves
them after every reached history. The upper uses a finite predetermined
catalogue. The matching bounds prove that adaptation, private
randomisation and countably many records cannot improve the leading
worst-case coefficient. They do not assign equal costs to these methods
at a fixed positive noise level or provide an efficient catalogue.

\paragraph{The record-complexity question.}
For the relevant row put
\(C_\star\in\{C_0,C_A,C_B,C_C\}\).
For each \(\eta_{\rm excess}>0\), Lemma~\ref{ed:lem:upper-closure}
gives a finite catalogue at each noise below a threshold
\(\delta_\star(\boldsymbol\Theta,\eta_{\rm excess},\text{class})\),
with error at most
\((C_\star+\eta_{\rm excess})D_{\rm tide}^{3/4}\delta^{1/4}\).
It does not bound the smallest
number of records in terms of $\eta_{\rm excess}$, $\delta$ and the fixed
geometric controls. The COLT linear-query paper makes the rate of
approach a principal contribution. Its adaptive deterministic model
does not provide a quantitative physical pilot, catalogue or collision
transfer \cite{FilmusMoranNesterova2026}. That record-count question
is open here.

\paragraph{An example in SI units.}
Express $\mathcal E$ as an acceleration gradient in $\mathrm{s}^{-2}$
and $D_{\rm tide}$ in $\mathrm{s}^{-3}$. For the illustrative allowances
\[
 D_{\rm tide}=10^{-9}\ \mathrm{s}^{-3},\qquad
 \delta=10^{-15}\ \mathrm{s},
\]
the common factor is
$D_{\rm tide}^{3/4}\delta^{1/4}=3.1622776602\times10^{-11}\ \mathrm{s}^{-2}$.
For B the leading minimax error is
\[
 C_BD_{\rm tide}^{3/4}\delta^{1/4}
 =3.9359793425\ldots\times10^{-11}\ \mathrm{s}^{-2}.
\]
Over one metre this corresponds to a relative-acceleration uncertainty
of $3.9359793425\ldots\times10^{-11}\ \mathrm{m\,s}^{-2}$.
This illustrates the asymptotic formula; it is not a finite-noise
guarantee for an apparatus. The recovery scale is about $31.6$ ms.
The tube must admit the catalogue at the noise level in question.
Restoring light speed converts one light-second to $299\,792\,458$
metres and adds no factor when the tide is an acceleration gradient.

In words, a clock error 10,000 times smaller buys a tide error only
10 times smaller when the derivative allowance and experiment stay
fixed. Halving the leading tide error requires a sixteenfold reduction
in timestamp error.

\clearpage
\section{The remaining general-vacuum problem}\label{sec:general}

Removing the one-phase and common-axis restrictions permits compatible
differences varying in more than one spatial direction. The four-case
law does not evaluate that larger radius. The sharp coefficient for
general vacuum spacetimes under the same fixed physical prior remains
open.

Two matching steps are required. First, a complete frozen compatible
cloud, or sequence of clouds, must attain the value of a complete global
upper certificate for the observation problem. Second, the passage to
the physical problem must provide an upper comparison over attainable
background frames and an admitted sequence for the original fixed prior
whose lower values approach the same envelope. The four restricted
cases do not supply this general matching argument.

\section{Computational checks}\label{sec:verification}

The accompanying Python scripts \texttt{constants\_producer.py} and
\texttt{collision\_cas.py} reproduce the exact scalar identities and
four coefficients, rational decimal enclosures, and the Ricci and
geodesic identities obtained directly from the collision metric.
Their inputs, expected outputs and run instructions accompany the
manuscript. These algebraic checks support the displayed calculations;
continuation, all-ray uniformity and the limiting quantifiers are
proved in the text.

\section*{Acknowledgements}
Generative AI tools assisted with mathematical development,
computational checks and preparation of the manuscript. The author
takes full responsibility for its contents.

\appendix
\section{Dependency register}\label{app:dependencies}
The register covers every numbered definition, hypothesis, example,
lemma, proposition, theorem, corollary and remark. Equation numbers
identify formulas within these arguments. Page numbers refer to this
version. ``PROVED HERE'' means that a proof is supplied in this paper;
for a definition it means the object is specified here. An admission
hypothesis is an explicit assumption for a smaller prior: its full-class
verification is provided by the listed construction and the concrete
example, and is not asserted for arbitrary subclasses. ``CLASSICAL''
identifies an attributed result, even where its short proof is reproduced.
``OPEN'' would identify a surviving missing implication. The open
record-complexity question and general-vacuum matching problem are
discussed separately and are not premises of the four sharp laws.

\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.17\linewidth}>{\raggedright\arraybackslash}p{.49\linewidth}>{\raggedright\arraybackslash}p{.05\linewidth}>{\raggedright\arraybackslash}p{.21\linewidth}@{}}
\toprule Statement & Immediate inputs & Page & Status\\\midrule\endhead
Theorem~\ref{law:thm:increment} & \ref{law:lem:scalar}, \ref{law:lem:jung} & \pageref{law:thm:increment} & PROVED HERE\\
Lemma~\ref{law:lem:scalar} & Displayed cardinal kernel and integration by parts; classical recovery formula \cite{Domar1968}. & \pageref{law:lem:scalar} & CLASSICAL\\
Lemma~\ref{law:lem:jung} & Separation and the convex-weight argument in its proof; Jung \cite{Jung1901}. & \pageref{law:lem:jung} & CLASSICAL\\
Corollary~\ref{law:cor:query} & \ref{law:thm:increment}, \ref{law:lem:jung} & \pageref{law:cor:query} & PROVED HERE\\
Definition~\ref{ed:def:row} & Definition of the frozen field, observation and compatibility. & \pageref{ed:def:row} & PROVED HERE\\
Definition~\ref{ed:def:polarisation} & Displayed transverse matrices and Euclidean coordinates. & \pageref{ed:def:polarisation} & PROVED HERE\\
Lemma~\ref{ed:lem:ambient-radius} & \ref{ed:def:polarisation} & \pageref{ed:lem:ambient-radius} & PROVED HERE\\
Lemma~\ref{law:lem:onephase} & \ref{ed:def:row}, \ref{ed:lem:ambient-radius}, \ref{law:lem:scalar} & \pageref{law:lem:onephase} & PROVED HERE\\
Proposition~\ref{law:prop:one-sense} & \ref{law:lem:onephase}, \ref{law:thm:increment}, \ref{ed:lem:ambient-radius} & \pageref{law:prop:one-sense} & PROVED HERE\\
Lemma~\ref{law:lem:phase-separation} & \ref{ed:def:row} & \pageref{law:lem:phase-separation} & PROVED HERE\\
Proposition~\ref{law:prop:B} & \ref{law:prop:one-sense}, \ref{law:lem:phase-separation}, \ref{law:lem:onephase} & \pageref{law:prop:B} & PROVED HERE\\
Definition~\ref{ed:def:linear-vacuum} & Displayed linear differential system; its physical derivation is Lemma~\ref{ed:lem:linearised-vacuum}. & \pageref{ed:def:linear-vacuum} & PROVED HERE\\
Proposition~\ref{law:prop:C} & \ref{ed:def:linear-vacuum}, \ref{ed:lem:ambient-radius}, \ref{law:thm:increment}, \ref{ed:def:row} & \pageref{law:prop:C} & PROVED HERE\\
Remark~\ref{law:rem:factors} & Propositions~\ref{law:prop:one-sense}, \ref{law:prop:B}, \ref{law:prop:C} and the displayed complete frozen examples. & \pageref{law:rem:factors} & PROVED HERE\\
Definition~\ref{ed:def:tube} & Fixed domains, nested cylinders and positive margins. & \pageref{ed:def:tube} & PROVED HERE\\
Definition~\ref{ed:def:calibration} & \ref{ed:def:tube} & \pageref{ed:def:calibration} & PROVED HERE\\
Definition~\ref{ed:def:target} & \ref{ed:def:tube}, \ref{ed:def:calibration} & \pageref{ed:def:target} & PROVED HERE\\
Definition~\ref{ed:def:prior} & Definitions~\ref{ed:def:tube}--\ref{ed:def:target}; fixed geometric controls. Query controls are in \ref{ed:def:legal}. & \pageref{ed:def:prior} & PROVED HERE\\
Lemma~\ref{ed:lem:preparation-layout} & \ref{ed:def:tube}, \ref{ed:def:calibration} & \pageref{ed:lem:preparation-layout} & PROVED HERE\\
Definition~\ref{ed:def:query} & \ref{ed:def:calibration} & \pageref{ed:def:query} & PROVED HERE\\
Definition~\ref{ed:def:legal} & \ref{ed:def:tube}, \ref{ed:def:query} & \pageref{ed:def:legal} & PROVED HERE\\
Definition~\ref{ed:def:compatible} & \ref{ed:def:prior}, \ref{ed:def:legal} & \pageref{ed:def:compatible} & PROVED HERE\\
Definition~\ref{ed:def:protocol} & \ref{ed:def:query}, \ref{ed:def:compatible} & \pageref{ed:def:protocol} & PROVED HERE\\
Definition~\ref{ed:def:error} & \ref{ed:def:protocol}, \ref{ed:def:query} & \pageref{ed:def:error} & PROVED HERE\\
Definition~\ref{ed:def:risks} & \ref{ed:def:target}, \ref{ed:def:protocol}, \ref{ed:def:error} & \pageref{ed:def:risks} & PROVED HERE\\
Definition~\ref{ed:def:classes} & \ref{ed:def:prior}, \ref{ed:def:polarisation} & \pageref{ed:def:classes} & PROVED HERE\\
Hypothesis~\ref{ed:hyp:admission0} & Assumption for a subclass; full-class verification: Lemma~\ref{law:lem:rosen-admission}, Example~\ref{ed:example:controls}. & \pageref{ed:hyp:admission0} & PROVED HERE$^*$\\
Hypothesis~\ref{ed:hyp:admissionA} & Assumption for a subclass; full-class verification: Lemma~\ref{law:lem:rosen-admission}, Example~\ref{ed:example:controls}. & \pageref{ed:hyp:admissionA} & PROVED HERE$^*$\\
Hypothesis~\ref{ed:hyp:admissionB} & Assumption for a subclass; full-class verification: Lemma~\ref{law:lem:rosen-admission}, Section~\ref{sec:binary-lower}, Example~\ref{ed:example:controls}. & \pageref{ed:hyp:admissionB} & PROVED HERE$^*$\\
Hypothesis~\ref{ed:hyp:admissionC} & Assumption for a subclass; full-class verification: Proposition~\ref{col:existence}, its proper-cap calculation, Example~\ref{ed:example:controls}. & \pageref{ed:hyp:admissionC} & PROVED HERE$^*$\\
Example~\ref{ed:example:controls} & \ref{ed:lem:pilot-expansion}, \ref{law:lem:rosen-admission}, \ref{col:existence}, \ref{col:all-ray} & \pageref{ed:example:controls} & PROVED HERE\\
Lemma~\ref{ed:lem:pilot-expansion} & \ref{ed:def:prior}, \ref{ed:def:tube}, \ref{ed:def:query}, \ref{ed:def:legal} & \pageref{ed:lem:pilot-expansion} & PROVED HERE\\
Lemma~\ref{ed:lem:pilot-accuracy} & \ref{ed:def:prior}, \ref{ed:lem:pilot-expansion}, \ref{ed:def:error} & \pageref{ed:lem:pilot-accuracy} & PROVED HERE\\
Lemma~\ref{ed:lem:selected-reference} & \ref{ed:def:prior}, \ref{ed:lem:pilot-accuracy} & \pageref{ed:lem:selected-reference} & PROVED HERE\\
Lemma~\ref{ed:lem:frame-comparison} & \ref{ed:lem:selected-reference}, \ref{ed:def:calibration}, \ref{ed:def:target} & \pageref{ed:lem:frame-comparison} & PROVED HERE\\
Lemma~\ref{ed:lem:catalogue-legality} & \ref{ed:def:prior}, \ref{ed:def:legal}, \ref{ed:lem:pilot-expansion}, \ref{ed:lem:pilot-accuracy}, \ref{ed:lem:frame-comparison}, \ref{ed:lem:preparation-layout}, \ref{ed:def:calibration}, \ref{ed:def:query}, \ref{ed:def:row} & \pageref{ed:lem:catalogue-legality} & PROVED HERE\\
Lemma~\ref{ed:lem:finite-decoder} & \ref{ed:lem:catalogue-legality}, \ref{ed:def:target}, \ref{ed:def:error}, \ref{ed:def:compatible}, \ref{ed:def:risks} & \pageref{ed:lem:finite-decoder} & PROVED HERE\\
Lemma~\ref{ed:lem:seven-support} & Spectral projectors, separation and the finite convex-weight reduction in Lemma~\ref{law:lem:jung}. & \pageref{ed:lem:seven-support} & PROVED HERE\\
Lemma~\ref{ed:lem:root-comparison} & \ref{ed:lem:selected-reference}, \ref{ed:lem:catalogue-legality}, \ref{ed:lem:pilot-expansion}, \ref{ed:lem:frame-comparison}, \ref{ed:def:row} & \pageref{ed:lem:root-comparison} & PROVED HERE\\
Lemma~\ref{ed:lem:staircase} & \ref{ed:lem:selected-reference}, \ref{ed:lem:frame-comparison}, \ref{ed:lem:catalogue-legality}, \ref{ed:lem:root-comparison}, \ref{ed:def:compatible} & \pageref{ed:lem:staircase} & PROVED HERE\\
Lemma~\ref{ed:lem:linearised-vacuum} & \ref{ed:lem:staircase}, \ref{ed:lem:selected-reference}, \ref{ed:def:prior} & \pageref{ed:lem:linearised-vacuum} & PROVED HERE\\
Lemma~\ref{ed:lem:target-limit} & \ref{ed:lem:staircase}, \ref{ed:lem:selected-reference}, \ref{ed:lem:frame-comparison}, \ref{ed:def:target}, \ref{ed:lem:preparation-layout} & \pageref{ed:lem:target-limit} & PROVED HERE\\
Lemma~\ref{ed:lem:upper-closure} & \ref{ed:lem:staircase}, \ref{ed:lem:target-limit}, \ref{ed:lem:finite-decoder}, \ref{ed:lem:seven-support}, \ref{ed:def:risks} & \pageref{ed:lem:upper-closure} & PROVED HERE\\
Lemma~\ref{ed:lem:axis-limit} & \ref{ed:lem:staircase}, \ref{ed:lem:target-limit}, \ref{ed:def:classes}, \ref{ed:lem:linearised-vacuum} & \pageref{ed:lem:axis-limit} & PROVED HERE\\
Lemma~\ref{ed:lem:one-sense-limit} & \ref{ed:lem:linearised-vacuum}, \ref{ed:lem:target-limit}, \ref{ed:lem:axis-limit}, \ref{law:lem:onephase}, \ref{ed:def:classes} & \pageref{ed:lem:one-sense-limit} & PROVED HERE\\
Proposition~\ref{ed:prop:upper0} & \ref{law:thm:increment}, \ref{ed:lem:one-sense-limit}, \ref{ed:lem:upper-closure}, \ref{ed:def:classes} & \pageref{ed:prop:upper0} & PROVED HERE\\
Proposition~\ref{ed:prop:upperA} & \ref{law:thm:increment}, \ref{ed:lem:one-sense-limit}, \ref{ed:lem:upper-closure}, \ref{ed:def:classes} & \pageref{ed:prop:upperA} & PROVED HERE\\
Proposition~\ref{ed:prop:upperB} & \ref{ed:lem:selected-reference}, \ref{ed:lem:frame-comparison}, \ref{ed:lem:staircase}, \ref{ed:lem:target-limit}, \ref{ed:lem:one-sense-limit}, \ref{ed:lem:upper-closure}, \ref{law:thm:increment}, \ref{law:lem:onephase}, \ref{law:lem:phase-separation} & \pageref{ed:prop:upperB} & PROVED HERE\\
Proposition~\ref{ed:prop:upperC} & \ref{law:thm:increment}, \ref{ed:lem:axis-limit}, \ref{ed:lem:upper-closure}, \ref{ed:def:classes} & \pageref{ed:prop:upperC} & PROVED HERE\\
Theorem~\ref{phy:upper} & \ref{ed:def:classes}, \ref{ed:prop:upper0}, \ref{ed:prop:upperA}, \ref{ed:prop:upperB}, \ref{ed:prop:upperC} & \pageref{phy:upper} & PROVED HERE\\
Lemma~\ref{law:lem:rosen-admission} & Definitions~\ref{ed:def:prior}, \ref{ed:def:target}; displayed Jacobi equation and Volterra estimates; shooting in \ref{ed:lem:pilot-expansion}. & \pageref{law:lem:rosen-admission} & PROVED HERE\\
Lemma~\ref{law:lem:one-sense-range} & Lemma~\ref{law:lem:rosen-admission}, Definition~\ref{ed:def:legal}, and the exact Rosen root identity. & \pageref{law:lem:one-sense-range} & PROVED HERE\\
Lemma~\ref{ed:col:reduction} & Displayed metric, connection and Ricci calculation; contracted Bianchi identity. & \pageref{ed:col:reduction} & PROVED HERE\\
Lemma~\ref{ed:col:incoming} & \ref{ed:col:reduction} & \pageref{ed:col:incoming} & PROVED HERE\\
Lemma~\ref{ed:col:local} & Symmetric first-order system; Taylor \cite[Theorem 5.1.B, Propositions 5.1.C--5.1.E]{Taylor1991Author}; local energy proof here. & \pageref{ed:col:local} & PROVED HERE\\
Lemma~\ref{ed:col:weighted} & Weighted norm, product rule and displayed characteristic system. & \pageref{ed:col:weighted} & PROVED HERE\\
Lemma~\ref{ed:col:coarse} & \ref{ed:col:incoming}, \ref{ed:col:local}, \ref{ed:col:weighted} & \pageref{ed:col:coarse} & PROVED HERE\\
Lemma~\ref{ed:col:comparison} & \ref{ed:col:incoming}, \ref{ed:col:weighted}, \ref{ed:col:coarse} & \pageref{ed:col:comparison} & PROVED HERE\\
Lemma~\ref{ed:col:null-improvement} & \ref{ed:col:incoming}, \ref{ed:col:coarse}, \ref{ed:col:comparison} & \pageref{ed:col:null-improvement} & PROVED HERE\\
Lemma~\ref{ed:col:mixed} & \ref{ed:col:incoming}, \ref{ed:col:coarse}, \ref{ed:col:comparison}, \ref{ed:col:null-improvement} & \pageref{ed:col:mixed} & PROVED HERE\\
Proposition~\ref{col:existence} & \ref{ed:col:incoming}, \ref{ed:col:reduction}, \ref{ed:col:local}, \ref{ed:col:coarse}, \ref{ed:col:null-improvement}, \ref{ed:col:mixed} & \pageref{col:existence} & PROVED HERE\\
Lemma~\ref{col:all-ray} & \ref{col:existence}, \ref{ed:col:mixed}, \ref{ed:def:query}, \ref{ed:def:legal}, \ref{sec:experiment}, \ref{ed:hyp:admissionC} & \pageref{col:all-ray} & PROVED HERE\\
Theorem~\ref{thm:physical-law} & \ref{sec:experiment}, \ref{phy:upper}, \ref{law:lem:rosen-admission}, \ref{law:lem:one-sense-range}, \ref{col:all-ray}, \ref{col:existence}, \ref{ed:hyp:admission0}, \ref{ed:hyp:admissionA}, \ref{ed:hyp:admissionB}, \ref{ed:hyp:admissionC}, \ref{sec:collision-complete} & \pageref{thm:physical-law} & PROVED HERE\\
Lemma~\ref{ed:eq:scalar} & \ref{law:thm:increment}, \ref{law:lem:scalar} & \pageref{ed:eq:scalar} & PROVED HERE\\
Theorem~\ref{ed:eq:simplex} & \ref{law:thm:increment}, \ref{law:lem:jung}, \ref{ed:eq:scalar}, \ref{law:lem:scalar} & \pageref{ed:eq:simplex} & PROVED HERE\\
Corollary~\ref{ed:eq:three-rows} & \ref{law:prop:one-sense}, \ref{law:prop:C}, \ref{ed:eq:simplex} & \pageref{ed:eq:three-rows} & PROVED HERE\\
Theorem~\ref{ed:eq:antipodal} & \ref{law:prop:B}, \ref{law:prop:one-sense}, \ref{law:lem:onephase}, \ref{law:lem:phase-separation}, \ref{ed:eq:scalar} & \pageref{ed:eq:antipodal} & PROVED HERE\\
Theorem~\ref{ed:thm:no-limit} & \ref{phy:upper}, \ref{thm:physical-law}, \ref{ed:lem:pilot-accuracy}, \ref{ed:lem:selected-reference}, \ref{ed:lem:root-comparison}, \ref{col:all-ray} & \pageref{ed:thm:no-limit} & PROVED HERE\\
\bottomrule
\end{longtable}
\normalsize
\noindent $^*$ Admission is verified for the concrete full
controlled class in Example~\ref{ed:example:controls}. For another
fixed prior, including a smaller subclass, it remains the explicitly
stated hypothesis. No conclusion is inferred from the name of a class
alone.

\end{document}